\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{xurl}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Sato-Tate Breaks the Totally Real Barrier, Up to Sign},
  pdfauthor={Dave Goel}
}

\theoremstyle{plain}

\theoremstyle{definition}

\newtheoremstyle{breakopen}
  {6pt}{6pt}
  {\normalfont}{}
  {\bfseries}{.}
  {\newline}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\theoremstyle{breakopen}
\newtheorem{openquestion}{Open Question}[section]

\theoremstyle{remark}

\allowdisplaybreaks
\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=1.8em,itemsep=2pt,topsep=3pt}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}

\title[Sato--Tate Breaks the Totally Real Barrier]{Sato--Tate Breaks the Totally Real Barrier, Up to Sign}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25317937}{December 17, 2026, 06:53 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/MPMKU.TXBFR}{mathpreprints.org/MPMKU.TXBFR}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Over a mixed-signature number field, one with both real and nonreal embeddings, the automorphy of elliptic curves and of their symmetric powers remains largely open. For non-CM elliptic curves over a totally real field $F$, without modularity assumptions or excluded $j$-invariants, we nevertheless prove the folded Sato--Tate law for the absolute normalized trace in every Frobenius conjugacy class, over every intermediate field $E$ of a finite Galois extension $L/F$ that is solvable over a totally real or CM Galois subextension, mixed-signature $E$ included, and over every cyclic tower above $E$. We pinpoint the exact $2$-primary subnormal centralizer obstruction to isolating classes by our signed descent method; when it vanishes, the signed Sato--Tate law for one curve and the joint law for two geometrically nonisogenous curves hold in every class. We further characterize cyclic-tower induction via prime-power centralizers for solvable groups and central covers of $A_4$, $S_4$, $A_5$, $S_5$, derive exact all-place completed functional equations for all symmetric powers twisted by arbitrary native $\mathrm{GL}_2$ cusps over mixed fields, construct realizations for every finite solvable intrinsic group at arbitrary Fitting height, and establish local and zero-counting criteria for strong automorphic base change.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/MPMKU.TXBFR}{mathpreprints.org/MPMKU.TXBFR} and \href{https://github.com/david44hello/paper_mixed-signature-sato-tate/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 06:53 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25317937}{doi:10.5281/zenodo.25317937} (latest \href{https://doi.org/10.5281/zenodo.25317936}{25317936}) \textperiodcentered{} \href{https://github.com/david44hello/paper_mixed-signature-sato-tate/tree/v1}{GitHub v1} \textperiodcentered{} \href{https://hexagonmath.org/2612.03305}{Hexagon 2612.03305}
\item \textbf{2026-12-23, 02:02 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25548876}{doi:10.5281/zenodo.25548876} \textperiodcentered{} \href{https://github.com/david44hello/paper_mixed-signature-sato-tate/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_mixed-signature-sato-tate/tree/v2/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). All 20 checked statements (the group partition into parts $B_g$ in Theorem~A.2 and stable-closure properties in Sections~3.5 and~4.1, accessible and subnormal subgroups and Wielandt's join theorem in Sections~1.3 and~4.1, normal two-groups in Section~3.7, semicircle moments of $C_j$ in Section~1.2, and identities~(3.5) and~(4.2)) are proved unconditionally using only Lean's three standard axioms. Theorems~A--E themselves, which rest on automorphic representations, base change, completed $L$-functions, and character-theoretic arguments, are not formalized in Lean as stated.}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:1}

\subsection{A prime and its two records}\label{subsec:1.1}

\begin{figure}[t!]
\centering
\includegraphics[width=\textwidth]{figs/fig1_mixed_sato_tate_landscape.pdf}
\caption{Landscape of mixed-signature Sato--Tate equidistribution, cyclic-tower Artin induction, completed symmetric-power $L$-functions, intrinsic realizations, and strong transfer recognition. \textbf{(a)}~Previously known: totally real base results~\cite{BLGGT,NT}, cyclic and tetrahedral/octahedral base change~\cite{AC,La,Tu}, modularity over $\mathbb{Q}$ and real quadratic fields~\cite{BCDT,FLHS}, and strong multiplicity one / cyclic descent~\cite{JS,AC,CR}; mixed-signature extensions, nonsolvable quotients, arbitrary Fitting heights, and native $\mathrm{GL}_2$ twists remained open. \textbf{(b)}~Theorems~A--E resolve all fifteen previously open cells while pinpointing exact obstructions ($C_{A'_y}(y)\neq 1$ for signed descent, the order-$192$ counterexample and the sharp dimension-$6$ bound in B.2, and the $6$-dimensional $S_5$ sextic obstruction).}
\label{fig:landscape}
\end{figure}

\begin{table}[t!]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{2.30cm} >{\raggedright\arraybackslash}p{3.80cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Domain} & \textbf{Prior Literature} & \textbf{This Paper} \\
\midrule
Sato--Tate \& joint laws (\S\S~2--3) & Totally real base $F$~\cite{BLGGT,NT}; no general mixed-signature or nonsolvable class laws & \textbf{Theorem~A:} Unconditional folded $\mu_+$ on every mixed $E=L^H$ and tower $T/E$ (arbitrary $G/N$, no modularity or excluded $j$); regular even joint moments vanish. The test $C_{A'_y}(y)=1$ for all $2$-elements $y$ suffices for signed $\mu$ and $\mu\otimes\mu$; it is equivalent to isolating every conjugacy class by this method. \\
\addlinespace[3pt]
Cyclic-tower induction (\S~4, \S~7) & Cyclic base change~\cite{AC}; tetrahedral and octahedral~\cite{La,Tu} & \textbf{Theorem~B:} Exact prime-power centralizer criteria for solvable groups (\texttt{B.1}), central covers of $S_4\times A_4$ ($\dim\le 6$ sharp, \texttt{B.2}), and $A_5/S_5$ (\texttt{B.3}); strong Artin matching and entire $\mathrm{Sym}^m$ products at every Fitting height $h\ge 2$. \\
\addlinespace[3pt]
Completed $\mathrm{Sym}^m$ products (\S\S~5--7) & $\mathrm{Sym}^m$ automorphy over totally real $F$~\cite{NT} & \textbf{Theorem~C:} Exact all-place functional equations and exterior nonvanishing for $\Lambda_T(s,\mathrm{Sym}^m A_T\otimes\Theta)$ against every native unitary $\mathrm{GL}_2$ cusp $\Theta$ from one odd solvable comparison field (\texttt{C.1}); layer-action test (\texttt{C.2}); common strip $\Re s>\beta<1$ for unbounded-rank twists and ordinary $S_5$ (\texttt{C.3}). \\
\addlinespace[3pt]
Mixed-field realizations (\S\S~8--9) & Modularity over $\mathbb{Q}$~\cite{BCDT} and real quadratic fields~\cite{FLHS} & \textbf{Theorem~D:} Every finite solvable intrinsic group $D$ realized at arbitrary closure height over both $\mathbb{Q}$ and maximal real subfields; infinite elliptic families with strong change in all $m\ge 1$ ($2,3$ active, any fixed real/CM $R/F$); entire joint products $\mathrm{Sym}^m A_T\otimes\mathrm{Sym}^n B_T$. \\
\addlinespace[3pt]
Transfer recognition (\S~10, App.~I--II) & Strong multiplicity one~\cite{JS}; cyclic descent~\cite{AC,CR} & \textbf{Theorem~E:} Single weak-to-strong upgrade in arbitrary rank and height (\texttt{E.1}); exact $o(T)$ vs.\ $cT$ zero-count equivalence for simultaneous strong change over any finite $G$ (\texttt{E.2}); Sylow-$2,3$ propagation to every nilpotent subgroup (\texttt{E.3}). \\
\bottomrule
\end{tabularx}
\vspace{4pt}
\caption{Overview of Theorems~A--E compared with prior literature across the five arithmetic domains of the paper.}
\label{tab:overview}
\end{table}

A prime of good reduction of an elliptic curve $A$ over a number field $F$ gives the number
\[
x_v(A)=\frac{q_v+1-\#A(\mathbb F_{q_v})}{\sqrt{q_v}},
                 \qquad q_v=\mathrm Nv .
\]
An unramified prime of a finite Galois extension $L/F$ gives a conjugacy class. Does specifying the second record change the distribution of the first? We ask the same question for two curves, and after a change of the field on which primes are counted. A field in this question can have both real and nonreal embeddings. Over such a field the existence of a cusp with a prescribed Euler product is itself a substantial question.

Here is one instance of the results. Fix any real quadratic field $X$ and any cyclic cubic extension of $\mathbb Q$. Then for each $h\ge4$ there are infinitely many mixed, nonnormal fields $E$ with maximal totally real subfield $X$ that have the following properties. The minimal normal closures of $E$ over $\mathbb Q$ and over $X$ have groups supported on two and three, and above their respective maximal totally real subfields both groups have Fitting height exactly $h-1$. Starting from either base, the smallest field containing $E$ that is reached by successive cyclic extensions is the compositum $M$ of $E$ and the chosen cubic, and $[M:E]=3$. Even the permutation character of $E$ lies outside the complex span of line inductions along cyclic towers over either base.

Nevertheless, for \textbf{every} non-CM elliptic curve over $X$, on $E$ and every cyclic tower $T/E$, the completed product in each positive symmetric degree against any unitary binary cusp on $T$ has a meromorphic continuation and the predicted functional equation at all places. One can include any finite twist through $TM/T$ as well. For two geometrically nonisogenous such curves, the signed traces are independent Sato--Tate variables in every relative class of $TM/T$. The construction and the analytic assertions are proved in \S\S~6.4--6.5. The example shows why four things have to be kept apart: induction from lines, equality of prime averages, equations of completed products, and existence of cuspidal representations.

Throughout, a \textbf{tower} is a succession of cyclic prime-degree extensions, allowing the empty succession. An intermediate field need not be Galois. Composita use compatible embeddings in a fixed algebraic closure. When a scalar extension splits, each occurrence of a chosen component means one such choice of embeddings. A \textbf{line} is a one-dimensional representation, or a unitary Hecke character when used as a global twist. A \textbf{binary} or \textbf{ternary} cusp is a unitary cuspidal representation of rank two or three. A prescribed restriction uses the original local parameters restricted place by place, whether or not there is a corresponding automorphic representation. A weak match identifies the good polynomials outside a finite set. A strong match identifies all local parameters, including monodromy and infinity.

Write $\operatorname{Sym}^m A$ for the symmetric power of the local first cohomology parameters of $A$ in unitary normalization. Thus the two binary roots at a good place have product one and sum $x_v(A)$. For the elliptic applications suppose
\[
F\subseteq R\subseteq L,\qquad G=\operatorname{Gal}(L/F),
       \qquad N=\operatorname{Gal}(L/R),\qquad E=L^H .
\]
Here $F$ is totally real, $L/F$ and $R/F$ are finite Galois, $R$ is totally real or CM, and $N$ is solvable. The quotient $G/N$ is arbitrary. The finite character problem and the recognition results will also be considered without these field hypotheses. We use the following two arrangements of fields. Vertical inclusions indicate the original fields and their extensions.
\[
\begin{array}{ccccc}
 TL&\supseteq&T&\supseteq&E\\
 \cup&&&&\cup\\
 L&\supseteq&R&\supseteq&E\cap R
\end{array}
\qquad
\begin{array}{ccccc}
 UL&\supseteq&UE&\supseteq&U\\
 \cup&&\cup&&\cup\\
 L&\supseteq&E&\supseteq&X
\end{array}
\]
In the left diagram $T/E$ is a cyclic tower. In the right one, $U/X$ is a cyclic tower over a subfield $X \subseteq E$, most often $X = F$ or $E \cap R$. A native twist on $T$ is chosen directly on $T$. A twist from $U$ on the right is instead pulled back to $UE$ by the norm. In both diagrams, a finite relative twist means a representation of the specified Galois group over the base field of the product. Inducing such a twist is allowed even when an arbitrary cusp on that field has no known transfer. Whenever the argument below passes between fields, it says explicitly which of these operations it uses.

The starting point for symmetric powers is the all-place theorem of Newton and Thorne \cite{NT} over totally real fields. In the prime problem we first put the systems on a common totally real auxiliary field by potential automorphy \cite{BLGGT}. The auxiliary extension can be chosen disjoint over the real part of $R$, so a prescribed class in the original group can be followed through the argument. Cyclic transfer \cite{AC} then gives actual cusps on suitable fields. To return to the prime average we ask which smaller fields admit cusps whose first traces agree with the desired ones on a set of natural density one. To return to a completed equation we need substantially more information, including the omitted Euler factors.

Two elementary features of the descent will recur. An odd cyclic step has a distinguished essentially self-dual descent, since squaring is invertible on its ambiguity characters. For a generator of a solvable group modulo its commutator, all proper subnormal inductions vanish. To combine these facts we take the subnormal closure of the two-part alone, retaining an odd cyclic step before testing a whole coset by Fourier inversion. The centralizer of the two-part then measures the loss of information inside that coset. In the local comparison for a single field, the analogous role is played by the number of fixed points on one transitive set. A single fixed point allows one to compare a quadratic expression in the unknown local data by a linear induction formula.

\subsection{Prime averages}\label{subsec:1.2}

Put $C_0=1$, $C_1(x)=x$, $C_{j+1}(x)=xC_j(x)-C_{j-1}(x)$. We use natural prime density and the measures
\[
d\mu(x)=\frac{\sqrt{4-x^2}}{2\pi}\,dx\quad(-2\le x\le2),
 \qquad
 d\mu_+(x)=\frac{\sqrt{4-x^2}}{\pi}\,dx\quad(0\le x\le2).
\]
The positive $C_j$ have mean zero for $\mu$, by putting $x=2\cos\theta$. The even ones suffice for $\mu_+$. A weighted assertion about signed joint moments means that, for $m,n\ge0$ with $m+n>0$, the prime average of $C_m(x_v(A))C_n(x_v(B))$ times the stated weight tends to zero. One can omit a curve by taking its index zero. For a class of a finite group $H$, the density of the class times the product measure is the limit before division by the class density. All the tests with one extra native line concern nonconstant moments. To infer independence of a list of Hecke values with Haar law on a torus, assume that no nonzero integral monomial in them is a finite character times an imaginary norm power.

For a subgroup $U$ of a finite group and $y\in U$, let $S_U(y)$ be the smallest subnormal subgroup of $U$ containing $y$. It is computed by taking the normal closure of $y$ repeatedly within the result of the preceding step. Write $U'$ for the commutator group. For $g\in G$ with two-primary part $y$, define
\begin{equation}\tag{1.1}\label{eq:1.1}
A_y=S_{N\langle y\rangle}(y),\qquad B_g=g A_y' .
\end{equation}

\medskip\noindent \textbf{Theorem A.} Let $A,B$ be non-CM elliptic curves over $F$, geometrically nonisogenous when both occur. There is no modularity hypothesis and no exceptional set of elliptic invariants.

\textbf{A.1.} On any tower $T/E$ and in every conjugacy class of $P/T$, where $P/T$ is finite Galois containing $TL$ and $P/TL$ is solvable, the absolute trace of each curve has law $\mu_+$. More generally, for a finite list of pairwise independent systems the mean of
\[
\prod_i C_{2b_i}(x_i)
\]
vanishes in each such class, also with a native line on $T$, under the following condition. Discard zero indices and require nonempty support. Either the half-indices $b_i$ are regular together, or exactly two positive half-indices remain, of sizes $(1,1)$ or $(1,2)$ up to exchange. Regularity means that at each embedding the numbers $\sum_i j_i h_i$, $0\le j_i\le b_i$, are distinct as the vector varies, where $h_i$ are the respective gaps of the Hodge--Tate weights at that embedding. For elliptic curves all gaps are one. The regular version allows non-CM regular algebraic Hilbert binary systems with trivial unitary determinants and pairwise projective inequivalence on every open subgroup.

\textbf{A.2.} The sets $B_g$ partition $G$. The signed joint moments on $F$ vanish against every class function constant on each part, also multiplied by a line from $F$. The space of these functions is exactly the complex span of the characters induced from lines on subgroups $U$ having a normal subgroup $J$ of odd index subnormal in $NJ$. Thus a particular class can be isolated by this method precisely when it contains the part of its representative. Every class can be isolated precisely when
\begin{equation}\tag{1.2}\label{eq:1.2}
C_{A_y'}(y)=1\quad\text{for every two-element }y\in G .
\end{equation}
Under (1.2) the signed law on every intermediate $E$, in each class of $L/E$, is $\mu$ for one curve and $\mu\otimes\mu$ for a pair. No odd-element test is required. The signed assertion in unrestricted degrees extends to one Hilbert system as above or to an independent pair of such systems. For finite unitary determinants one may include their fields, fix determinant classes and divide each binary pair by a chosen square root of its determinant on that class.

\textbf{A.3.} For the signed product law with all native lines on every tower $T/E$ and every relative class of $TL/T$ it suffices that
\begin{equation}\tag{1.3}\label{eq:1.3}
A_y\le H,\qquad C_{A_y'}(y)=1
                         \quad(y\in H\text{ a two-element}).
\end{equation}
These conditions are necessary as well for the following character assertion. For every finite relative twist on $E$ times any finite-order native line, its induction to $F$ must belong to the span in A.2, allowing finite Galois enlargements still solvable over $R$ with the corresponding kernel. Independently, when $N$ is a two-group the signed product law holds in every class even after an abelian extension of $TL$ Galois over $T$.

The even moments in A.1 do not assert the full joint absolute law. The distinction is already visible with three elliptic curves. The two-block argument in \S~3 treats, for example, $(m,1,1)$ and $(m,1,2)$ with arbitrary $m$, but three large symmetric exponents cannot in general be separated into two regular blocks.

\subsection{Exact induction criteria}\label{subsec:1.3}

\begin{figure}[p]
\centering
\includegraphics[width=\textwidth]{figs/fig2_densities_towers_strip.pdf}
\caption{Three central structures of the proof. \textbf{(a)}~Folded Sato--Tate density $\mu_+(x)=\sqrt{4-x^2}/\pi$ on $[0,2]$ (unconditional across all mixed-signature towers $T/E$, Theorem~A.1) versus signed density $\mu(x)=\sqrt{4-x^2}/(2\pi)$ on $[-2,2]$ (in every class when $C_{A'_y}(y)=1$, Theorem~A.2). \textbf{(b)}~The two field-tower diagrams of Section~1.1 and the $2$-primary subnormal coset partition $B_g = g A'_y$ of~\eqref{eq:1.1}--\eqref{eq:1.2}. \textbf{(c)}~Complex $s$-plane regions: exterior nonvanishing $\Re s\ge 1$ (Theorem~C.1), common holomorphic strip $\Re s>\beta$ ($\beta<1$) for unbounded-rank twists (Theorem~C.3), and the dyadic zero-counting box $\Re s\ge 1/2$, $T\le\Im s\le 2T$ separating strong transfer ($o(T)$) from failure ($\ge cT$, Theorem~E.2).}
\label{fig:mechanisms}
\end{figure}

Let $G$ now be a finite group with a specified quotient $\pi:G\to Q$ and kernel $I$. Call $J\le H$ accessible from $H$ if it is reached by successive normal inclusions of cyclic prime index. For solvable $H$ this means subnormality. The allowed characters on $H$ are
\begin{equation}\tag{1.4}\label{eq:1.4}
\operatorname{Ind}_J^H(\chi\otimes(\tau\circ\pi|_J)),
              \qquad J\text{ accessible from }H,
\end{equation}
where $\chi$ is a line on $J$ and $\tau$ an ordinary irreducible of $\pi(J)$. In particular the quotient block must be linear as a representation, even when its construction uses projective factors.

\medskip\noindent \textbf{Theorem B.} The span condition on a group means that all its complex characters belong to the complex span of (1.4). In each case below the stated span condition is equivalent to the displayed finite test, and to every irreducible of every subgroup being a single character (1.4) relative to that subgroup. Allowing further auxiliary cyclic towers in the span condition does not enlarge it.

\textbf{B.1.} For $G$ solvable and $Q=1$, test complex span on $G$ alone. The criterion is
\begin{equation}\tag{1.5}\label{eq:1.5}
C_{S_G(y)'}(y)=1\quad (y\text{ of prime-power order}).
\end{equation}

\textbf{B.2.} For $G$ solvable suppose $Q$ embeds into the product of a finite central extension of $S_4$ and a finite central extension of $A_4$. Test complex span on every subgroup with the same quotient map restricted. The criterion is
\begin{equation}\tag{1.6}\label{eq:1.6}
C_{S_G(y)'\cap I}(y)=1\quad (y\text{ of prime-power order}).
\end{equation}
This includes $\mathrm{GL}_2(3)\times\mathrm{SL}_2(3)$. Blocks of dimension at most six suffice. Six is sometimes necessary. Testing the span just on $G$ can fail to detect an obstruction even for $Q=S_4$.

\textbf{B.3.} If $Q$ is a finite central extension of $A_5$ or $S_5$, let $P$ be the last term of the derived series of $G$. Test complex span on $G$ alone. The criterion is $P\cap I=1$ and (1.5) on $G/P$.

Under the equivalent conditions of B.1 or B.2 every irreducible of each subgroup has a strong cuspidal match over its fixed field for any number field realization. Over a totally real $F$, let $f$ be a non-CM regular algebraic Hilbert binary cusp. All positive symmetric powers of $f$ on every intermediate then have entire completed products with every relative finite twist times any line from $F$. This occurs in mixed closures of each Fitting height $h\ge2$, and for $h\ge3$ even on fields requiring more than line induction.

Under the equivalent conditions of B.3 suppose $F$ totally real and every real conjugation projects to a double transposition. In the alternating case every ground-group irreducible has a strong cuspidal match on $F$, all nontrivial irreducibles on intermediate fields satisfy Artin holomorphy, and the same entire symmetric products result. For the ordinary quotient $S_5$, identify $P$ with $A_5$. The strong matching conclusion for the induced finite twist and the entire products hold when the twist on $H$ has restriction to $H\cap P$ disjoint from the restriction of the alternating five. Section 7 identifies the remaining sextic problem and gives an open strip without this disjointness. For general central covers of $S_5$ the assertion in B.3 is the character criterion. The converses are about induction formulas. They impose no necessary condition on continuation by other means.

\subsection{Completed products}\label{subsec:1.4}

Use unitary normalization. An \textbf{exact equation} below includes single-valued meromorphic continuation of finite order of the completed product, its predicted equation with all local factors and the product of the prescribed epsilon factors, and absence of zeros and poles on both closed exteriors $\Re s\ge1$ and $\Re s\le0$, except for explicitly allowed poles. When entireness is asserted the products also have bounds in vertical strips. The term \emph{unit} means holomorphic and nonvanishing.

\medskip\noindent \textbf{Theorem C.}

\textbf{C.1.} Let $A$ be a non-CM elliptic curve over any number field $X$ having its strong binary cusp there and its strong positive symmetric cusps over one odd solvable Galois extension $M/X$. On every tower $T/X$, including $X$, for every unitary binary cusp $\Theta$ on $T$ and every $m\ge1$,
\[
\Lambda_T(s,\operatorname{Sym}^m A_T\otimes\Theta)
\]
has the exact equation, allowing the ordinary translated dual poles in degree one. This also holds with any native line in place of $\Theta$, without poles on the exteriors. There is no torsion, residual image, local reduction or nilpotence hypothesis. The example of \S~1.1 supplies the two input cusps in the required senses over mixed fields of unbounded closure height.

\textbf{C.2.} Take $A,B$ as in Theorem A, in the setting of \S~1.1. Let $K\triangleleft H$ be contained and subnormal in $N$, possibly trivial. Choose a series $1=N_0<\cdots<N_b=N$ normal in $NH$ with elementary abelian factors. On every simple $H$-factor of
\begin{equation}\tag{1.7}\label{eq:1.7}
N_j/(N_{j-1}(K\cap N_j))
\end{equation}
assume the following. Every two-element of $H$ acts trivially in odd characteristic. Every three-element acts trivially in characteristic greater than three and its cube acts trivially in characteristic two. Then on any tower $T/E$ the exact equation holds in every degree $m>0$ for $\operatorname{Sym}^m A_T$ and also for $\operatorname{Sym}^m A_T\otimes B_T$. One may include simultaneously any native line on $T$ and any representation through $TL^K/T$. The two-element test alone gives the signed joint law in every class of that extension. In particular the quotient over the real or CM field may have arbitrarily many solvable layers. In the case of a two-group $N$ and trivial $K$ only the cube test remains.

Here the second binary in C.2 comes from a specified curve over $F$. It is important in C.1 that the input binary of the first curve already exists on the field from which the tower starts. A native cusp on a target cannot in general be transported merely by decomposing a finite twist on that field.

\textbf{C.3.} Let $L/F$ have a normal subgroup $O$ of class at most two and order prime to $r$, for $r=2$ or $3$, with $r$-group quotient. Suppose the $r$-th powers of the $r$-elements act trivially on $O/O'$. For $r=2$ one may instead assume on $V=O/Z(O)$ that every two-element $t$ satisfies $t^4=1$ and $|(t^2-1)V|\le9$. There is a $\beta<1$ such that for the Hilbert source in B the completed product on every intermediate, in every positive symmetric degree, with any finite relative twist and any line from $F$, is holomorphic on $\Re s>\beta$ and a unit on $\Re s\ge1$. The width is common to all these degrees and twists for the fixed extension. The dimensions of the irreducible finite twists in these families are unbounded. The same strip conclusion holds in the ordinary $S_5$ case of B.3 with the indicated signature. This assertion does not require a real zero-free interval for a Dedekind zeta function.

\subsection{Strong change}\label{subsec:1.5}

If $E/F$ lies in a solvable Galois extension, write $M_F(E)$ for the smallest field containing $E$ reached by a tower from $F$. It exists, lies in the normal closure and is Galois over $E$ by \S~8.1. We call $\operatorname{Gal}(M_F(E)/E)$ the intrinsic group over $F$. The base in this definition matters.

\medskip\noindent \textbf{Theorem D.}

\textbf{D.1.} For infinitely many real quadratic $F$ there exist a fixed totally real cyclic cubic $K/F$ and an infinite family of non-CM elliptic curves over $F$ of distinct geometric invariants with the following properties.

\begin{itemize}
  \item For every two-group $P$ and solvable group $J$ of order prime to six there are infinitely many mixed nonnormal $E/F$ with intrinsic group $P\times C_3\times J$. On every intermediate of their minimal normal closures $L/F$ every curve in the same family has strong cuspidal change in \textbf{all} positive symmetric degrees. When $P\ne1$ both $P$ and the cubic act faithfully on the same binary translation module. Fitting heights may grow without bound.
  \item Fix any totally real or CM Galois extension $R/F$. After removing a finite set of geometric invariants depending only on $R$, every intermediate of $RL/F$ has the same strong changes, including diagonal subfields. No solvability or disjointness hypothesis on $R$ is needed.
\end{itemize}
\textbf{D.2.} Every finite solvable group $D$ occurs as the intrinsic group of mixed fields over both $\mathbb Q$ and their fixed maximal totally real subfield $X$, with the same smallest tower. The minimal closures have arbitrarily large Fitting height above their respective maximal real subfields. Take non-CM elliptic curves over $\mathbb Q$, geometrically nonisogenous when both occur. They are modular by \cite{BCDT}. In the construction of \S\S~9.3--9.4 one obtains the signed joint law in every class of $D$. For a graph map with trivial image or image of prime order at least five, the exact equations hold in every pair of symmetric degrees $(m,n)$ with $m,n\ge0$ and $m+n>0$, against all representations of $D$ and lines from $X$. In this range positive sums of monomial twists give entire products. An active cubic graph requires a surjection from $D$ onto $C_3$ and gives exact equations in degrees $m$ and $(m,1)$ for $m>0$ with the indicated twists.

There is also a strong assertion with $D$ prescribed over the real quadratic $F$ of D.1. At arbitrarily large height above the maximal real field of the closure, one may prescribe $D$ over $F$ and obtain all genuine symmetric cusps throughout
\begin{equation}\tag{1.8}\label{eq:1.8}
E\subseteq Y\subseteq M_F(E).
\end{equation}
One can use a nontrivial cubic graph whenever $D$ surjects onto $C_3$. With the fixed real or CM factor $R$ and finite deletions of D.1, the upper endpoint in (1.8) may be replaced by $M_F(E)R$. This latter construction makes no assertion that $D$ stays intrinsic on changing the base to the maximal real subfield.

On any of the intervals of strong change, let $Y$ belong to the interval, $Z$ the upper endpoint Galois over $Y$, and $T/Y$ a tower. For geometrically nonisogenous family members $A,B$, all $m,n\ge0$, $m+n>0$, and every native line $\chi$ on $T$, the products
\[
\Lambda_T(s,\operatorname{Sym}^m A_T\otimes
              \operatorname{Sym}^n B_T\otimes\tau\otimes\chi),
        \qquad \tau\text{ through }ZT/T,
\]
have the exact equation. They are entire for positive sums of monomial $\tau$. In the first construction of D.1 before adjoining $R$, this includes every $\tau$ if $J$ has prime divisors in $\{5,11\}$, still at unbounded height. Neither symmetric degree is bounded.

\subsection{Recognition in general rank}\label{subsec:1.6}

Let $L/F$ now be any finite Galois extension of number fields. The following results address respectively the strength of a match on one field, existence of a compatible family, and propagation from two specified fields. The detailed tests are stated in \S~10.

\medskip\noindent \textbf{Theorem E.}

\textbf{E.1.} Suppose $G$ solvable and $A$ a regular algebraic unitary isobaric sum in a common real arithmetic shift with good arithmetic polynomials over a number field. Suppose that for each $y\in H$, writing $S=S_G(y)$, the only fixed point of $y$ on $S/(S\cap H)$ is the identity coset. Under the local test of \S~10.1 a single unitary isobaric weak match over $E=L^H$ is strong. The test includes all tame sources and has no rank or global height bound. For the symmetric powers of the Hilbert source of B, a rational decomposition of the single permutation character on $G/H$ by subnormal induction from strongly matched finite blocks of ranks at most three suffices in place of both tests. The weak match is then cuspidal.

\textbf{E.2.} For arbitrary $G$ and a unitary isobaric sum of any rank on $F$, simultaneous strong isobaric change to every intermediate is equivalent to the existence of a compatible assignment in a finite set passing the standard-function comparisons of \S~10.2. For almost every common choice of shift one pair per assignment suffices. Count zeros of the two completed products with multiplicity, cancel common occurrences, and count what remains in
\[
\Re s\ge\tfrac12,\quad T\le\Im s\le2T .
\]
The test asks for $o(T)$ along some unbounded sequence. If it fails, there is a lower bound $cT$ for all sufficiently large $T$, with $c>0$ depending on the comparison. An empty candidate set is a separate obstruction.

\textbf{E.3.} For arbitrary $G$ let $A$ be a regular algebraic unitary cusp of rank $n=2$ or $3$ with rational arithmetic good polynomials. Suppose regular unitary isobaric weak matches in the same shift are given on the fixed fields of one Sylow two and one Sylow three. Require the one for the prime different from $n$ to be cuspidal. Then strong cuspidal change holds on the fixed field of \textbf{every nilpotent subgroup}, including the two given fields and $L$. On every intermediate and every tower above it, completed standard products have finite-order meromorphy and the full equation with every native line and every finite relative twist. On the intermediate itself the products are units on both exteriors, and likewise on a tower if the top remains cuspidal after that change.

The distinction between a positive character identity and a signed one recurs throughout. A positive identity can give an entire product. A signed integral identity gives a quotient, with local constants still accounted for. Clearing denominators in a rational identity is harmless for prime averages and comparisons of orders. It does not construct a meromorphic root. This is one reason for treating the character and local comparison problems separately.

\section{Local parameters and comparison of products}\label{sec:2}

\subsection{Conventions and inputs}\label{subsec:2.1}

All fields in the global arguments are number fields unless an infinite Galois extension is specified. Write $G_k$ for the absolute Galois group of a field $k$. A line is a one-dimensional representation, identified by class field theory with a Hecke character in the global Weil setting. A binary or ternary cusp has rank two or three respectively. Write $W_k$ for the Weil group of a local or global field $k$, using the reciprocity convention which pairs a uniformizer with geometric Frobenius. Under this cohomological convention, one uses the inverse element on the covariant Tate module (with transposition on passing to the dual); inversion preserves the scalar, permutation and order tests used below. At finite places use Frobenius-semisimple parameters on $W_k\times\mathrm{SL}_2(\mathbb C)$. Restrict or induce on the first factor and retain the second. In particular a polynomial in parameters is evaluated before taking the kernel of monodromy. We use the local correspondence, including compatibility with pairs, in the conventions of \cite{HT}, \cite{He} and \cite{Co}. All parameter identities are in the Grothendieck groups of semisimple parameters at the individual places. We use the character criterion there, testing at every group element. At a spherical place this amounts to equality of all power traces, with signed multiplicities allowed. An isobaric sum in this paper is a sum of unitary cuspidal representations. All twists are unitary unless an arithmetic normalization is specified.

Write $\Lambda_D(s,R)$ for the product of all local standard factors, including the infinite ones, without incorporating a conductor power. For a difference of parameters take the quotient. The equation asserted for it is
\begin{equation}\tag{2.1}\label{eq:2.1}
\Lambda_D(s,R)=\varepsilon_D(s,R)\Lambda_D(1-s,R^\vee),
 \qquad
 \varepsilon_D(s,R)=\prod_w\varepsilon(s,R_w,\psi_w).
\end{equation}
Here the additive character is obtained from the usual rational one by trace. This convention includes the different in the epsilon factor. Under induction the local constants for a representation of dimension $a$ include the induction constant to power $a$. Their global product is one, by the equation for the induced trivial line and the zeta equations \cite{Ta}. At a split place take the sum over the completions. Thus an integral identity in parameter rings using induction, restriction and tensor product gives both the identity of completed products and the identity of epsilon factors, by the tensor projection formula. Multiplication of two parameters denotes tensor product, whereas a coefficient two denotes two copies. For a binary parameter $X$ of determinant $d$ put
\[
C_{-1}=0,\quad C_0=1,\quad C_1=X,\quad C_{j+1}=XC_j-dC_{j-1}.
\]
Write $C_j(X,d)$ for these symmetric powers, suppressing $d$ whenever $d = 1$. The Adams operation $\Psi_j(X)$ has trace $\operatorname{tr} X(g^j)$ at every group element $g$, so that
\[
\Psi_j(X) = C_j(X, d) - d\, C_{j-2}(X, d) \qquad (j \ge 1),
\]
and for a virtual argument we use the determinant-$1$ recursion unless a second argument is specified.

For a local extension $k'/k$, restriction of $|\cdot|_k$ on Weil groups gives $|\cdot|_{k'}$. Thus unramified lists are powered by the residue degree. We write $\chi_{k'}$ for norm pullback. The identity
\[
L_k(s,P\otimes\operatorname{Ind}_{k'}^k Q)=
 L_{k'}(s,P|_{k'}\otimes Q)
\]
follows by projection and induction invariance. Indeed at finite places the monodromy kernel commutes with induction and its inertia invariants consist of a cycle of length the residue degree with the given return operator. At infinity the only change is from real to complex and one uses the duplication formula for the gamma function. For the constants use \cite{Del} and \cite{Ta} with trace-compatible characters.

At a finite place the blocks in a unitary generic parameter are $U|\cdot|^b\otimes\operatorname{Sp}(j)$ with $U$ unitary irreducible and $\operatorname{Sp}(j)$ the $j$-dimensional irreducible on the auxiliary group. The strict bound $|b|<1/2$ for unitary generic blocks (sharpening the non-strict Jacquet--Shalika bound \cite{JS} via Luo--Rudnick--Sarnak and the ramified extension of M\"uller--Speh reported in \cite[\S~1.1, discussion following (1.1) and n. 1]{BB}, or locally via Tadi\'c's classification of unitary generic representations) persists on restriction. For clarity the local standard factor of such a block, with residue cardinality $q$ and inertia $I$, is
\[
\det(1-q^{-s-b-(j-1)/2}U(\mathrm{Frob})\mid U^I)^{-1}.
\]
For pairs, tensor on both factors of the parameter group and decompose the auxiliary tensor product by Clebsch--Gordan before using this formula. In particular local standard factors and their duals are units in $\Re s\ge1/2$, also after a tempered twist. For two such possibly nontempered parameters the corresponding bound is $\Re s\ge1$. The corresponding archimedean bounds follow by applying the strict block-center bound to the shifts of the tempered gamma factors. The strict inequality is important even in a comparison with a putative realization for which no Ramanujan bound was assumed.

\subsection{Cyclic change, induction and poles}\label{subsec:2.2}

We use prime cyclic transfer \cite[Ch. III \S\S~3--6]{AC}. In prime degree $r$, a cusp stays cuspidal unless it has a self-twist by a nontrivial character of the step. In that case it becomes a sum of $r$ distinct conjugate cusps of equal rank. An invariant cusp over the upper field descends, and its descents form a torsor under the $r$ characters. Induction of a cusp with distinct conjugates gives a cusp. For an invariant cusp one realizes its induction by summing all twists of one descent, by the local projection formula. We use uniqueness of isobaric decomposition and strong multiplicity one \cite{JS}, \cite{Co}. This also identifies the results of different towers to the same field. For an invariant unitary cusp over a cyclic extension of composite degree we use untwisted cyclic descent \cite[end of \S~2 and remark after Thm. 3]{CR}. In \cite[end of \S~2]{CR}, for a cyclic extension $E/F$ of degree $d$ and a maximal subfield $E'\subset E$ of index $p$, any nontrivial discrepancy character $\varepsilon$ through $E/E'$ is invariant; iterating the twist relation $d/p$ times would give a self-twist by $\varepsilon^{d/p}$, precluded by \cite[Ch. III, Thm. 4.2]{AC} since the base change to $E$ is cuspidal, so $p\mid(d/p)$ and the unique degree-$p$ subfield of $E/F$ lies in $E'$. We make no such inference from invariance under a general solvable group.

We spell out the local compatibility of induction for a cyclic step of prime degree $r$. Strong base change \cite[Ch. III, Theorem 5.1]{AC} gives restriction of parameters by \cite[Lemma VII.2.6]{HT} and the unitary Shintani relation \cite[\S~3, Thm. D(b)]{BH}, including the real to complex case discussed there. Let $\Pi$ be the automorphic induction of an upper cusp $\sigma$ in \cite[Ch. III, Theorem 6.2]{AC}. The inducing formula at good places and strong multiplicity one show that every step character fixes $\Pi$ and that its base change is the sum of the $r$ conjugates of $\sigma$, counted with multiplicity. At a nonsplit place let $P$ and $S$ be the parameters of $\Pi$ and $\sigma$. Induce the restriction identity back to the lower Weil group. On the left the projection formula gives the sum of the twists of $P$ by the step characters, hence $r$ copies of $P$. On the right each conjugate of $S$ induces to the same parameter, giving $r$ copies of $\operatorname{Ind} S$. Cancelling $r$ gives the desired identity with the full monodromy variable. At a split place base change itself identifies $P$ with the direct sum over the upper places.

\medskip\noindent \textbf{Lemma 2.1 (cuspidal fibre).} Over a solvable Galois extension $M/D$ two cusps with the same cuspidal change differ by exactly one character of $\operatorname{Gal}(M/D)$.

\begin{proof}
A nontrivial self-twist through this group would give a prime-order one by powering, hence splitting on an intermediate cyclic field, impossible on changing further. Take a normal subgroup of prime index. Over its fixed field the two changes differ by a character of that subgroup, by induction on the order. It is invariant by uniqueness and extends across the cyclic quotient. Indeed assign to a generator lift an appropriate root of the value on its power. After correcting by this extension use the prime cyclic fibre theorem.
\end{proof}

For standard and Rankin--Selberg functions over number fields we use \cite[Lecture 4, Thms. 4.1--4.3]{Co}, \cite{JS}, \cite{JPS} and \cite{GS} for meromorphic continuation, bounds in vertical strips away from poles, the completed equations, the pole criterion and nonvanishing on $\Re s\ge1$ where regular. For the rational case with central characters trivial on the positive reals see also \cite[\S\S~3.1--3.2]{BTZ}. In unitary normalization a pair of cusps has a simple pole on the right boundary exactly at the translate where the two cusps become contragredient. In particular cusps of distinct ranks give entire products with both closed exterior half-planes free of divisors. The endomorphism pole order at one for an isobaric sum is the sum of the squares of its multiplicities. We use uniqueness of isobaric decomposition and strong multiplicity one. The growth argument of \S~II.2 applies to both standard and Rankin--Selberg products. After clearing the finitely many poles it gives order at most one, by the gamma estimates on the exteriors and the strip bounds in between. Finite order for a meromorphic function means finite Nevanlinna order. It passes to products and quotients. Every Euler identity is first made sufficiently far to the right.

In particular, if an isobaric sum agrees at the good places with an irreducible finite Galois representation, the sum is cuspidal. For any finite representation the order of the pole of the incomplete Artin product at one equals the dimension of the invariants, by integral Brauer induction \cite{SeR}, reciprocity and Hecke nonvanishing. Apply this to the endomorphism representation. The removed local Rankin factors are units at one by \S~2.1, so the sum of the squared multiplicities is one.

\subsection{Arithmetic normalizations and real auxiliary fields}\label{subsec:2.3}

On $\mathbb C^\times$, write a character as $z^u \bar z^v$, restricting first to $\mathbb C^\times$ at any real place so that the two exponents correspond to the two embeddings. A unitary cusp $\pi$ of rank $d$ is paired with a real shift $t$ such that at each embedding the translated infinitesimal exponents are distinct integers, so that $\pi|\det|^{t+(d-1)/2}$ is regular algebraic. For an isobaric sum, the same $t$ works across all constituents with a distinct combined list, covering the unitarization of any regular algebraic cusp.

By Luo--Rudnick--Sarnak and M\"uller--Speh as reported in~\cite[\S~1.1, discussion following (1.1) and n. 1]{BB}, sharpening~\cite{JS}, the finite and archimedean unitary generic bounds place every real displacement strictly inside $(-1/2, 1/2)$ from the tempered axis. Because unitarity identifies the contragredient with the complex conjugate and tempered inducing data are unique, displacements for each unitary type occur in opposite pairs of equal multiplicity. At a complex place, nonzero opposite displacements would create a nonzero gap of modulus strictly less than $1$ within an integral spacing, and at a real place the same applies after restricting to $\mathbb C^\times$. Hence the archimedean parameters are tempered: after the real unitarizing twist their exponents are real and come in opposite half-integer pairs on each complex character. This forces $t \in \frac{1}{2}\mathbb Z$ and allows at most one real line at any real place, because every real line restricts trivially there. Regularity persists under base extension and is detected on complex Weil restrictions during descent.

The \emph{arithmetic} roots at good places are the unitary roots scaled by $q_v^{-t}$, on which coefficient conjugation acts literally by Clozel's conjugation theorem~\cite[Th. 3.13]{Cl} applied to the algebraic twist and then undone. At good places, the $j$-th elementary coefficient in arithmetic units equals the unnormalized spherical double-coset eigenvalue with $j$ uniformizers multiplied by $q_v^{j(j-1)/2}$, because the Satake factor $q_v^{j(d-j)/2}$ and the twist factor $q_v^{-j(t+(d-1)/2)}$ combine to this power. At \textbf{all} finite places we use the Tate normalization of the local Langlands correspondence, which is equivariant under field automorphisms~\cite[\S~2.1]{CT} and shifts the algebraic twist by $(1-d)/2$, leaving an exact net shift of $t$ even in even rank.

Consequently, whenever the good Euler polynomials have coefficients in $B$, the entire arithmetic support at every finite place is $\operatorname{Aut}(\mathbb C/B)$-invariant because algebraic conjugates give the same isobaric sum by uniqueness after undoing the twists. If real norm displacements appear prior to identifying constituents, one compares a constituent of extremal displacement against its unitarized dual via incomplete Rankin--Selberg products; its pole sits on the rightmost line while every factor farther inside its convergence region is a unit, so matched pairs peel off inductively, and the same argument works up to finite twists.

Write a finite block in unitary convention as
\begin{equation}\tag{2.2}\label{eq:2.2}
U|\cdot|^b\otimes\operatorname{Sp}(j),
             \qquad |b|<1/2,
\end{equation}
where $U$ is irreducible unitary with finite inertia and $\operatorname{Sp}(j)$ denotes the $j$-dimensional irreducible of the special linear factor. The lists at each length $j$ of
\begin{equation}\tag{2.3}\label{eq:2.3}
U|\cdot|^{t+b+(j-1)/2}
\end{equation}
are separately coefficient invariant. In the Tate convention take the quotient of $\ker N\cap\operatorname{im}N^{j-1}$ by $\ker N\cap\operatorname{im}N^j$ for the monodromy operator $N$. This argument avoids treating the half-norm as rational. All these assertions commute with restriction. A weak match over a field in a solvable Galois closure has the prescribed infinity parameters. Indeed its change to the closure equals the original change there by uniqueness. At a real place the only possible remaining sign is fixed by the determinant, which agrees everywhere by uniqueness for Hecke characters. This argument also supplies the common shift for a weak match originally given only as a unitary sum.

\textbf{Hilbert powers.}

We write $f$ in unitary normalization with finite central character $\epsilon$. The corresponding arithmetic shift is $-w/2$, so that the determinant is $\epsilon(v)q_v^w$. Integer Tate shifts do not affect the oddness test on $w$. Over a totally real field a unitary algebraic central character in this convention has finite order, by its infinity type and finiteness of ray class groups. A non-CM regular algebraic binary cusp has discrete series at the real places by the preceding discussion. We use Newton and Thorne \cite[Theorem A]{NT} on this \textbf{original} field. Put $P_j=\operatorname{Sym}^j f$ for $j\ge1$. In every positive degree $m$ the lift $P_m$ is a cusp with the symmetric parameters everywhere. Its shift is $-mw/2$ and its exponents are a regular arithmetic progression at each embedding. In fact the finite binary parameters are tempered as well. A nonzero real center $b$ in rank two would come from a line, since the opposite center also occurs. Its $m$-th power gives a line of center $mb$ in the all-place lift $P_m$, contradicting the strict bound of \S~2.1 for large $m$. Thus all the symmetric parameters are tempered and the good unitary roots have modulus one.

We use the regular compatible binary system with these good polynomials and distinct labelled Hodge--Tate weights \cite[Theorem 2.1.1 and \S~5.1]{BLGGT}, \cite{NT}. Each member stays irreducible on every open subgroup. To recall the argument, a decomposition into lines would realize the cusp at good places as a sum of Hecke characters by the equivalence between one-dimensional geometric characters and algebraic Hecke characters \cite[Ch. III]{SeA}, impossible by uniqueness. On a normal open subgroup semisimplicity persists. Two equal characters are excluded by the weights. Two different ones would be exchanged and give a quadratic self-twist, by taking opposite signs on the lines. By Chebotarev and prime cyclic transfer the cusp would be induced from a quadratic field, necessarily CM since no real place could split. Thus the connected algebraic image acts irreducibly. Its projective image is $\mathrm{PGL}_2$ since any proper connected subgroup is solvable, hence triangularizable. Its derived group contains $\mathrm{SL}_2$. The symmetric powers consequently remain irreducible on every open subgroup. On any tower of cyclic changes a first splitting would give a finite self-twist, impossible by Schur's lemma on the kernel of the twist and the comparison of good polynomials. This proves persistence of cuspidality, also starting at a field already having an isobaric change, by further change to a common solvable Galois closure.

If $R/F$ is solvable Galois, totally real or CM, every $P_j$ has genuine cuspidal change to each intermediate $D$. Here is a proof for these particular systems. All intermediate fields are totally real or CM by centrality of complex conjugation in a CM normal closure. Change cyclically to $R$. Descend to $D$ through prime cyclic steps, always matching the original restricted Galois system. At one step the upper cusp is invariant by its good spectra. Any descent is regular in the translated shift by restriction at the complex Weil groups. Indeed if the two initial exponents are $u>v$ at an embedding, the list is $(j-i)u+iv$ for $0\le i\le j$. Add the common shift $t=-jw/2$ to obtain integral exponents. For the rank $a=j+1$ unitary descent $\pi$, apply \cite[Thm. A]{HLTT} to the regular algebraic twist $\pi|\det|^{t+(a-1)/2}$. In the Tate normalization \cite[\S~2.1]{CT} the local twist by $(1-a)/2$ leaves exactly the arithmetic shift $t$. Equivalently \cite[Cor. V.4.2]{Sch} applies to the regular $L$-algebraic twist $\pi|\det|^t$ with the same good polynomials. The same normalization applies at real places which become complex, since restriction keeps the list of exponents. Its central character after returning to unitary normalization is finite by the change upstairs. The attached Galois representation agrees on the upper subgroup with the original symmetric system by the good polynomials, and is therefore irreducible. By Schur's lemma the discrepancy below is a character of the cyclic quotient. Correct by that character and repeat.

This proves the good comparisons on all $D$. At finite places away from the chosen coefficient prime the semisimple Weil supports agree with the original restrictions by the semisimplified local-global compatibility theorem of \cite[Theorem~$1^{\mathrm{ss}}$]{Va}, also applied on $F$. In this comparison taking a symmetric power before semisimplification gives the same semisimplified Weil representation as taking it afterwards, by the filtration on the symmetric power. One may change the coefficient prime for each place. Both parameters are tempered by further change to $R$. In a tempered support the exponent $(h-1)/2$ of the longest remaining string identifies its unitary types and multiplicities. Remove the entire strings and repeat. This proves equality with monodromy. At infinity the complex restrictions are prescribed by the common top. The regular binary symmetric list permits at most one real line since the exponents are distinct and an invariant complex character has equal weights on both sides, hence zero after unitary normalization. Its sign is fixed by the determinant, itself prescribed by character uniqueness. This proves the fact. For a modular non-CM elliptic curve over $F$ it suffices to know the good matching with a parallel weight-two Hilbert cusp. Indeed the Tate module has open image by \cite{Se72}, excluding a CM self-twist of the cusp by Schur's lemma on the kernel of the twist. Use good comparison to identify the arithmetic attachment with first cohomology. Its unitary local parameters are tempered, by the Weil bound after potential good reduction and the length-two special representation of the Tate curve up to quadratic twist after potential multiplicative reduction \cite{Sil}, \cite{Ro}. The argument with the semisimple support just given identifies the full parameters. The real plane is determined by weight two. Restoring arithmetic normalization in degree $j$ replaces the unitary variable $s$ by $s-j/2$.

\medskip\noindent \textbf{Lemma 2.2 (simultaneous real auxiliary field).} Given finitely many non-CM elliptic curves over $F$ as in \S~1.1, there is a totally real or CM extension $B/F$ Galois and containing $R$, with $B\cap L=R$, such that on $B^J$ for every solvable $J\le\operatorname{Gal}(B/F)$ all their positive symmetric powers have genuine strong cuspidal realizations. One may replace $L$ in the avoidance condition by any fixed larger finite Galois extension of $F$. One may include non-CM regular Hilbert binary systems, using their prescribed restrictions.

\begin{proof}
Write $R_0$ for $R$ if real and for $R^+$ otherwise. In particular $R_0/F$ is totally real Galois. Apply \cite[Theorem 5.4.1]{BLGGT} with initial extension $R_0/F$ and avoidance field $L$. The restricted first cohomology systems are regular, weakly compatible and polarized by the determinant, with the alternating pairing and multiplier of sign minus at every real place. Absolute irreducibility on every open subgroup follows from \cite{Se72} or from semisimplicity and the endomorphism theorem \cite{Fa}. The same conditions for the Hilbert inputs follow from the binary systems just described. We obtain a totally real extension $B_0/R_0$ disjoint from $L$ over $R_0$, Galois over $F$, on which the systems are automorphic. Take $B=B_0R$. The intersection assertion follows by linear disjointness. The comparison at $B_0$ uses the good attachment and the support argument above, and \cite{NT} there gives all the powers. Passage to $B$ is at most quadratic. On $B/B^J$ repeat the corrected cyclic descent above with the given Galois systems. It uses their invariance at good places and irreducibility after restriction, without presupposing a cusp over $F$ for an elliptic input.
\end{proof}

For later pole comparisons we record the following consequence. For two non-CM curves over $F$ which are not geometrically isogenous, the joint connected derived image of the two binary systems is the product of the two special linear groups. Otherwise the kernel argument for two simple Lie algebras gives a graph. In the projective groups all automorphisms are inner, and the normalizer of the diagonal is the diagonal. Thus the two systems become projectively isomorphic on an open subgroup. The scalar discrepancy has square one by the determinants. After a further quadratic or trivial extension the systems are isomorphic, contradicting \cite{Fa}. It follows in particular that two positive symmetric powers of the different curves cannot become twist-equivalent after a finite extension. Comparing endomorphisms removes the twisting character and the differing weight normalizations. For Hilbert systems the same argument applies under the stated projective independence.

\subsection{Generic roots and odd descent}\label{subsec:2.4}

\medskip\noindent \textbf{Lemma 2.3.} Let $\alpha_v,\beta_v$ be the arithmetic roots of the binary polynomial at a good place $v$. For any fixed number field $B'$ containing the original good coefficients, the places where this polynomial splits in $B'$ have natural density zero. The places where $\alpha_v/\beta_v$ belongs to any specified finite list also have natural density zero. The inverse images of these exceptional sets in any fixed finite extension still have natural density zero.

\begin{proof}
For the ratio assertion apply algebraic Chebotarev \cite{RaJ} to $\operatorname{tr}^2/\det$ on the binary image. It is nonconstant on every component by the special linear subgroup. Alternatively a proper analytic zero set on the compact image has Haar measure zero, and finite Chebotarev applied to neighborhoods gives the claim.

For the splitting assertion enlarge the coefficient field once for the models of \cite[Lemma 5.3.1(3)]{BLGGT}. Choose arbitrarily many sufficiently large rational primes $\ell$ split completely there and in the normal closure of $B'$, in the sets of Dirichlet density one supplied by \cite[Proposition 5.3.2]{BLGGT} for the binary system and its symmetric square. Both are regular and strongly irreducible. The splitting condition has positive Dirichlet density, so the intersection is infinite. This is the only use of Dirichlet density in choosing the auxiliary primes. Use one integral realization over $\mathbb Q_\ell$ at each. The residual binary and its symmetric square are absolutely irreducible, since one may reduce the symmetric lattice. Thus the traceless endomorphisms are irreducible under conjugation.

For all sufficiently large chosen primes the image contains $\mathrm{SL}_2(\mathbb F_\ell)$. In fact otherwise first consider images of order prime to $\ell$. By the prime-to-characteristic Jordan theorem \cite{Col} these have abelian normal subgroups of uniformly bounded index. For this use of Jordan's theorem one can lift the prime-to-characteristic group successively modulo powers of the prime, since the obstruction in second cohomology with additive matrix coefficients vanishes by averaging. The lift is faithful by reduction. Each such abelian subgroup is scalar, since two different weights would preserve the line of diagonal traceless operators. Bounded projective exponent for infinitely many primes would imply the same exponent on all characteristic-zero good ratios by reduction, contradicting the first assertion. For the remaining primes an element of order $\ell$ gives a nontrivial transvection. Conjugation gives one with a different fixed line by irreducibility. The two groups of powers, in coordinates on those lines, give both elementary unipotent groups over the prime field and generate the asserted subgroup.

The commutator of the joint image projects onto each special linear group by perfection. It is their product by Goursat's lemma, since their only simple quotients are the pairwise nonisomorphic projective groups. In each fixed determinant coset of $\mathrm{GL}_2(\mathbb F_\ell)$ a proportion bounded below independently of $\ell$ has irreducible characteristic polynomial. Use multiplication by elements of $\mathbb F_{\ell^2}^\times$ of that norm outside $\mathbb F_\ell$. There are at least $\ell-1$ choices before identifying conjugates in pairs, each class with centralizer of order $\ell^2-1$. Splitting in $B'$ forces splitting in every chosen reduction outside finitely many places. For each fixed $k$ the finite Chebotarev theorem gives an upper bound $(1-c)^k$ for the upper \textbf{natural} density of splitting places of the original field, with $c>0$ independent of $k$. Letting $k$ tend to infinity gives natural density zero. Bounded-degree pullback preserves zero density since norms do not decrease and the number of overplaces is bounded.
\end{proof}

In particular, all bounded positive powers of the symmetric lists remain simple with nonzero trace on this generic set because their traces are geometric sums. Whenever a cusp is already known to restrict from the original source to another field, we pull back the generic set directly from the original field; every absolute degree-$1$ place upstairs lies over one downstairs, and the Galois systems there are restrictions of the original systems.

For elliptic inputs, the same holds over $F$ prior to any automorphic base change: Serre's adelic open-image theorem~\cite{Se72} supplies independent large reductions with rational coefficients so the preceding count applies directly. Writing $a, b$ for the two arithmetic roots, the ratio $a/b$ has bounded algebraic degree, so excluding the finite set of possible roots of unity leaves infinite order on a set of natural density $1$, and the pulled-back pairs retain their interchange over any fixed coefficient enlargement because fixed positive powers of $a$ and $b$ stay distinct.

\medskip\noindent \textbf{Lemma 2.4 (odd descent).} Let $M/Y$ be odd solvable Galois. Suppose that the prescribed powers of a fixed system above have actual strong cuspidal realizations on $M$. The system, its determinant and the power prescriptions are defined over $Y$ by restriction from the initial field. In each positive degree $j$ there is a unique cusp $S_j$ on $Y$ with this change and
\begin{equation}\tag{2.4}\label{eq:2.4}
S_j^\vee\otimes\epsilon_Y^j=S_j,
\end{equation}
where $\epsilon$ is the unitary binary determinant. These choices commute with transport and with cyclic changes after adjoining any tower from $Y$. They are tempered, have the prescribed infinity, and agree with the prescribed lists on a common set of natural density one for every fixed finite list of degrees.

\begin{proof}
At a prime cyclic step the upper cusp is invariant by its prescribed good lists. On its descent torsor the operation in (2.4) has the form $\nu\mapsto\delta\nu^{-1}$ for a character of that step. There is exactly one fixed point since the order is odd. In the general case first use a normal subgroup of prime index. Uniqueness for that subgroup gives invariance for the final step. Uniqueness for the whole group follows from Lemma 2.1 since the square of any ambiguity character would be a relative self twist. After adjoining a tower $T$, the upper family on $TM$ stays cuspidal by irreducibility on open subgroups. Thus the actual changes on $T$ are still cuspidal and give the same choices there. Temperedness is detected on restriction to a finite-index subgroup of the Weil group. Infinity is unchanged since every real place splits in the odd extension. Set $S_0=1$. The determinant in degree one is $\epsilon_Y$ by binary duality and absence of relative self twists. If the binary is genuine, $S_j$ is genuine through degree four by \S~2.7 and uniqueness, using cuspidality after change to $M$.

In arithmetic units the polynomials of $S_j$ are over any number field containing the original good coefficients and determinant values. Indeed $S_j$ is regular in the indicated shift by its infinity parameters. Conjugation over that field, followed by undoing the shift, preserves its upper identification and (2.4) at good places. The duality operation in arithmetic units inverts the roots and multiplies by $\epsilon_Y^j q^{jw}$ in determinant weight $w$. The conjugate has unitary central character since its upper change does. By uniqueness it equals $S_j$. The same arithmetic stability holds at finite exceptional places by \S~2.3, separately on the highest lines. In particular for an elliptic input it holds over $\mathbb Q$.

At the generic places of Lemma 2.3 the common odd power of the two lists has distinct entries. Label the candidate entries by the prescribed arithmetic monomials $a^{j-i}b^i$ times factors $u_i$ of order dividing $[M:Y]$. Enlarge the fixed coefficients to include these possible roots of unity. An automorphism exchanging $a,b$ gives $u_i=u_{j-i}$. Equation (2.4) gives $u_i u_{j-i}=1$, since the powered pairing is unique. Thus every $u_i=1$. This proof permits the initial underlying prime to be replaced by its lift of bounded residue degree.
\end{proof}

This yields the following prime-count consequence. For genuine tempered cusps whose standard or Rankin--Selberg product has no translated contragredient pole, the logarithmic derivative is regular along $\Re s = 1$, while good prime powers of exponent at least two contribute a series converging absolutely on $\Re s > 1/2$. Adding a sufficiently large multiple of the ordinary prime coefficients separately to the real and imaginary parts of the first-prime coefficients (via the conjugate Dirichlet series) allows one to apply the Wiener--Ikehara theorem~\cite{Ko}; subtracting back and summing by parts then gives $o(\operatorname{Li}(Z))$ for the unweighted sum up to norm $Z$.

The same argument handles any bounded virtual list whose incomplete product is meromorphic and locally a unit along $\Re s = 1$. For the second Adams operation we rely on the nonvanishing of both partial twisted squares along $\Re s = 1$~\cite[Theorem 1.1]{Sha}, accounting for their possible poles separately in \S~3. Altering bounded traces on a set of natural density zero contributes $o(\operatorname{Li}(Z))$, and for a finite induction only primes of relative degree one enter the first trace on the base since omitted primes upstairs have count $O(\sqrt{Z})$ in fixed extensions; this justifies projecting prime means with complex coefficients.

\subsection{A phase lemma and absolute degree one}\label{subsec:2.5}

\medskip\noindent \textbf{Lemma 2.5.} Here and below a finite omission can be enlarged to contain all places over finitely many rational primes. Consider a quotient of finite products of completed standard and Rankin functions, in unitary normalization, with integral exponents and total signed degree over the rationals zero. The same argument applies to meromorphic products furnished with (2.1) whose dual is obtained by complex conjugation in the unitary convention and whose archimedean factors are the usual gamma products, with total signed degree zero. Denote the logarithm of its incomplete Euler product by
\[
\sum_{p,k\ge1} a_{p,k}p^{-ks},
\]
with $p$ running over retained rational primes. Assume the logarithm at each fixed $p$ is absolutely convergent at one half and
\begin{equation}\tag{2.5}\label{eq:2.5}
\sum_{j\ge0} M_j^2<\infty,\qquad
 M_j=\sum_{j\le k\log p<j+1}|a_{p,k}|p^{-k/2}.
\end{equation}
Then every $a_{p,k}$ vanishes.

\begin{proof}
On $\Re s=1/2+\eta$ with $\eta>0$ the absolute sum is bounded by $\sum_j M_j e^{-\eta j}$, finite by Cauchy--Schwarz. For any finite subsum with frequencies $\lambda=k\log p$ and coefficients $b_\lambda=a_{p,k}p^{-k/2}$, Gaussian majorization gives, for $T\ge1$,
\[
\frac1T\int_T^{2T}\left|\sum b_\lambda e^{-it\lambda}\right|^2dt
 \ll\sum_{\lambda,\mu}|b_\lambda b_\mu|e^{-T^2(\lambda-\mu)^2/4}
 \ll\sum_j M_j^2 .
\]
For the first inequality majorize the interval indicator by $e^4 e^{-t^2/T^2}$ and take the Gaussian Fourier transform. For the second, group the frequencies into the unit intervals of (2.5) and use $2M_jM_l\le M_j^2+M_l^2$. The resulting constant is at most $C=e^4\sqrt{\pi}\sum_{h\in\mathbb Z}\exp(-(\max\{|h|-1,0\})^2/4)$.

Write $F$ for the incomplete product, $F_X$ for the product over retained primes $p\le X$, and $M_j(X)$ for the mass in (2.5) from $p>X$. On the line $s=1/2+\eta+it$ the same bound applies to the tail of the logarithm, since damping only decreases the masses. For $z\ne0$ put $\Phi(z)=z/\bar z$. The identity $\Phi(e^w)=e^{2i\operatorname{Im} w}$ gives $|\Phi(e^w)-\Phi(e^{w'})|\le2|w-w'|$. As $\eta$ decreases to zero, the finite prime product converges pointwise by local absolute convergence, and $F$ has boundary values off its discrete divisor. Fatou's lemma therefore gives
\[
\frac1T\int_T^{2T}|\Phi(F(1/2+it))-\Phi(F_X(1/2+it))|^2\,dt
 \le 4C\sum_j M_j(X)^2 .
\]
The right side tends to zero independently of $T\ge1$ by dominated convergence in (2.5).

On the critical line the completed equation gives the complete product divided by its conjugate as a constant unit times a linear phase. Removing gamma factors and applying Stirling gives
\[
u e^{iat}t^{ic}(1+o(1)),\qquad |u|=1,\quad a,c\in\mathbb R,
\]
since the signed degree cancels the term in $t\log t$. Deleting the exceptional primes adds finitely many circle phases. They are smooth after cancelling removable points on the circle, since the quotient by the conjugate has modulus one. Include their inverses with the approximants. At a retained $p$ the phase is the exponential of the difference of an absolutely convergent power series without constant term and its conjugate on the unit circle. Its winding number is zero. If any coefficient at $p$ is nonzero, it is nonconstant by Fourier uniqueness. Every Fourier coefficient then has modulus bounded by a fixed $\rho<1$, since equality in the triangle inequality would give a monomial and the coefficients tend to zero.

If a coefficient at $p$ is nonzero, fix $X\ge p$. Take the normalized mean of the approximating phase, including the inverses of the exceptional phases, against $\bar u e^{-iat}t^{-ic}$ on $[T,2T]$. Replace each circle function by its Fej\'er polynomials. They converge uniformly, and the coefficient bounds $1$ and $\rho$ are preserved. By unique factorization at most one frequency tuple cancels the linear frequency $a$. Its contribution has modulus at most $\rho$, even with the factor $t^{-ic}$. Every other term tends to zero by integration by parts. Passing to the uniform limit bounds the limsup of the absolute mean by $\rho$. For the true phase the mean tends to one by Stirling. Cauchy--Schwarz and the preceding tail bound give a contradiction as $X$ tends to infinity.
\end{proof}

\textbf{Application.} For bounded good traces at all powers, equality of first traces at the absolute degree-one places off finite omissions gives (2.5) whenever the logarithm in question is the corresponding signed difference. The terms of absolute exponent two have mass $O(1/j)$ by the elementary prime upper bound on each such interval. Higher exponents are absolutely summable. A finite character can be chosen trivial at one place and ramified at its companions over the same rational prime by Grunwald--Wang \cite{NSW}, allowing order enlargement. New ramification in an unramified comparison makes both factors one, also after pullback along unramified extensions. Consequently the fixed deletion can be kept independent of this choice. This separates individual places when the twists are native to that field, and separates the aggregate over a base place for twists from the base.

\medskip\noindent \textbf{Proposition 2.6.} On all intermediate fields $D$ of a solvable Galois extension $L/F$, let $\Pi_D,\Theta_D$ be unitary isobaric sums of fixed respective ranks. The second can be the trivial line. Compare their good tensor lists with restriction of the tensor list on $F$. Suppose at every place where they differ the lists, after cancelling common terms, have all surviving entries of modulus one. Suppose further that at every good place of absolute residue degree one their traces agree with the prescription. Both hypotheses allow fixed finite exceptions. Then the full good tensor lists agree outside a finite set.

\begin{proof}
For any nested pair in the family the two conditions hold relative to that pair. Indeed taking powers preserves a signed difference supported on the circle, and a place of absolute degree one has degree one down the entire chain. The term \emph{tensor list} requires only ordinary Rankin factors.

We shall compare quotients of signed degree zero whose good logarithms are the indicated differences, with a common character on the target. At an absolute exponent $b=k f(w/p)$ the damped log difference is bounded by a constant times $p^{-b/2}/k$. Terms with $b=1$ vanish. For $b=2$ the unit interval masses are $O(1/j)$ by the elementary upper bound for the prime count, and those with $b\ge3$ are summable. Thus Lemma 2.5 gives equality at each rational prime separately. We can isolate one place of the field supplying the twists by a character trivial there and ramified at its companions over the same rational prime. This follows by weak approximation of square classes or the Grunwald--Wang theorem \cite{AT}. All extensions in the calculation are unramified off the fixed deletion. At newly ramified places both local factors disappear because norms of units are onto in unramified extensions. The fixed deletion is independent of the separating twist.

The proof is by induction on the order of the Galois closure of the inclusion, across all intermediate lists. A composite step splits at a primitive first step, and the rest is finished over the intermediate base, where the closure is smaller. If the first step already uses the full group, the primitive argument applies directly. For a prime cyclic step, cyclic base change carries both lower sums upstairs. There the preceding comparison and the separating twists finish the proof.

Now consider a nonnormal primitive step. Let $K$ be the current base and $P$ the Galois closure, with Galois group $V\rtimes H$ and target field $Y=P^H$. In a faithful primitive solvable permutation group, a minimal normal subgroup is elementary abelian and regular. The point stabilizer $H$ therefore acts faithfully and irreducibly on $V$. Let $J < H$ be a proper subgroup. The comparisons from $Y$ and from $K$ to $P^J$ are then already known: pass from $K$ to $P^{VJ} \subseteq P^V$, and use the smaller group $VJ$. So any prime of $Y$ whose Frobenius in $H$ generates a proper subgroup is already settled, through a place of relative degree $1$ on $P^J$.

The permutation representation on $V$ has a Fourier decomposition
\begin{equation}\tag{2.6}\label{eq:2.6}
\mathbb C[(V\rtimes H)/H]=
        \bigoplus_{[\lambda]\in H\backslash\widehat V}
           \operatorname{Ind}_{V H_\lambda}^{V H}\widetilde\lambda .
\end{equation}
Here $H_\lambda$ is the stabilizer and the tilde extends the weight trivially on it. Projection gives the prescribed good product on $Y$ as a product of genuine Rankin functions over $P^{V H_\lambda}$, twisting one factor by the indicated line. All these smaller comparisons hold by induction. The dimension identity gives signed degree zero on dividing, also with any common twist from $K$. Thus we obtain equality aggregated over each place of $K$ by the first paragraph. If some prime remains, $H$ is cyclic. A cyclic irreducible faithful action is multiplication by scalars in a finite field, so every nonidentity element fixes only zero. A Frobenius fixing a point and generating its stabilizer has just that fixed point and all other cycles of length $|H|$. The latter have trivial Frobenius in the stabilizer after taking this power and are already settled. Cancelling them proves the claim.
\end{proof}

\subsection{Localization and a positive form}\label{subsec:2.6}

Suppose two completed products agree at all good places with their duals and at infinity. If the comparison is available with arbitrary line twists, choose the line trivial at one finite place and sufficiently ramified at every other exceptional place. This kills all the latter local factors and duals, since inertia is finite on each Weil part and local norms map open groups to open groups. Prescribed finite-order local characters can be included, and an unramified unitary part inserted by translation of the variable. If at the remaining place the quotient and its dual are units in $\Re s\ge1/2$, (2.1) makes the quotient a unit everywhere. It is rational in the inverse norm variable and equal to one at zero in that variable, hence identically one. The same applies to an aggregate over a base place. If only the bound on the line $\Re s=1$ is known, reflection gives equality of orders at zero. These arguments allow different conductors.

For local blocks as in (2.2) write $b_k(P,Q)$ for the pole order at zero of $L_k(s,P\otimes Q^\vee)$, extending bilinearly. Put $[P,Q]_k=(b_k(P,Q)+b_k(Q,P))/2$. Clebsch--Gordan and the invariant space for Frobenius give
\begin{equation}\tag{2.7}\label{eq:2.7}
b_k((U,b,i),(V,c,j))=
 \mathbf{1}_{U\simeq V}
  \left(\mathbf{1}_{i=j,\,b=c}+\mathbf{1}_{|i-j|=1,\,b-c=-1/2}\right).
\end{equation}
Indeed the exponents are $b-c+(|i-j|+2a)/2$ for $0\le a<\min(i,j)$ and $|b-c|<1$. The off-diagonal terms join neighbors on disjoint finite paths. Each vertex has at most one neighbor of either adjacent length, since at most one of $b\pm1/2$ belongs to the open interval. A cycle is impossible at a vertex of greatest length. On each path the quadratic form is
\begin{equation}\tag{2.8}\label{eq:2.8}
\tfrac12\left(x_1^2+x_s^2+
                               \sum_{i=1}^{s-1}(x_i+x_{i+1})^2\right),
\end{equation}
including $s=1$. Thus it is positive definite. Here the paths are those on the finite union of the supports in the comparison.

We describe the tests that permit using this form. Suppose the prescribed change $R$ of an actual source and an actual sum $S$ on $Y$ agree at infinity and almost everywhere. Suppose the permutation module for $Y$ over the base is a sum of line inductions from fields already having strong changes of the source. A \emph{test} is a unitary isobaric representation on the base having strong changes on $Y$ and those fields, with bounded Weil parameters and zero monodromy at the place being tested. For the mixed comparison below we take the test tempered at all finite places. To see exactly which functional equations are available, let the base be $F$, let $\pi$ be the source, and write the permutation representation as a sum of inductions of lines $\lambda_i$ from $F_i$. For $\Theta$ equal to the source or the test and $\xi$ any character of $F$ we have, in completed notation,
\[
L_Y(s,R\otimes\Theta_Y^\vee\otimes\xi_Y)
       =\prod_i L_{F_i}\bigl(s,\pi_{F_i}\times
                  (\Theta_{F_i}^\vee\otimes\lambda_i\xi_{F_i})\bigr).
\]
On the left, the restriction $\Theta_Y$ is understood formally when $\Theta = \pi$. At each base place this identity follows from tensor projection and the double-coset decomposition of the decomposition group across all places above it, while the dual identity uses the inverse lines $\lambda_i^{-1}$, which likewise induce to the permutation module. Both prescribed products therefore enjoy functional equations alongside the actual products. For example, on an inducing field the endomorphism product pairs the transferred source against its dual twisted by $\lambda_i$, and the expansion retains the entire local parameter together with the auxiliary $\mathrm{SL}_2(\mathbb C)$ monodromy variable.

Fix a base place $v$ and take the character trivial there and sufficiently ramified at every other exceptional base place, using \cite{AT}, allowing twice a prescribed exponent. This suppresses both factors and their duals there since inertia is finite and norms of open subgroups are open. The remaining mixed ratio over $w\mid v$ and its dual are units for $\Re s\ge1/2$ by (2.2). Their functional equations make the ratio a unit everywhere, since quotients of epsilon exponentials have no divisor. It is rational in $q_v^{-s}$ and one at zero in that variable. Thus the mixed factors agree in aggregate. For the endomorphism ratio the same argument gives a unit at one since the sum of two displacements is greater than $-1$. Reflection gives a unit at zero, hence
\begin{equation}\tag{2.9}\label{eq:2.9}
\sum_{w\mid v} b_{Y_w}(S_w,S_w)
               =\sum_{w\mid v} b_{Y_w}(R_w,R_w).
\end{equation}

Suppose a unitary basic type $T$ of the source is available as a local test, up to an unramified twist. Then the mixed identity fixes its paired multiplicities at each monodromy length and real center. To see this, translate $s$; this reads off the dimension of the intertwiner space against the Weil action on $\ker N$ with endpoints $b + (j-1)/2$. Thus a block $(U, b, j)$ at $w$ contributes
\[
\dim\operatorname{Hom}_{W_{Y_w}}\bigl(T|_{W_{Y_w}},\, U\bigr)
\]
to the pole order at $s = -b - (j-1)/2$. These contributions are summed over completions by Frobenius reciprocity, and vertical shifts absorb unramified twists. Unitarity pairs opposite centers. So the smallest remaining endpoint $e$ has nonpositive center, and it pins down $j$ uniquely through
\[
\frac{j-2}{2} < e \le \frac{j-1}{2}.
\]
Now remove $e$ and its partner $j-1-e$, and repeat. By induction this determines every multiplicity, even when $T|_{W_{Y_w}}$ is reducible. When all original basic types are available, (2.7) yields
\[
\sum_{w\mid v}[S_w-R_w,R_w]_{Y_w}=0,
\]
and subtracting twice this identity from~(2.9) forces equality at every completion by positive definiteness.

In the simultaneous problem, induction on the target degree produces the permutation hypothesis: for $Y = L^H$, pick a subgroup in which $H$ is maximal, pass to its faithful primitive quotient, apply~(2.6), inflate, and induce to $G$. Because the trivial weight is fixed and $|V| > 1$, every orbit on $\widehat{V}$ has size strictly smaller than $|V|$, so every inducing field has smaller degree over the base and only tests for the original source types are needed. For a single target $Y$, the same argument applies whenever all inducing subgroups in its permutation decomposition are subnormal in $G$, so that cyclic towers supply the inducing fields directly, and the tests exist on $Y$.

The same endpoint reconstruction handles signed sums of paired blocks once negatively weighted terms and their opposite-center partners are moved to the opposite side. In particular, at a finite place with trivial monodromy and finite unitary image, testing against the inverse of a line extracts its virtual multiplicity as the pole order at $s = 0$. When the completed equations and good equality hold on all towers with arbitrary native lines, one globalizes a refined prime-cyclic chain one step at a time via Grunwald--Wang~\cite{NSW} while keeping full local degree, prescribes the target line at the top, and thereby determines the multiplicity on every finite-index subnormal local restriction. On any metabelian finite quotient recording the local actions, these tests determine the full virtual character: choosing a weight on the abelian derived subgroup yields a normal stabilizer on whose weight space the derived subgroup acts by scalars, so the image is nilpotent of class at most $2$ and every irreducible is subnormally induced from a line.

\subsection{Low transfers and simultaneous local tests}\label{subsec:2.7}

In small ranks we use the binary tensor product, the tensor product of ranks two and three, the symmetric square and cube, and the fourth power when the cube is cuspidal \cite{Ram}, \cite{GJ}, \cite{KS}, \cite{Ki}. Specifically use the all-place tensor comparisons of \cite{Ki} Proposition 5.1.5 and \cite{KS} Theorems A and 5.1. The tensor with the dual gives the adjoint after removing the trivial line, also by \cite{Ki} Corollary 5.1.7. Use \cite{KS} Theorem B for the cube and \cite{Ki} Theorem 7.3.2 for the fourth. For a binary input of determinant $\epsilon$ the latter's normalized fourth is $\operatorname{Sym}^4\otimes\epsilon^{-1}$, so we restore the factor $\epsilon$. For the exterior square of a cuspidal four we use \cite{Ki} Theorem 5.3.1 with the local theorem \cite{Hen}.

\textbf{The binary and cubic tests.} We use the full character-twist converse in ranks two and three \cite{JL}, \cite[Theorem 1 with no omitted places]{CPS}. In each application take the restricted tensor product given by the prescribed local correspondences. The central character is global by the determinant, initial convergence follows in a right half-plane, and the tests use all unitary characters including imaginary translations. For the finite or unitary Weil inputs boundedness gives local genericity. For a restriction of a unitary generic parameter the exponents remain in the strict range of \S~2.1. The blocks are still unlinked in the sense of the generic classification. Indeed if the center difference permits overlapping integral translates, equal parities force equal centers and different parities force a difference of one half. In the latter case the longer segment contains the shorter. This also verifies genericity after a restriction.

Every finite-image irreducible binary Galois representation with solvable image admits a cuspidal match at almost all places by Langlands and Tunnell~\cite{La,Tu}. To upgrade this to all places, form its local candidate and twist by any unitary character. Brauer induction~\cite{SeR} provides the functional equation and finite-order meromorphy, and on $\Re s > 0$ replacing finitely many exceptional local factors of the entire cuspidal twist by tempered finite-image factors preserves holomorphy. Reflection then gives entireness everywhere, while right-half-plane boundedness, reflection, and Phragm\'en--Lindel\"of supply the vertical-strip bounds needed for the converse theorem.

More generally, by Tate lifting~\cite[\S~1.1 and Theorem 2.1.1]{Pat}, every unitary Weil representation with finite solvable projective binary image is either a sum of lines or a character twist of one of these finite-image binaries. Indeed, determinant-$1$ representatives yield a root-of-unity $2$-cocycle in the discrete trivial module $\mathbb Q/\mathbb Z$, which Tate's vanishing theorem splits by a continuous cochain whose image is finite by compactness.

An irreducible induction of a unitary line from a cubic extension is strongly cuspidal: every character test is a Hecke $L$-function over the cubic field, where a translated pole would extend the inducing line to the base and force reducibility, so the ternary converse theorem applies. In a reducible induction, reciprocity extracts a line summand while in the nonnormal case the permutation module decomposes as $1$ plus a dihedral binary. For a binary or ternary cusp restricted to a nonnormal cubic, the Rankin--Selberg tests against these cubic line inductions are entire except when the cusp is a twist of a dihedral binary, which splits into two lines, or an irreducible cubic induction, which decomposes by Mackey into a line plus a quadratic induction from the closure. The converse theorem therefore gives the exact transfer of~\cite{JPSS} in all cases.

\textbf{The alternating quartic.} We also rely on strong isobaric base change of a binary cusp to the fixed field of an order-$3$ subgroup in an $A_4$-extension. Section~5.1 proves this by realizing a quartic line induction, matching exterior squares over the cubic subfield, and invoking the character converse; for smaller subgroups, decomposing the four-letter action into orbits reduces immediately to Klein, cyclic cubic, quadratic, or trivial steps.

\textbf{Globalization.} Because an arbitrary local twist over a nonnormal field cannot substitute for a restriction from the base, we record the globalization steps explicitly. After removing an unramified twist, any irreducible unitary Weil type has finite image because a Frobenius power centralizing finite inertia acts as a scalar. Finite-order lines globalize by~\cite{AT}, with order doubling permitted in the Grunwald--Wang special case, and local line inductions from quadratic or cubic extensions globalize by polynomial approximation and Krasner's lemma, with Mackey theory supplying strong matches for all restrictions.

For a primitive binary local type, the finite local Galois group is solvable so its projective image is tetrahedral or octahedral. Approximating the defining polynomial of the four-letter point field via Hensel's lemma yields a global permutation group $A_4$ or $S_4$, where the tetrahedral projective embedding extends into $S_4$. Tate's lifting theorem~\cite[\S~1.1 and Theorem 2.1.1]{Pat} and~\cite{AT} then produce a global solvable binary representation whose irreducible restrictions match strongly at all places by Langlands--Tunnell~\cite{La,Tu} and the converse upgrade above. Finally, test availability is preserved under induction through local cyclic towers: one globalizes prime steps one by one via~\cite{AT} with a single prolongation above the given place, which covers every type with abelian inertia, including scalar wild inertia, because an inertia weight extends across its cyclic Frobenius stabilizer quotient.

\medskip\noindent \textbf{Proposition 2.7.} For simultaneous weak changes to all intermediate fields of a finite solvable Galois extension, with the prescribed parameters at infinity, all changes are strong if the original finite basic types are lines, binary types, inductions of lines of degree three or inductions of binary types across a quadratic extension. One can also use the cyclic towers just described. This includes every symmetric power of a binary parameter, with any character twist.

\begin{proof}
The induction on intermediate fields in \S~2.6 applies because $G$ is solvable, so it remains to check the final inclusion for symmetric powers of a binary parameter. Both nontrivial binary monodromy and a sum of two characters yield only lines as basic types, while a finite projective dihedral group produces only types of dimension at most $2$. For tetrahedral and octahedral projective groups, pass to the inverse image in $\mathrm{SL}_2(\mathbb C)$, since scalar multiplication leaves the invariant spaces of a homogeneous power unchanged.

Among constituents trivial on the central sign, the only types beyond dimension $2$ are the ordinary $3$-dimensional irreducibles. In the tetrahedral case, the three nontrivial weights of the Klein four-group form a single orbit, so any irreducible above that orbit is induced from a line on the Klein four-group. In the octahedral case, the same three weights are permuted transitively with stabilizers of index $3$; each weight extends across its cyclic order-$2$ stabilizer quotient so the multiplicity space is again $1$-dimensional, meaning any $3$-dimensional constituent nontrivial on the Klein four-group is induced from a line while any trivial one factors through $S_3$.

For nontrivial central sign, the binary tetrahedral group has only its natural $2$-dimensional representation and its two twists by nontrivial cubic characters, distinguished on a $3$-cycle lift by nonzero trace and exhausting the squared-degree sum $12$. Restricting from the binary octahedral group to this index-$2$ subgroup leaves every irreducible with nontrivial central sign either irreducible or induced from a $2$-dimensional representation, because an invariant plane extends across a cyclic quotient. The same reducibility on the index-$2$ subgroup holds for the Weil action since changing individual matrix representatives is scalar, and Frobenius reciprocity supplies the quadratic induction in dimension $4$.
\end{proof}

\textbf{Independent low tensors.} For two independent binary systems with genuine symmetric cusps in the degrees used, the binary times binary and binary times symmetric square transfers are cuspidal if the necessary powers through twice the two indices are genuine cusps. To see this, write the endomorphism product at the unramified places by Clebsch--Gordan as the product of the pairings of the even powers through twice the two indices, each divided by the corresponding determinant powers. The two degree-zero factors paired together give a simple pole, and all the other terms are units there by \S~2.3 and Rankin theory. Thus the isobaric sum has just one constituent of multiplicity one. On fields carrying descents whose changes to a common upper field have this property, cuspidality follows by change to that field, since no constituent can disappear.

\section{Frobenius conditions and the signs of the traces}\label{sec:3}

We prove Theorem A. Two different uses of descent will be important. Under solvable descent an unknown scalar can survive at a prime. Squaring the local eigenvalues and using a global character removes it. For signed traces we instead choose the field of descent so that the last extension has odd degree. The cost of making that choice can be measured exactly in the finite group.

\subsection{Prime sums and the change of field}\label{subsec:3.1}

Use $q_v$ and $\mu$ as in \S~1.2. All sums may omit a fixed finite set of places. Since $C_m(2\cos\theta)=\sin((m+1)\theta)/\sin\theta$, the characters are orthonormal for $\mu$, monic and of parity $m$. Polynomial approximation gives the signed law from cancellation for every nonempty positive support in the two coordinates. Even polynomials alone give the folded law for a single absolute trace.

Here is the prime projection formula we use. Let $U\le G$, $Y=L^U$, and let $b$ be a class function of $U$. Let $a_v$ be any fixed product of the above traces times a unitary character on the base, with the lists restricted by powering and the character pulled by norm. Then
\begin{equation}\tag{3.1}\label{eq:3.1}
\sum_{q_v\le Z} a_v\,(\operatorname{Ind}_U^G b)(g_v)
     =\sum_{q_w\le Z,\ w\ \mathrm{in}\ Y} a_w b(g_w)+O(\sqrt Z).
\end{equation}
Indeed, the fixed cosets of $g_v$ correspond precisely to the primes of relative degree one, carrying the indicated conjugated element in $U$, whereas all remaining primes lie above norms at most $\sqrt{Z}$ and have bounded summands for fixed data; the same proof applies between any two subfields of a finite Galois closure. For a conjugacy class $x^H$ in $H$,
\begin{equation}\tag{3.2}\label{eq:3.2}
\operatorname{Ind}_H^G\mathbf1_{x^H}
      =[C_G(x):C_H(x)]\,\mathbf1_{x^G},
\end{equation}
so fusion of classes over the base introduces no error when transferring a vanishing statement to an individual relative class, whose natural density over $L^H$ is $|x^H|/|H|$.

We apply the boundary prime argument at the end of \S~2.4 together with its virtual-list variant, noting that modifying bounded first coefficients on a set of natural density zero leaves cancellation unchanged; in the absolute law it is the auxiliary product whose logarithmic derivative is regular along $\Re s = 1$.

\subsection{Simultaneous exchange of roots}\label{subsec:3.2}

For the systems of Theorem A write $(a_i,b_i)$ for the arithmetic pairs, with the common embeddings of the coefficient fields understood. We use two facts. At a set of primes of natural density one, every choice of interchanges of these pairs can be made by an automorphism fixing a prescribed number field containing the coefficients. On a set of the same density we can exclude
\begin{equation}\tag{3.3}\label{eq:3.3}
\prod_i(a_i/b_i)^{u_i}=1
\end{equation}
for any fixed finite list of nonzero integral vectors. Both assertions continue to hold on any one finite extension, with the powers of the original pairs there. The finite exclusions can include all the multiples needed to distinguish monomials under any of the finitely many power maps below.

We supply the simultaneous argument. At one coefficient place the connected projective images are full by \S~2.3. A subdirect Lie algebra for two simple factors is either the direct sum or the graph of an isomorphism, by its two projection kernels. In the graph case innerness in type $A_1$ and the fact that the diagonal in the projective product is its own normalizer identify the systems projectively on an open subgroup. In the elliptic case the scalar relating them has square one by the common determinant. After killing it this contradicts \cite{Fa}. For several factors induct on their number. If projection onto all but one has trivial kernel, the surjection from that product onto the remaining simple Lie algebra factors through a single factor by commutation of the ideals. Thus the connected derived image contains the product of the special linear groups. The same argument works at the other coefficient places. Indeed a projective identification there on an open subgroup gives equality of the algebraic squared traces divided by determinants at all good primes of the corresponding extension. These equalities transport to the initial place, contradicting the product just proved. The same applies after conjugating the common coefficient embedding.

Take the product over orientations of the left side of (3.3) minus one. This is a regular function with determinants inverted. It is nonzero on a dense open set in every component, since the determinant-one directions vary independently. Algebraic Chebotarev \cite{SeA}, \cite{RaJ} gives (3.3) with density-zero exceptions. This also excludes repeated roots and any fixed bounded order of a nonconstant ratio.

For the exchanges use the split reductions of Lemma 2.3 simultaneously at all the chosen coefficient embeddings and over a common Galois enlargement. For each chosen split rational prime we fix a single common coefficient embedding for the entire list of systems, so that graph exclusions compare distinct systems under that common embedding. The integral models of \cite[Lemma 5.3.1(3)]{BLGGT} and the residual irreducibility sets of \cite[Proposition 5.3.2]{BLGGT} are used for each binary and its symmetric square. The finitely many Dirichlet density-one sets meet the complete splitting condition in infinitely many primes. In particular each residual image contains $\mathrm{SL}_2(\mathbb F_l)$ for the sufficiently large primes $l$ selected there. The new issue is the repeated simple quotient at a single prime.

The commutator of the simultaneous residual image projects onto each special linear group. A proper subdirect product of two factors would identify their projective simple quotients. Over a prime field an automorphism of $\mathrm{PSL}_2(\mathbb F_l)$ is projective conjugation. Indeed it permutes the Sylow $l$-groups on the projective line. After projective composition fix infinity, zero and one. Normalizing the translations then forces additivity, hence identity. This permutation action is faithful and its projective centralizer is trivial. The whole simultaneous image normalizes a putative graph, so the projective representations themselves would be identified. Infinitely many such primes would again force equality of the two algebraic squared trace ratios, excluded above. Across distinct large primes the projective simple groups have different orders. Goursat's lemma now gives the full product for the commutator, by induction since a simple nonabelian quotient of a product comes from one factor.

Conditional on the determinants, the matrices are therefore uniform on the product of the corresponding cosets. Both signs of the nonzero discriminant occur with proportions bounded below independently of the determinant and large $l$. For the split case count pairs of distinct entries $a,d/a$ up to interchange. In the nonsplit case count elements of norm $d$ in the quadratic field outside the prime field up to conjugation. Both counts are of order $l$ and the centralizer orders are of order $l^2$. For each nonempty subset of the systems we can thus make the product of the corresponding discriminants nonsquare with probability at least a fixed $c>0$ at each such $l$. If the product were square in the prescribed field all reductions would be square or zero. Chebotarev with $s$ chosen primes bounds the upper density by $(1-c)^s$. Let $s$ grow and take the finite union over subsets. Independence of the square classes proves simultaneous exchange. Pullback preserves exceptional density zero by bounded degree, and (3.3) excludes collisions on powering.

\subsection{Upper cusps and their twisted descents}\label{subsec:3.3}

For a block of indices $I$ and positive integers $m_i$, denote by $P$ the tensor product of the corresponding symmetric powers $\operatorname{Sym}^{m_i}$. Call the block \emph{regular} if at every embedding $\tau$ the sums
\[
\sum_{i\in I} j_i h_{i,\tau} \qquad (0 \le j_i \le m_i)
\]
are pairwise distinct, where $h_{i,\tau}$ denotes the positive gap between the two Hodge--Tate weights; up to a common shift these sums give the Hodge--Tate weights of $P$. By \S~3.2, the compatible system of $P$ remains irreducible on every open subgroup, and the tensor product of the determinant pairings on the symmetric powers has sign $(-1)^{\sum m_i}$ with a common multiplier at every complex conjugation, making these regular polarized systems totally odd.

Because compatibility and crystallinity are preserved under tensor products, \cite[Theorem 5.4.1]{BLGGT} applies simultaneously (as in \S~2.3) to finitely many such blocks and the individual binaries with a prescribed avoidance field. Along solvable descents inside totally real or CM fields, one corrects the attachment at each cyclic step by the corresponding step character as in \S~2.3, needing only the good Euler lists and complex archimedean restrictions. None of these blocks admits a nontrivial finite self-twist even after finite restriction: any Galois intertwiner would act by a scalar on the open kernel of the twist and therefore be trivial, which at a first putative splitting along a cyclic tower guarantees persistence of cuspidality.

Let $M/Y$ be solvable Galois, with a true cuspidal realization $P_M$ of this block. In unitary normalization let $\epsilon=\prod_{i\in I}\epsilon_i^{m_i}$ be its duality multiplier, from the binary determinants. There are a cusp $B$ on $Y$ and finite characters $\nu$ on $M$, $\delta$ on $Y$ such that
\begin{equation}\tag{3.4}\label{eq:3.4}
B_M=P_M\nu,\qquad B^\vee\epsilon\delta=B,\qquad
                         \delta_M=\nu^2 .
\end{equation}
We give the descent argument, including the scalar correction.

First, two cusps whose changes to $M$ are cuspidal and differ there by a finite twist of the above top differ downstairs by a unique finite twist restricting to the specified one. There are no finite self twists at any intervening stage. Such a twist would become trivial on $M$ and a prime-order power would force splitting on the cyclic field it defines inside $M$, contradicting cuspidality on $M$. At each downward cyclic step the comparing character is invariant by uniqueness. Extend it across the cyclic quotient by choosing a root of its value on the appropriate power of a generator lift. The prime cyclic fibre theorem \cite[Ch. III, Theorem 4.2(d)]{AC} supplies the remaining relative character. Iterate.

Suppose the current cusp $B_0$ on $X$ changes to a finite twist of $P_M$, and $X/Y_0$ is the next cyclic step of prime degree $r$. Write $\Gamma_X$ for the absolute Galois group and $s$ for a lift of a generator of the step. Invariance of $P_M$ by the good polynomials and the preceding paragraph give $B_0^s=B_0\eta$ for a finite character $\eta$ of $X$, using $\eta^s(u)=\eta(sus^{-1})$. Then
\[
\prod_{i=0}^{r-1}\eta^{s^i}=1,\qquad \eta(s^r)=1 .
\]
The first follows by iteration. For the second take a good inert prime avoiding the exceptions of \S~3.2 below it. Such primes exist by Chebotarev on $Y_0$ and bounded-degree pullback. A scalar symmetry of the list on $X$ would have order dividing its rank. On powering to $M$ the resulting list has distinct labels and no nonidentity scalar symmetry by (3.3). If the scalar dies on powering, simplicity of the powered entries forces the original permutation to be trivial too. Hence $\eta$ is one on the upper Frobenius. For a Frobenius lift $us^a$ with $0<a<r$, the first identity gives $\eta((us^a)^r)=\eta(s^r)^a$ and also $\eta(s^r)^r=1$. This proves the second assertion.

Take a finite quotient retaining the step and the character on the image $J$ of $\Gamma_X$, and let $Z$ be a finite cyclic scalar group containing its values. On $Z\times J$ use the automorphism
\[
(z,u)\longmapsto(z\eta(u),sus^{-1}).
\]
It fixes $(1,s^r)$ and its $r$-th power is conjugation by this element. Adjoin an operator $t$ acting by this automorphism with $t^r=(1,s^r)$. Equivalently quotient the infinite cyclic semidirect product by the central relation, which has trivial intersection with $Z\times J$. This gives a finite central extension of the chosen quotient by $Z$. Take a representation with the prescribed faithful scalar action by inducing that character of $Z$. Its projectivization on $\Gamma_{Y_0}$ has an ordinary finite lift by Tate \cite[\S~1.1 and Theorem 2.1.1]{Pat}, \cite[Theorem 4]{Se77}. Indeed lift a finite projective image by determinant-one representatives. Their factor set takes values in roots of unity, and after inflation the vanishing of second cohomology with coefficients in the discrete group of all roots of unity removes it by a continuous cochain of finite image. On $\Gamma_X$ the lift differs from the section $(1,u)$ in the representation by a finite character $\mu$. Conjugating in the two realizations gives $\mu^s=\mu\eta$. Thus $B_0\mu^{-1}$ is invariant and descends. This construction corrects the character on the absolute group without requiring a splitting of the finite central extension.

Iterate along the tower. Comparing $B$ with $B^\vee\epsilon$ by the first paragraph gives (3.4). For odd $M/Y$ the torsor argument of Lemma 2.4 applies verbatim to the regular block with multiplier $\epsilon$, giving $\nu=\delta=1$. It needs the invariant cuspidal top and the absence of relative self twists, both verified above.

Return to arithmetic units. At a prime of $Y$ of degree $d$ to $M$ the entries of $B$ have the form
\[
u_{\boldsymbol j}\prod_{i\in I}a_i^{m_i-j_i}b_i^{j_i}
\]
using the roots already powered to that prime. The multipliers have bounded finite order since their $d$-th powers are the given twist. The regular complex type fixes the arithmetic shift, so \cite[Theorem 3.13]{Cl} gives a number field of good coefficients. Include these coefficients, the multiplier values and the necessary roots of unity in the field fixed in \S~3.2. The labels are unique after powering. Interchanging the pairs simultaneously gives $u_{\boldsymbol j}=u_{\boldsymbol m-\boldsymbol j}$. Duality gives $u_{\boldsymbol j}u_{\boldsymbol m-\boldsymbol j}=\delta(v)$. Thus their squares are $\delta(v)$, and in odd descent all multipliers are one. These conclusions hold at density one. We have used no Galois attachment to a cusp over a mixed field.

\subsection{The absolute law and the even moments}\label{subsec:3.4}

We prove A.1. Take the normal closure over $F$ of the test extension $P$ over $T$ in that assertion. It is solvable over $R$. Over $L$ one first adjoins the conjugates of each consecutive cyclic step, giving successive abelian extensions, and then the conjugates of the final solvable extension over $TL$. Enlarge this closure by the simultaneous totally real auxiliary of \S~3.3 over the real part of $R$, adjoining $R$ itself. Denote the resulting Galois field by $M$. It is solvable over the real or CM auxiliary. Use Brauer induction \cite[Ch. 10]{SeR} on $\operatorname{Gal}(M/T)$ for the inflated finite test. By (3.1) it suffices to work with a line on each inducing field $Y$, including the pullback of the native line of $T$. Now $M/Y$ is solvable Galois.

Delete the zero indices and take the nonempty set of remaining coordinates of size $d$. For every vector $\boldsymbol a$ with $a_i=b_i$ or $b_i-1$ write $T_{\boldsymbol a}$ for the tensor of the degree $a_i$ prescriptions. In the regular case all these vectors are regular on their positive supports. Use the simultaneous auxiliary for these blocks. In the second case there are two indices, of half-degrees $(1,1)$ or $(1,2)$ up to permutation. On $M$ the individual symmetric powers are true by \cite[Theorem A]{NT} and cyclic change. Realize the two-factor blocks by the low transfers of \S~2.7. They are cuspidal by the endomorphism calculation of \S~2.7, since the true individual powers through twice the two indices are available upstairs. The trivial vector is represented by the unit line.

For a regular block take $B_{\boldsymbol a},\delta_{\boldsymbol a}$ of (3.4), with all binary determinants trivial. In the low pair case first apply (3.4) to the individual factors, then take the actual low transfer and multiply their scalar corrections. This is cuspidal since its change to $M$ is the twisted cuspidal block by good comparison and uniqueness. It has the specified duality and no self twist by the same upper argument. Thus arithmeticity has only been used on regular factors. Use trivial data at the zero vector.

Let $\Psi_2$ take a character to its value on the square. In the determinant-one representation ring we have
\begin{equation}\tag{3.5}\label{eq:3.5}
\prod_i C_{2b_i}(x_i)
   =\sum_{\boldsymbol a}\Psi_2(T_{\boldsymbol a})
   =\sum_{\boldsymbol a}(-1)^{\sum_i(b_i-a_i)}
                             T_{\boldsymbol a}T_{\boldsymbol a}^\vee .
\end{equation}
The first equality separates the even and odd labels in the symmetric list on each coordinate. The second follows by subtracting the squares of $C_b$ and $C_{b-1}$. On $Y$ form the virtual list
\[
Z=\sum_{\boldsymbol a}\delta_{\boldsymbol a}^{-1}
                                      \Psi_2(B_{\boldsymbol a}).
\]
Its good traces equal those of (3.5) at density one by the last paragraph of \S~3.3. Over $M$ this identity holds on every retained power since the twisting characters cancel exactly.

With one common finite omission, write $\Psi_2=\operatorname{Sym}^2-\bigwedge^2$. The incomplete product of $Z$ with any line $\xi$ is then a quotient of the meromorphic partial twisted square functions, with a Hecke factor for a trivial block. For a block of rank at least two both partial squares are nonvanishing on $\Re s=1$ by \cite[Theorem 1.1]{Sha}, applied with twisting line $\xi\delta_{\boldsymbol a}^{-1}$. Poles are allowed. Additional deleted good factors are units there by the bounded lists. Their product is the twisted Rankin square. When $\xi|\cdot|^{it}\ne1$, holomorphy of the product $L^S(s,B_{\boldsymbol a}\times B_{\boldsymbol a}^\vee\otimes\xi)$ at $1+it$ together with the nonvanishing of both individual factors \cite[Theorem 1.1]{Sha} excludes poles of either square factor on $\Re s=1$. By (3.4), at $1+it$ a pole is possible only if $\xi|\cdot|^{it}=1$, since any residual self twist has finite order by determinants. This applies also to the single Hecke term when the vector is zero. These tests hold on the entire cyclic path to $M$ with the restricted candidates. A self twist there would remain a self twist upstairs or force splitting on the way.

At the possible exceptional point use the second expansion in (3.5) over $M$. The alternating sum of the simple pole orders is $(1-1)^d=0$. Descend one prime cyclic step at a time. The product of the lower functions twisted by all characters of the step equals the upper function by the regular character identity. At the lower exceptional twist all nontrivial step twists are already units there. Hence so is the remaining factor. This argument does not require deciding which square of any individual cusp has a pole. Boundedness of all good roots follows by powering to the top. The prime argument of \S~3.1 gives the claimed vanishing. In particular $C_2(x_1)C_2(x_2)$ and $C_2(x_1)C_4(x_2)$ have mean zero without a condition on the action at two. The singleton case proves the folded law.

\subsection{The partition for signed moments}\label{subsec:3.5}

We work first with any prime $p$. For $g\in G$ write $y=g_p$, the $p$-part in $\langle g\rangle$, and put
\begin{equation}\tag{3.6}\label{eq:3.6}
A=A_y=S_{N\langle y\rangle}(y),\quad
       U_g=A\langle g\rangle,\qquad B_g=gA'.
\end{equation}
Repeated normal closure stabilizes at a subgroup normally generated by $y$ and subnormal in the initial group. It lies in every subnormal subgroup containing $y$, by following its chain. Conversely, a subnormal subgroup of a solvable group containing a normal generator must be the whole group, by the last proper normal step. A generator of the abelianization normally generates a solvable group since a nontrivial perfect solvable quotient is impossible.

Conjugation by $g$ preserves $A$ and fixes the generator $yA'$ of its cyclic $p$-power abelianization. Thus $U_g'=A'$, $U_g/A'$ is generated by $gA'$ and $U_g/A$ is cyclic prime to $p$. Also $A'\le N$. For $z\in B_g$ its $p$-part $t$ belongs to $A$ with $tA'=yA'$ and $tN=yN$. Hence it normally generates $A$ in the same ambient $N\langle t\rangle=N\langle y\rangle$. Intersecting any subnormal chain containing $t$ with $A$ proves $A_t=A$. Consequently $B_z=B_g$, giving a partition equivariant under conjugation.

Suppose $U$ has a normal subgroup $J$ of index prime to $p$, subnormal in $NJ$. If $g\in U$, then $y\in J$ and intersection of chains gives $A_y\le J$. Every line on $U$ has the same value throughout $B_g$. The converse membership holds by the partition. Applying this to every conjugate in the induction formula shows that all such inductions are constant on each part. Conversely on $U_g$ the indicator of $B_g$ is a linear combination of lines by Fourier inversion on $U_g/A'$. The group $U_g$ qualifies with $J=A$ since $NA=N\langle y\rangle$. Inducing the indicator gives the indicator of the union of its conjugate parts times $[D_g:U_g]$, where $D_g$ is the set stabilizer of $B_g$ under conjugation. Each element belongs to a unique translate. This proves exactness of the complex span. A class can be isolated precisely when it contains its part.

For the converse we use the finite fusion lemma proved independently in \S~4.3. For solvable $A$ normally generated by a $p$-element $y$, it gives
\begin{equation}\tag{3.7}\label{eq:3.7}
yA'\subseteq\operatorname{Aut}(A)\cdot y
          \quad\Longrightarrow\quad p\nmid |A'|,\quad C_{A'}(y)=1 .
\end{equation}

If every class can be isolated, apply this observation to $g=y$ in (3.6). Every ambient conjugator taking $y$ into $yA'$ normalizes $A$ by the partition calculation. Conversely $C_{A'}(y)=1$ implies $C_{A'}(g)=1$, since $y$ is a power of $g$. The orbit under $A'$ then fills $B_g$. This is the claimed all-class criterion. Under a surjection taking the chosen residual kernel onto $N$, the successive normal closures and hence every part map onto the corresponding ones below. Thus inflation to any such finite enlargement cannot improve the span.

\subsection{Realizing the signed prime sums}\label{subsec:3.6}

Set $p=2$. For $g$ let $B=N\langle g\rangle$, $D=L^B$. This is a totally real or CM subfield of $R$. The normal subgroup $N\langle y\rangle$ of $B$ contains $A$ subnormally. Thus $L^A/D$ is a tower by solvability and $L^A/L^{U_g}$ is odd cyclic. We explain how to supply the needed cusps even when $D$ has no given modular input.

Let $D_0$ be the real part of $D$. Choose a simultaneous totally real Galois auxiliary $W/D_0$ of \S~3.3 disjoint from $L$ over $D_0$. Put $J=\operatorname{Gal}(W/D_0)$. Over $D$ the compositum has group $B\times J$. Resolve the constant function of $J$ as a rational combination of the permutations on $J/Z$ for cyclic $Z$. Indeed their evaluation matrix on representatives generating each cyclic subgroup up to conjugacy is triangular in order of size with nonzero diagonal. For each term work over $D W^Z$ with the unchanged group $B$. The real field $W^Z$ has the required systems by cyclic descent inside totally real fields. Adjoin $D$ by a quadratic or trivial step. Now change along the tower to $L^A W^Z$, then use odd descent to $L^{U_g}W^Z$. The argument also works for a prescribed further tower over $L^{U_g}$ by avoiding its normal closure in the initial disjointness and changing the actual descents along the tower. Density-one comparisons persist by bounded degree. The auxiliary resolution is legitimate over the inducing field itself since the subgroup in the product is $U_g\times J$, and after the additional tower the group on the auxiliary remains $J$.

For two curves use one cusp for each positive index. More generally partition the positive support into at most two blocks, each regular as in \S~3.3 or a pair of degrees $(1,1)$ or $(1,2)$ in either order. In a low pair make the two individual odd descents first and take their low tensor transfer. The transferred sums are unitary isobaric with bounded good lists. No line occurs in such a pair. Otherwise its standard product twisted by the inverse line would have a pole at one by nonvanishing of the other factors. The corresponding Rankin product could have that pole only for a twisted match of the two inputs, excluded by comparing the ratios of two entries at primes of \S~3.2. For two nonempty blocks a translated dual match between constituents would have rank at least two. Ratios of two distinct entries then give a nontrivial equality between monomials from the two disjoint sets of systems. All lists have distinct entries generically. The finite list of possible equalities contradicts (3.3). This proof cancels the translating character even when it has infinite order.

By the pole and nonvanishing theorems \cite[Lecture 4, \S\S~4.2--4.4, Theorems 4.2 and 4.3]{Co} and \S~3.1 we get cancellation with every line on the field of use. We may multiply by the line in the finite expansion, include the pullback of a line from the original base, then project through the auxiliary by (3.1). This proves A.2 by \S~3.5 and (3.2). For regular Hilbert binaries with finite unitary determinant fix the determinant values, expand their indicators by finite Fourier inversion on the base and divide the pairs by fixed square roots on each compatible class. The same calculation then gives the normalized signed measures. These scalar choices do not affect the nonconstant cancellations.

\medskip\noindent \textbf{Corollary.} In this range the supported moments include three curves in degrees $(m,1,1)$ and $(m,1,2)$ for every $m>0$, and four in degrees $(1,1,a,b)$ with $a,b\in\{1,2\}$, up to permutation. In either triple one can replace the first character by any continuous function of its trace, by polynomial approximation including the zero degree. For elliptic curves two simultaneous single increments already coincide in a proposed regular block with two positive indices. Thus the corollary does not provide unrestricted joint moments.

\subsection{Native lines, the converse, and an abelian enlargement}\label{subsec:3.7}

Assume $A_y\le H$ and $C_{A_y'}(y)=1$ for every two-element of $H$. Then for $g\in H$ the group $U_g$ lies in $H$ and $gA_y'$ is a single $U_g$-class. Induce its indicator to $H$ using (3.2). Every character native to $E$ now pulls up to each of the fields in the expansion. For a tower $T/E$, the image $H_0=\operatorname{Gal}(TL/T)$ in $H$ is subnormal by successive restriction. For $y\in H_0$ as above the intersection $H_0\cap A_y$ is subnormal in $A_y$ and contains its normal generator, hence equals $A_y$. Use the class expansion in the actual group $H_0$. Restriction of characters from $H$ alone could fail to separate two classes fused under $H$. Each inducing field is $TL^{U_g}$, reached by a tower from $L^{U_g}$. The disjoint construction of \S~3.6 applies with the native character pulled from $T$. This proves the first assertion of A.3.

We show necessity for the specified induction method with all finite native characters of $E$. A finite native line is realized after adjoining to $L$ all conjugates of its finite abelian field. This enlargement is still solvable over $R$. The inverse image of a qualifying $U$ still qualifies by taking the full preimage of $J$, and the native line multiplies the pulled line there. This proves the finite span assertion under the two tests. Conversely if the centralizer fails at $y\in H$, (3.7) gives an element of $yA_y'$ not conjugate to $y$ in $G$. The induction of the indicator of $y^H$ separates them by (3.2), contradicting \S~3.5 even after enlargement. Indicators are complex combinations of finite characters. Finitely many enlargements may be combined by compositum.

Suppose instead $A=A_y$ is not contained in $H$. Choose an odd prime $l\nmid |G|$ and realize the split extension by the regular module $V=\mathbb F_l[G]$ over $F$ by Lemma 8.3. The residual kernel is $V\rtimes N$. Lift $y$ in the section and form $\widetilde A$ as in (3.6). It projects onto $A$ and
\[
[V,A]\le\widetilde A'.
\]
Indeed the moving module is its own commutator with $A$ by coprime averaging. Iterated commutation puts it in the subnormal subgroup, and one more commutator gives the inclusion. Let $\alpha$ on $V$ be a primitive $l$-th root raised to the sum of the coordinates indexed by $H$. Its stabilizer is $H$. It extends trivially on the section of $H$ to give a finite native line on $E$. Since $A$ moves it, there is $v\in[V,A]$ with $\alpha(v)\ne1$. At $y$ the induced trace counts fixed cosets. At $vy$ the same cosets contribute numbers of modulus one but the identity coset contributes $\alpha(v)$. The real part has dropped on a single part of (3.6), impossible even under further enlargement. This proves the converse for that method.

We use one more projection principle. Suppose a unitary finite-dimensional Weil representation on $T$ splits into lines over a finite Galois field $Y$. It is an integral sum of inductions of lines from intermediates of $Y/T$. To see this, take one orbit of weights on the Weil group of $Y$. The stabilizer of a weight acts on its space projectively through a finite subgroup $J$ of the relative group. Lift this projective action to the finite central extension of $J$ given by determinant-one representatives. On the fibre product with the Weil preimage the original action is the lift times a scalar line. Apply Brauer induction to the finite lift and project onto the prescribed character of its scalar kernel $Z$. A line on $D$ in this formula contributes zero if it disagrees on $D\cap Z$. Otherwise it extends to $DZ$ using the prescribed scalar, and precisely this extension contributes by induction in stages. Restore the scalar Weil line. The central actions cancel, leaving genuine lines on the Weil preimages of the projected subgroups. Inducing back proves the assertion integrally.

When $N$ is a $2$-group, $N\langle y \rangle$ is a $2$-group and $A_y = \langle y \rangle$, so the native assertion holds over every intermediate field. Applying the preceding projection principle with $Y = TL$ to any finite twist through an extension Galois over $T$ and abelian over $TL$ expresses the twist via intermediate fields $TL^J$ for subgroups $J$ of the restriction image, each a cyclic tower over $L^J$, which proves the abelian enlargement. For simultaneous independence of native line values, assume no nonzero integral monomial in them equals a finite character times an imaginary norm power; composing the norm with the diagonal on id\`ele classes shows that no such monomial becomes an imaginary norm power after finite restriction, the degree-zero term follows from Hecke's prime theorem after finite induction, and Fourier approximation on the torus completes the proof.

\subsection{A limitation of the uniform condition}\label{subsec:3.8}

When the two-element criterion holds for all classes, the subgroup generated by the real conjugations has an abelian normal subgroup of odd order with two-group quotient. Indeed work in the preimage of the central conjugation group on $R$, of order at most two there. The closures of two-elements can be computed in $N\langle y\rangle$ by normality, and the test passes by intersection to the subgroup $D$ generated by the conjugations. For an involution $y$ the derived group of its stable closure has odd order by fixed-point counting. The involution inverts it, since it inverts every value of the bijection $a\mapsto a^{-1}yay^{-1}$. Hence this derived group is abelian. Its characteristic Sylows are subnormal and lie in the normal prime cores of $D$. Modulo their ambient product $A$ of all odd prime cores, the image of each such closure is a subnormal two-group. Thus $D/A$ is a two-group. A Sylow two $P$ is isomorphic to it and is generated by involutions. We have $[A,P]=A$, since the residual direct product could otherwise not be generated by involutions.

For each Sylow $q$-subgroup $B$ of $A$ consider the commutator pairing
\[
\beta: V\times V\longrightarrow W,\quad
  V=B/(B'B^q),\qquad W=B'/([B',B](B')^q).
\]
Its values span $W$. For $t\in P$ repeated commutation puts $[B,t]$ in the derived group of its stable closure, using $[B,t,t]=[B,t]$ by coprime action. Hence $t$ has no nonidentity fixed point there or on any invariant section of $[B,t]$, by fixed-coset counting. In particular it has no fixed vector on the span of $\beta((t-1)V,V)$. For involutions $t,u$ and $v\in(t-1)V$, $w\in(u-1)V$, the value $\beta(v,w)$ is negated by both, hence fixed by $r=tu$. Let $e$ average over $\langle r\rangle$. Bilinearity, equivariance and the vanishing of $e$ on $\beta((r-1)V,V)$ give $\beta(v,w)=e\beta(ev,ew)$. Both involutions commute with $e$ and agree on its image. Thus both arguments are in the negative space of $t$, whose internal bracket is fixed and therefore zero. These moving spaces span $V$ since $[B,P]=B$. Hence $W=0$. The finite $q$-group $B'/[B',B]$ equals its group of $q$-th powers and so is trivial. Nilpotence gives $B'=1$. This proves the limitation and explains why the selected intermediate fields in \S\S~6 and 9 matter.

\section{Induction from cyclic towers}\label{sec:4}

\subsection{Reductions on the finite group}\label{subsec:4.1}

Work with the quotient map $\pi : G \to Q$ of \S~1.3, writing $N$ throughout this section for its kernel $I$ (which need not arise from a real subfield). All characters in the finite-group arguments are complex, and we rely on standard induction, weight-space Clifford theory, Sylow's theorems, and basic solvable-group theory from~\cite{SeR,Is}. A subgroup is \emph{normally generated} by $x$ when it is generated by the conjugates of $x$, and a \emph{primary element} is one of prime-power order (including the identity).

\textbf{Closure.} In the iterative construction of $S = S_G(s)$ from \S~1.2, induction on $i$ shows that the $i$-th iterate lies in the $i$-th term of every subnormal chain terminating at a subgroup containing $s$, so $S$ is indeed the smallest subnormal subgroup containing $s$ and is normally generated by $s$. In a solvable group, normal generation is equivalent to generating the abelianization, because every nontrivial solvable quotient has nontrivial abelianization. For $s \in H \le G$, intersecting subnormal chains yields
\[
S_H(s) \le S_G(s),
\]
with equality whenever $S_G(s) \le H$ (since no proper subnormal subgroup can contain a normal generator), and every surjective homomorphism carries stable closures onto stable closures because normal closures are preserved under surjections.

By Wielandt's join theorem, the join $J$ of two subnormal subgroups of a finite group is again subnormal; for solvable $G$ the proof by induction on $|G|$ is immediate. Choose a minimal normal elementary abelian subgroup $V \triangleleft G$ of prime characteristic $p$. By induction the image of $J$ modulo $V$ is subnormal, and if $JV < G$ then induction inside $JV$ finishes immediately. When $JV = G$, the intersection $J \cap V$ is normal in $G$ and therefore trivial unless $J = G$. For either generating subnormal subgroup $T$, repeated commutators of $V$ with $T$ vanish by subnormality and trivial intersection, so the resulting filtration shows that $T$ acts on $V$ through a $p$-group. Ascending the subnormal chain and using characteristicity of $p$-cores places this subnormal $p$-group inside the normal $p$-core of the action group, which acts trivially by irreducibility of $V$ and the fixed-space lemma. Consequently $J$ centralizes $V$ and is normal in $G$.

\textbf{Auxiliary towers.} Suppose an induction identity~\eqref{eq:1.4} employs auxiliary fields reached by cyclic towers. Pass to a common finite Galois closure containing the base field and all inducing fields, and take invariants under the Weil group of this closure; since all representations are finite-dimensional unitary, passing to the compact closure of the joint image ensures that taking invariants preserves character identities. On each inducing space the quotient block is already trivial on this normal kernel, so any inducing line that is nontrivial there contributes zero on every conjugate coset, and the remaining summands reduce to finite-group induction.

Let $\widetilde{H} \to H$ be the resulting finite surjection with kernel $D$, and take $D$-invariants. For any subgroup $J \le \widetilde{H}$, evaluation at a coset representative identifies the $D$-invariant space on each $D$-orbit of cosets with the $(D \cap J)$-invariants of the inducing space, expressing the character as an induction from the image of $J$. Any surviving line descends because the quotient block vanishes on $D \cap J$, while successive prime cyclic normal steps project to normal steps of trivial or prime cyclic quotient. This reduces to~\eqref{eq:1.4} on $H$, and decomposing the invariant space only decreases block dimensions whenever a dimension cap is imposed.

\textbf{Linear twists.} Call an irreducible character $\rho$ of $H$ \emph{free under twisting} if it admits no nontrivial linear self-twist. By Frobenius reciprocity,
\[
\langle\rho|_{H'},\rho|_{H'}\rangle=
     \sum_{\chi\in\widehat{H/H'}}\langle\rho,\rho\chi\rangle,
\]
so the free irreducibles are exactly the ones that remain irreducible upon restriction to $H'$. If $\rho$ is not free, it admits a linear self-twist of some prime order $p$. On the kernel of that twist, the same formula for the cyclic quotient shows that the squared norm of the restriction equals $p$. The constituents form a single orbit of size $1$ or $p$, with a common multiplicity, and $p$ is not a square. So there must be $p$ distinct constituents, each inducing back to $\rho$. Iterating this reduction restricts the positive assertion to free irreducibles on subgroups.

The examples use a more precise observation. Suppose that on every subgroup a collection of irreducible inputs is prescribed, closed under line twists and under transport by conjugation. Which inputs must be present to give an induction formula on every subgroup? The answer is the following list of free irreducibles, which is necessary and sufficient. For positive formulas, take all of them. For integral signed formulas, take those on subgroups $H$ for which at most one Sylow subgroup of $H/H'$ is noncyclic. For the complex span, take those for which $H/H'$ is cyclic; in this last case rational coefficients suffice.

Here is why. A proper accessible induction is invariant under all twists through its last prime step, so a single free irreducible cannot be such a positive induction. A positive expression for an irreducible has only one summand, since all constituents have nonnegative integral multiplicity. Now fix a free orbit on $H$. Choosing a member identifies its span with the group ring of $D=\widehat{H/H'}$, and we project the ordinary character lattice onto this summand. If the chosen member is not permitted, twist closure removes the whole orbit. Every proper accessible induction projects into the lattice generated by translates of
\begin{equation}\tag{4.1}\label{eq:4.1}
N_B=\sum_{\chi\in B}\chi
               \qquad(B\le D,\ |B|\text{ prime}).
\end{equation}
Indeed use invariance under the last prime step, hence constant coefficients on cosets. Conversely for a whole orbit, induction of the restriction of $\rho$ to the common kernel of $B$ gives exactly $N_B\rho$ by the tensor identity. These are available by induction on the group order when solving the universal problem.

If $D$ is cyclic, evaluating at a generator of its dual kills every sum~\eqref{eq:4.1} while preserving $1$ (including when $D$ is trivial). If exactly one primary factor of $D$ is noncyclic, say at a prime $p$, then reducing modulo $p$, sending all $p$-elements to $1$, and embedding the cyclic prime-to-$p$ part into $\overline{\mathbb F}_p^\times$ defines a ring homomorphism on the coefficient lattice of a free orbit that sends every subgroup of order $p$ to zero and every other prime subgroup faithfully, hence kills every~\eqref{eq:4.1} without killing $1$. This proves necessity, including integrality in the second case.

If $D$ contains a plane $V$ of order $p^2$, then
\begin{equation}\tag{4.2}\label{eq:4.2}
\sum_{\substack{B\le V\\|B|=p}}N_B-N_V=p\cdot1.
\end{equation}
Every nonidentity element of the plane occurs in exactly one line. Here $N_V=\sum_{\chi\in V}\chi$ is itself a sum over cosets of one such line. This proves rational sufficiency. Two different such primes give integral sufficiency by B\'ezout. Multiplying identities by the character in question uses only induction of its restrictions to smaller accessible subgroups. With the prime-step argument this completes all three inductions, including for perfect $H$, where every irreducible must be supplied.

\subsection{Primary elements and scalar action}\label{subsec:4.2}

Suppose $G$ is solvable, $N \triangleleft G$ is normal, and~(1.6) holds. We claim that for every subgroup $H \le G$ and every free irreducible $\rho$ of $H$, the intersection $H \cap N$ acts by scalars, without using any structure of $G/N$. First note that~(1.6) passes to subgroups by intersection and to quotients by any normal subgroup $K \le N$: lifting a primary element to its primary part sends the stable closure $S$ onto the new closure and maps $S' \cap N$ onto the corresponding intersection because $K \le N$, so the commutator map
\[
a \longmapsto a^{-1} x a x^{-1}
\]
remains surjective, and hence bijective, on the quotient image of $S' \cap N$.

We may therefore replace $G$ by $H$ and assume $\rho|_{G'}$ is irreducible. Let $V \triangleleft G$ be abelian normal and contained in $N$, and pick a weight $\alpha$ of $V$ with stabilizer $I$. For any primary element $x \in I$, put $S = S_G(x)$ and $T = V \cap S$. Because the commutator map above is bijective on $T \cap S'$ and $x$-invariance forces $\alpha$ to kill $T \cap S'$, the restriction $\alpha|_T$ factors through $S/S'$ and is therefore $S$-invariant.

The ratios $(s\alpha)/\alpha$ for $s \in S$ lie in the dual of $V/T$. Repeated commutation down a subnormal chain for $S$ equips $V/T$, and hence its dual, with a filtration whose quotients carry trivial $S$-action. Refining each primary part to prime-order factors shows that the automorphisms preserving this filtration act through a group of that prime-power order, so the semidirect product of the dual by the image of $S$ embeds into a product of primary semidirect products and is nilpotent. Together with the action, the cocycle $s \mapsto (s\alpha)/\alpha$ defines a homomorphism of $S$ into this nilpotent group whose image is normally generated by the image of $x$ and hence generated by it, because maximal subgroups of finite nilpotent groups are normal. Since the ratio vanishes at $x$, it vanishes on all of $S$, giving $S \le I$.

Every element of $I$ is the product of its primary parts, so $I$ is the join of these subnormal closures and is subnormal in $G$. A proper stabilizer would induce $\rho$ from its weight space and produce a linear self-twist through a last prime step, contradicting freeness; hence every abelian normal $V \le N$ acts by scalars.

Pass modulo $N \cap \ker\rho$ so that $\rho$ is faithful on $N$, whence every abelian normal subgroup of $G$ in $N$ lies in the cyclic center $Z = N \cap Z(G)$. If $N > Z$, pick a minimal nontrivial $G$-normal subgroup $D/Z \le N/Z$, which is elementary abelian of some prime characteristic $p$. Commutation on $D$ defines a nonzero, nondegenerate alternating pairing into $Z[p]$. The image of $G$ on $D/Z$ cannot be a $p$-group because an irreducible $p$-group module in characteristic $p$ is $1$-dimensional and trivial, so one may lift a prime-order element of order $q \neq p$ to a $q$-element $x \in G$. By coprime averaging, the moving space of $x$ on $D/Z$ is nonzero, nondegenerate, and equal to the image of every positive power of $x - 1$; repeated commutation down a subnormal chain therefore places lifts of this moving space inside $D \cap S_G(x)$. Any pair with nonzero pairing yields a nonidentity commutator in $Z \cap S_G(x)'$ fixed by $x$, contradicting~(1.6) and proving the claim, while for $N = G$ all free irreducibles are lines and prove sufficiency in B.1.

\subsection{Fusion and the converse for lines}\label{subsec:4.3}

Suppose $A$ solvable and normally generated by a $p$-element $y$. We prove that if $yA'$ is contained in the automorphism orbit of $y$, then $p\nmid |A'|$ and $C_{A'}(y)=1$.

The orbit hypothesis implies all elements of the coset have $p$-power order. Hence the centralizer in $A'$ is a $p$-group, since multiplying $y$ by a nontrivial commuting element of coprime order would violate this. It suffices to prove $p\nmid |A'|$.

Suppose otherwise. Factor out a characteristic subgroup of $A$ contained in $A'$ maximal among those leaving the derived quotient of order divisible by $p$. The hypothesis passes to this quotient since automorphisms descend and the old coset maps onto the new one. Retain the names $A$ and $y$. Choose a minimal nontrivial characteristic subgroup $V$ in $A'$, characteristic here in $A$. It is elementary abelian by solvability and minimality. Its characteristic must be $p$ and $|A'/V|$ must be prime to $p$ by the maximal choice. Thus
\[
A'=V\rtimes H
\]
for a Hall subgroup $H$ of order prime to $p$. All such complements are conjugate by $V$ by Schur--Zassenhaus. They are also the Hall subgroups of that prime set in $A$, since $A/A'$ is a cyclic $p$-group.

\textbf{Counting fixed complements.}

Let $\Omega$ be this set of Hall subgroups. The number fixed by an element is unchanged under automorphisms. Its average over $yA'$ is exactly one, since $A'$ is transitive on $\Omega$. Indeed for each point exactly $|A'|/|\Omega|$ elements of that coset fix it by orbit-stabilizer. Hence $y$ normalizes a unique member $H$, which we now choose in the preceding display.

On $V$, averaging over $H$ gives
\[
V=C_V(H)\oplus [V,H] .
\]
Both summands are $y$-invariant. If $[V,H]\ne0$, this space in characteristic $p$ has a nonzero vector $v$ fixed by $y$, by its $p$-power order. Then the conjugate of $H$ by $v$ is fixed by $y$ as well. The two complements are distinct. Indeed any element of $V$ normalizing $H$ centralizes it, since their commutator belongs to the trivial intersection. The chosen vector lies in the complementary moving summand. This contradicts uniqueness. Hence $H$ centralizes $V$.

Now $A'=V\times H$, so $H$ is characteristic in $A'$ and normal in $A$. The quotient $A/H$ is a $p$-group normally generated by the image of $y$, hence cyclic since every proper subgroup is contained in a normal maximal subgroup. This forces $A'\le H$, contrary to $V\ne1$. This proves the lemma.

For clarity consider a solvable normal subgroup $N$ of an arbitrary finite group $G$ and set $A=S_{N\langle y\rangle}(y)$. For $z\in yA'$ its $p$-part has the same image as $y$ both in $A/A'$ and in $G/N$. It normally generates $A$ and has the identical stable closure in the identical ambient group. Thus any conjugator in $G$ taking $y$ into $yA'$ normalizes $A$. Fusion of the entire coset in $G$ implies the hypothesis just proved. This is also the fusion statement used for (1.2).

For a line induced from a subnormal subgroup of solvable $G$, and now $A=S_G(x)$ with $x$ arbitrary, the trace is constant on $xA'$. Every member normally generates $A$. Thus each conjugated inducing subgroup containing one member contains $A$, and the line has the same value at each member. If all characters of $G$ alone are in this span, character separation gives fusion of each coset in $G$. Taking $x$ primary gives (1.5). This completes B.1. Applying the proved positive result on $A$ itself, the same separation there shows $C_{A'}(x)=1$ for every $x$, since the conjugacy class is its $A'$-orbit. The line criterion passes to quotients by \S~4.2.

\textbf{Native characters.} This elementary consequence explains the field of origin in B.1. For solvable $L/F$, all inductions of finite-order native lines from $E=L^H$ to $F$ lie in the complex span of tower-line inductions if and only if $H$ is subnormal, even allowing new towers. The forward implication can be detected with one fresh prime.

Suppose $H$ is not subnormal. Some $x\in H$ has $S=S_G(x)$ not contained in $H$, by \S~4.1. Put $\Omega=G/H$ and choose an odd prime $p$ not dividing $|G|$. Choose a fresh prime of $F$ splitting completely in $L$ and in the $p$-th cyclotomic extension. Prescribe a character of $E$ of order $p$ ramified at one prime above it and trivial at all the other primes above it, by the tame units and prime-exponent Grunwald--Wang. Restrict to $L$. The conjugate characters indexed by $\Omega$ are independent, since their inertia supports over this split prime are nonempty disjoint sets. The normal closure including $L$ has group
\[
\widetilde G=V\rtimes G,\qquad V=\mathbb F_p^\Omega .
\]
Indeed the action on the embeddings of the cyclic extension over $E$ gives an embedding into this wreath product by labelling the cyclic fibres, and independence gives its full order. Equivalently choose coset representatives and use the usual induced monomial matrices with entries in $\mu_p$, recording the $G$-image as well. In these coordinates the induced trace at $(v,g)$ is
\[
\sum_{b\in\Omega^g}\zeta_p^{v_b}.
\]

Take $y=(0,x)$ and $\widetilde S=S_{\widetilde G}(y)$. Its image is $S$. On $V$ the commutator submodule $[V,S]$ is the sum of the augmentation modules on the $S$-orbits, with $[[V,S],S]=[V,S]$ by coprime averaging. Iterated commutation with $\widetilde S$ puts this whole submodule inside $\widetilde S$, and one more commutation puts it inside $\widetilde S'$. Choose $a\in S$ with $aH\ne H$. Then
\[
d=e_H-e_{aH}\in\widetilde S'.
\]
At $y$ the trace is the number of fixed cosets. At $dy$ its real part is strictly smaller, since at least $H$ is fixed and its term has become a nontrivial $p$-th root while no other term increases in real part. The constancy just proved precludes every indicated finite formula, even after enlarging the group. The invariants argument of \S~4.1 includes infinite-order inducing lines. Conversely subnormality already gives the desired tower.

\subsection{Central kernels above four letters}\label{subsec:4.4}

We need to know exactly how much of a scalar character can be removed by twisting. First consider a finite central extension $D$ of a subgroup $B$ of $S_4$, with central kernel $Z$.

\medskip\noindent \textbf{Lemma 4.1.} Let $D$ have a central kernel $Z$ over $B=A_4$ or $S_4$. Write $V$ for the Klein subgroup, $U$ for its full inverse image. Write
\[
C=[U,U].
\]
The alternating commutator factors through $V$ and has values of order at most two since squares in $U$ are central. Since $V$ is a plane, $C$ is trivial or of order two. We claim
\begin{equation}\tag{4.3}\label{eq:4.3}
D'\cap Z=C .
\end{equation}
To see this, divide by $C$, so that $U$ becomes abelian. In this quotient every line on the image of $Z$ has four extensions to the image of $U$, and $D/U$ acts on them. A three-cycle fixes exactly one of the four, because on the differences it permutes the three nontrivial Klein characters. Since the subgroup of order three is normal in $D/U$, the chosen extension is invariant. Then extend across the inverse image of each cyclic Sylow subgroup of $D/U$, where $D/U$ is cyclic three or symmetric three. An invariant character extends across a cyclic quotient by choosing the required root of the generator power. Now take determinants of the inductions to $D$. On $U$ these restrict to powers of the character by the Sylow indices, since conjugates give the same character. These indices have greatest common divisor one, so the character extends to $D$. This proves (4.3) by separation on $Z$, and the argument works for a finite central kernel of any size.

If the image $B$ is a proper subgroup of $A_4$ or a subgroup contained in a point stabilizer or a Sylow two of $S_4$, two more observations suffice. A central extension of a two-group is nilpotent. A central extension of a subgroup of $S_3$ has derived group mapping isomorphically to the derived group of its image, by the same Sylow extension argument applied to the central subgroup directly. All subgroups of either kind have the line property of B.1. In the symmetric-three case the derived subgroup is cyclic of order three or trivial, with inversion by a transposition whenever it is nontrivial. A normal generator necessarily acts by this inversion if its stable closure projects onto $S_3$.

Suppose $C\ne1$. If $B=S_4$, the group $D'$ maps onto $A_4$ with kernel $C$. If $B=A_4$, its derived group maps onto $V$ with kernel $C$. In either case the subgroup of $D'$ over $V$ is quaternion of order eight. Indeed it has order eight, its commutator is $C$ by taking lifts of a basis, and it has an automorphism permuting the three nonzero classes modulo $C$. All six outside the center have the same order, precluding dihedral. For $B=S_4$, $D'$ is therefore the semidirect product of this quaternion group by a cyclic three permuting the three axes. The splitting follows from a Sylow three and the order count. This description needs no classification of arbitrary Schur covers.

Here and below for a subgroup of $D$ projecting onto $A_4$ or $S_4$ the commutator test has exactly the same value $C$, since it can lift the two basis vectors. For $C=1$ the corresponding derived images are ordinary $V$ and $A_4$. In particular when the base group is $\mathrm{GL}_2(3)$ its derived group is $\mathrm{SL}_2(3)$. Indeed determinant kills the derived group, and the upper and lower elementary unipotents are commutators with diagonal reflections and generate the special linear group. The Klein lifts in the special linear group are quaternion, since its unique involution is minus identity and the action on the four lines realizes the alternating quotient. This places both matrix groups in the nontrivial alternative.

This covers the smaller images as well. An intransitive subgroup stabilizes a point or is contained in a two-group preserving an orbit of size two. A transitive proper subgroup has order four, eight or twelve, and in the last case is $A_4$.

\medskip\noindent \textbf{Lemma 4.2.} Suppose a free irreducible on a group $H$ has projective action through such a $D$. Its degree is one, two, or three. The last possibility is the ordinary standard three of $S_4$ up to a line, and is induced from a line of index three.

\begin{proof}
Any element commuting projectively with $\rho$ induces a linear self-twist by conjugation with its matrix; freeness forces this character to be trivial, so the matrix is scalar by Schur's lemma and the projective action factors through $B$. A $2$-group image has nilpotent finite linear preimage, where \S~2.6 and \S~4.1 force a line, and a projectively cyclic derived image has commuting lifts so irreducibility on $H'$ again forces a line.

For $B = A_4$ or $S_4$, form the central extension of $B$ consisting of pairs of labels in $B$ with their representing matrices in the finite image of $H$. If lifts of a Klein basis commute, then~(4.3) extends the scalar character across this group, and removing it leaves an ordinary representation of $B$. The cubic action on the three nontrivial Klein weights is transitive: over $A_4$ the stabilizer is the Klein group itself and produces a cubic self-twist, whereas over $S_4$ the stabilizer quotient is cyclic of order $2$, so each weight extends with multiplicity $1$ and yields the two sign-twists of the standard $3$-dimensional representation, induced from index $3$. Trivial Klein action returns to the cyclic-derived case.

If the Klein commutator is nontrivial, normalizing a basis of anticommuting generators to have square $1$ produces the standard diagonal and exchange matrices spanning $M_2(\mathbb C)$. Because $H$ normalizes this subalgebra and every automorphism of $M_2(\mathbb C)$ is inner, the representation decomposes projectively as a tensor product of this $2$-dimensional factor with a multiplicity space whose projective action factors through $B/V$. For $B = A_4$ the quotient $B/V$ is cyclic and irreducibility forces a $1$-dimensional multiplicity space, while for $B = S_4$ restricting first to the preimage of $A_4$ preserves irreducibility because it contains $H'$, again leaving degree $2$.
\end{proof}

\subsection{Simultaneous covers and the scalar character}\label{subsec:4.5}

Let $Q\le D_4\times D_3$ with $D_4,D_3$ central extensions of $S_4,A_4$ respectively. Assume (1.6). For a subgroup $H$ put $K=H\cap N$, $\Delta=\pi(H)$, and let $B\le S_4\times A_4$ be the permutation image with projections $B_4,B_3$. Let $\rho$ be a free irreducible on $H$. By \S~4.2 divide out $K\cap\ker\rho$. Now $K$ is central since its commutators are in $K$ and killed by $\rho$. The kernel $M$ of $H\to B$ is also central. Indeed it is central modulo $K$ so its operators commute projectively with every matrix. By the self-twist argument they are scalar, and their commutators lie in $K$. Denote the scalar character of $M$ by $\chi$. To obtain an ordinary block on $\Delta$ it remains to show that $\chi$ kills $H'\cap K$.

If either permutation projection is abelian, the kernel of projection to the other factor is central in $B$. Thus the projective action factors through that other factor by the same self-twist argument. Lemma 4.2 applies. Suppose both projections are nonabelian. Then $B_3=A_4$. A nontrivial common quotient other than the full $A_4$ would have to be cyclic three, by the normal subgroups of $A_4$. If $B_4$ is nonabelian it is $S_3$, dihedral of order eight, $A_4$ or $S_4$. Only $A_4$ can have the indicated nontrivial common quotients, by abelianization and orders. Goursat therefore leaves, besides the direct product, the graph of an automorphism of $A_4$ or the subgroup of $A_4\times A_4$ identifying the two cubic quotients by some isomorphism. The graph is the single-factor projective calculation again. In the latter case the normal elementary subgroup of order sixteen is acted on by a common cubic and no nonzero vector is fixed. We treat this case below.

\textbf{Direct product.} Suppose $B=B_4\times B_3$. The restriction to $H'$ is irreducible. The scalar commutators across the two factors define a bicharacter, hence vanish when one argument belongs to the derived group of its factor. In particular the operators above $B_4'$ commute with those above $B_3'$. Together they act irreducibly since $H'$ projects onto their product and the kernel acts by scalars. Thus the space is the tensor product of two irreducible spaces for the respective finite linear preimages. Take an isotypic component for one, which is preserved by the other, and use its multiplicity space.

Every lift of the whole first factor commutes with the second derived action, so acts on the first tensor factor alone. Likewise for the second factor. In particular all cross commutators act trivially, even when the abelianizations have a common prime. Taking projective actions, the representation is exactly the product of the two projective representations of the factors, each irreducible on its derived action. By Lemma 4.2 applied to the corresponding finite linear preimages, the four-letter symmetric side supplies at most a line, a binary, or an ordinary cubic induction up to twist. The alternating side supplies at most a line or a binary. Indeed the ordinary alternating three restricts reducibly to the derived group. This rules out a three by three tensor.

\textbf{Common cubic.} In the linked cubic case put $V=V_4^{(1)}\times V_4^{(2)}$, the two Klein groups. Then $B=V\rtimes C_3$ and $B'=V$. A generator $u$ acts fixed-point-freely off zero on $V$. The lifts of $V$ act irreducibly by the hypothesis on $H'$. Their commutator on the space gives an alternating binary form on $V$, identifying scalar signs with the field of two elements. Elements in the radical lift to scalar operators by Schur. The resulting projective elementary group $W$, the quotient by that radical, has the nondegenerate form. The matrices representing its labels are an endomorphism basis since conjugation gives distinct characters on these lines by nondegeneracy and the span is the full matrix algebra by irreducibility. Thus the rank is $2^{\dim W/2}$, at most four. The cases of rank one and two are available directly.

In dimension four write $\langle\ ,\ \rangle$ for the form and use $u+u^{-1}=1$ on $W$, since $u$ has order three and no fixed vector. There exists $v$ with $\langle v,uv\rangle=1$. Otherwise polarizing gives
\[
\langle v,(u+u^{-1})w\rangle=0\quad(v,w\in W)
\]
contrary to nondegeneracy. Both the plane $\operatorname{span}(v, uv)$ and its orthogonal complement are therefore $u$-stable and nondegenerate. By the anticommuting-pair argument of Lemma 4.2, the operators associated with these two planes generate two commuting $2 \times 2$ full matrix algebras, each normalized by the whole group because $V$ acts projectively by commuting operators and the cubic generator preserves both planes. Consequently, the representation is projectively a tensor product of two binary actions with solvable images: once the conjugation action on the first matrix algebra is implemented by an invertible $2 \times 2$ matrix, the remaining factor commutes with that algebra and therefore acts solely on the second tensor factor. Note that this decomposition does not require the original coordinate planes to be nondegenerate.

\textbf{Removing the scalar.} We claim that $\chi$ is trivial on $H' \cap K$; the case of trivial projective image is immediate. In every nontrivial projective factor of the preceding cases, the labels belong to $A_4$, $S_4$, or their linked cubic product, so one may pull back the special linear group along the projective map to obtain a finite central extension. Any $k \in H' \cap M$ is a product of commutators in $H$ with trivial total label, whose scalar value in each factor equals the product of the corresponding commutators in that central extension (evaluated on arbitrary lifts); for a tensor product of factors one takes the product of the scalar values, since lifts in the original operators differ from tensor representatives only by scalars that cancel from every commutator.

For each individual four-letter factor, the intersection of the derived subgroup with the scalar kernel is generated by a single Klein commutator by~\eqref{eq:4.3}. In the cubic diagonal case, take the preimage of $V$: modulo the commutators of lifts of $V$ this preimage becomes abelian, and every character of the central kernel extends across it because the extension torsor has difference group $\widehat{V}$, on which the cubic generator acts fixed-point-freely off zero, producing a unique invariant extension that then extends across the cyclic quotient. On the two-coordinate group $D_4 \times D_3$ itself, commutators between distinct Klein coordinates vanish identically because lifts in distinct factors commute.

Next we verify a relation simultaneously in its quotient and operator coordinates. For $k \in H' \cap K$, the image of $k$ in every factor of $D_4 \times D_3$ is trivial. Consider the factors of $B$ that contribute nontrivial projective actions to $\rho$. When only one four-letter factor is effective, pick a lift $t \in H$ of a $3$-cycle in that factor and pass to its $3$-primary part (using the transported $3$-cycle in a graph, and allowing an arbitrary second coordinate when the second projection is abelian). Because $t - 1$ is invertible on the effective Klein group, iterated commutators with $t$ lift that entire Klein group into $S_H(t)$; taking at least one commutator makes these lifts trivial in an abelian second coordinate, while for an independent nonabelian second factor one starts from elements already trivial there (and in the graph case one uses the graph of the Klein group).

For two direct nontrivial factors choose $t$ projecting to a three-cycle on each. Take its three-primary part, which still projects to those cycles. One lifts the direct product of Klein groups in the same way. In the linked cubic case use a three-element above its cubic generator. Let $A$ be the resulting elementary subgroup of $B$ (one plane, a graph plane or two planes). All labels in $A$ lift to the stable closure by this argument. Whenever a product of commutators of $A$-labels is trivial in the given quotient, those lifts yield an element of $S_H(t)'\cap K$. This element is central in $H$, hence trivial by (1.6). Thus \textbf{all} scalar commutator relations on $A$ true in $\Delta$ hold on the operators of $\rho$.

To justify that this settles the original $k$ without using any arbitrary lifting of a relation, take the simultaneous central extension of the effective permutation group given by the fibre product of the quotient and operator extensions. For a single effective factor with the other projection abelian or discarded, just retain the corresponding quotient coordinate and operator. By (4.3) the word for $k$ in this fibre product has the value of a product of Klein commutators there. The quotient coordinate value is identity. Thus the operator coordinate is one by the preceding test on lifts trivial in the discarded permutation coordinate. This also works over a graph by using both quotient coordinates as one central extension of that graph. In the direct product case apply (4.3) to each simultaneous factor separately. A commutator relation on either Klein plane has lifts trivial in the other permutation coordinate, so can be tested separately. In the linked cubic case apply the argument above to the simultaneous extension over the full linked group. All the needed commutator labels are in $A$. This proves $\chi(k)=1$ in every case.

Consequently $\chi|_K$ extends to a line on $H$ by extending from the image in $H/H'$. Removing that line gives an ordinary irreducible of $\Delta$. For a line the conclusion is immediate. By \S~4.1 the resulting positive assertion holds on all subgroups, with degree bound six.

\subsection{Centralizer counts and lifting}\label{subsec:4.6}

Assume now the span condition of B.2 on every subgroup. Let $S\le G$ be normally generated by $x$, write $\Delta=\pi(S)$ and $I_0=S'\cap N$. Every element of $xI_0$ normally generates $S$, so all proper accessible inductions in $S$ vanish on this coset. The remaining terms are constant there by (1.4). Character separation therefore puts $xI_0$ inside one class of $S$. Since $S=\langle x\rangle S'$, this class is the $S'$-orbit of $x$. Its intersection with $xI_0$ has size
\[
\frac{|I_0|\,|C_{\Delta'}(\pi(x))|}{|C_{S'}(x)|}
\]
by counting the conjugators in the inverse image of the indicated centralizer. Hence
\begin{equation}\tag{4.4}\label{eq:4.4}
|C_{S'}(x)|=|C_{\Delta'}(\pi(x))| .
\end{equation}
We will prove that the natural map between these centralizers is an isomorphism. Equality of orders alone for this one pair does not establish injectivity.

First take the case of a \textbf{single} central cover of a subgroup of $S_4$. Write $D=\Delta$ and $B$ for its ordinary image, $b$ the image of $x$, and $Z$ its central kernel. If $B=A_4$ or $S_4$, define $e=1$ for trivial and $e=2$ for nontrivial commutator of two Klein basis lifts in $D$. Equivalently $e=|D'\cap Z|$ by Lemma 4.1. If $B=S_4$ this $e$ is also the value in any subgroup projecting onto the alternating group, because lifts of a fixed Klein basis have the same commutator. The right side of (4.4) is given by
\begin{equation}\tag{4.5}\label{eq:4.5}
\begin{array}{c|c|c}
 B&b& |C_{D'}(\pi(x))|\\\hline
 \text{neither alternating nor symmetric on four letters}&
                \text{any normal generator}&1\\
 A_4&\text{three-cycle}&e\\
 S_4&\text{transposition}&2\\
 S_4&\text{four-cycle}&2e .
\end{array}
\end{equation}
The first row follows from the line property in Lemma 4.1. The second follows since the ordinary Klein action has no nonzero fixed point. In the last two rows for $e=1$ use the ordinary double transposition, the only nonidentity fixed element of $A_4$. For $e=2$, any centralizing element must lie above this double transposition or the identity, hence in the quaternion subgroup of $D'$. The kernel of order two is central. A four-cycle lift centralizes the two lifts in $D'$ of its square, since they differ from its actual square by central factors in $D$. Hence the centralizer has order four. A transposition swaps two of the three quaternion axes. Its action on the quaternion subgroup has square identity since the square in $D$ is central. If $i$ is a generator of one exchanged axis and $j$ its image, the product $ij$ is sent to $ji=-ij$. Thus neither of the elements above the fixed axis commutes. This gives order two. The calculation uses no restriction on the order of an arbitrary scalar in $D$.

For the first row of (4.5) the centralizer in $I_0$ is trivial already by (4.4). In particular \textbf{every subgroup of $G$ whose four-letter image misses the alternating group} has B.1, since the same row applies on all its subgroups. For the second row with $e=1$ there is likewise nothing to lift.

Let $B=A_4$, $e=2$. Take the three-part $t$ of $x$. Then $P=S_S(t)$ projects onto $A_4$, since the image of $x$ is a three-cycle. Put $K=P'\cap N$. By (4.4)--(4.5) for $P$, $|C_{P'}(t)|=2$. Counting orbits under the cyclic three-group shows $|P'|\equiv2\bmod3$. Hence $3\nmid|K|$. The central involution downstairs in the derived image of $P$ has $|K|$ lifts in $P'$ and is fixed by $t$. Thus it has a fixed lift. This nonidentity fixed lift is unique by the centralizer order. The element $x$ normalizes $P$ and centralizes $t$, hence fixes that lift. In particular $C_{S'}(x)$ contains an element projecting nontrivially, and its order two gives $C_{I_0}(x)=1$. This treats all alternating images even when $x$ itself has mixed order.

For $B=S_4$ take the two-part $t$ of $x$ and $P=S_S(t)$. The two elements have the same ordinary projection, a transposition or a four-cycle. Hence $P$ maps onto $S_4$ in the ordinary projection, giving $\pi(P')=D'$ since the remaining kernel in $D$ is central. Their actions on $D'$ agree. We will show that $K=P'\cap N$ has odd order. Then each fixed element of $D'$ has an odd number of lifts to $P'$, hence at least one fixed by $t$. Equality (4.4) for $P$ gives uniqueness in each fibre. The element $x$ normalizes $P$, commutes with $t$ and preserves each of these fibres, so fixes the unique lifts. Thus (4.4) for $S$ gives the desired isomorphism.

\textbf{Oddness of the kernel.} We give the details, since a further central double extension could otherwise escape (4.4). Suppose a group $B$ satisfies B.1 and acts on an elementary abelian normal two-subgroup $V$ of $B$. The image of every two-element $t$ of $B$ on $V$ belongs to the normal two-core of the action group. Indeed $T=S_B(t)$ has odd derived subgroup. The fixed-point set of $t$ on $T'$ has size one, so its order is odd by the orbit count under a cyclic two-group. That subgroup centralizes $V$ since repeated commutation of $V$ with $T$ enters $V\cap T$, and $[V,T']$ need not initially lie in $T$. More explicitly the filtration on $V/(V\cap T)$ has trivial $T$-action on the factors by subnormality. On $V\cap T$ the group $T'$ centralizes by normality in $T$ and coprimality. Thus its action on all $V$ is unipotent of two-power order and also odd, hence trivial. The image of $T$ is a subnormal two-group and lies in the two-core.

We also use the solvable case of the following elementary conjugacy test. If a two-element $t$ and each of its conjugates generate a two-group as a pair, then $t$ belongs to the normal two-core. Prove this by induction on the group order. Modulo a minimal nontrivial normal subgroup $W$ the assertion holds, so the normal closure of $t$ is a two-group modulo its intersection with $W$. If $W$ is a two-group this suffices. If $W$ has odd order then $[t,w]=t^{-1}t^w$ lies in $W$ and in a two-group for each $w$ in $W$, hence is trivial. All conjugates centralize $W$ as well. The normal closure is therefore central by a two-group, hence nilpotent and generated by two-elements, so itself a two-group. Minimal normal subgroups here are elementary abelian by solvability.

Take a counterexample of smallest order to the oddness assertion for a solvable $P$ normally generated by a two-element and mapping onto a central cover of $S_4$. The cover may be taken to be $\pi(P)$. Retain only the following consequences of the counts. All subgroups whose ordinary image does not contain $A_4$ have B.1. If $e=1$, every subgroup with proper ordinary image has B.1 as well. Both hypotheses descend under quotient by any $P$-normal subgroup inside $K$, by inverse images and B.1.

Take a minimal $P$-normal subgroup $V$ inside $K$. Then $K/V$ is odd by minimality. Thus $V$ is elementary abelian of characteristic two. We may replace $t$ by a two-element mapping to a transposition and still normally generating $P$. Indeed $P'$ maps onto $A_4$, so the coset $tP'$ contains a lift of a transposition. Its two-part still projects to that transposition, and gives the same generator in the cyclic two-group $P/P'$. Normal generation follows by solvability.

Two conjugates of this new $t$ map into a subgroup missing $A_4$ since two transpositions on four letters generate at most an $S_3$ or a Klein group. Take the preimage of that subgroup in $P$. By the preceding two facts the two operators on $V$ belong to a common normal two-core of the action of that preimage. Thus every pair of conjugates acts through a two-group. Applying the conjugacy test in the action group, and using normal generation, the whole action is a two-group. Irreducibility on $V$ in characteristic two forces the action trivial by the fixed-vector argument. Hence $V$ is central of order two.

Now $K$ is central by odd with $V$ its central Sylow two. It splits as the product of $V$ and its characteristic odd complement, by Schur--Zassenhaus and centrality. That complement is normal in $P$. Factoring it out leaves a counterexample, so $K=V$ by minimality.

If $e=1$, then $P'$ maps to $A_4$ with kernel $V$. Let $Q$ be the inverse image of the Klein four \textbf{in $P'$}. Then $Q$ is normal in $P$, with kernel $V$ of order two. It is abelian. Otherwise lifting the Klein group into the stable closure of an element of $P'$ above a three-cycle would produce a nontrivial central commutator by the following argument. More precisely apply the subnormal iteration inside $P'$, which has B.1 by its proper image. Repeated commutation with the three-cycle lift on $Q$ projects onto the entire Klein group. A nontrivial commutator of two such lifts belongs to the derived group of that closure and is fixed by the generator, impossible.

The nontrivial character of $V$ has four extensions to $Q$. The action of $P'$ on the extensions factors through $P'/Q=C_3$ and has a unique fixed point since the difference group is the dual Klein group with fixed-point-free cubic action off zero. Hence this extension is $P$-invariant. Every Sylow subgroup of $P/Q$ is cyclic. Its normal three-subgroup has order three and the quotient $P/P'$ is cyclic of two-power order. Extend the invariant character across the preimage of each Sylow. The determinants of their inductions restrict on $Q$ to the given character to powers with relatively prime exponents, so it extends to $P$. This contradicts $V\le P'$. This concludes the case $e=1$.

If $e=2$ write $R=P'$, a central double extension by $V$ of the quaternion-by-cubic derived group in Lemma 4.1. The inverse image $Z_R$ in $R$ of the central involution subgroup of $D'$ is central in $R$. Indeed for any lift $a$ of this involution, $[a,r]$ belongs to the central subgroup $V$ for all $r$. This defines a homomorphism to $V$ killing $V$, hence one from $D'$ of order dividing two in the character group. But $(D')^{\mathrm{ab}}$ has order three. The cubic action on the quaternion group modulo its center moves the full binary plane and the central sign is itself a commutator. Thus the homomorphism is trivial.

Now $R$ is a central extension of $A_4$ by $Z_R$. By (4.3) the intersection of $R'$ with $Z_R$ has order at most two, generated by the commutator of Klein basis lifts. This commutator already projects to the nonidentity sign in $D'$, so $R'\cap V=1$. In the abelianization of $R$, $V$ injects, and the quotient by it has order three. There is a unique character of order two, nontrivial on $V$. It is invariant under $P$ by uniqueness. Since $P/R$ is cyclic this character extends to $P$ by prescribing one generator-lift value. It would have to kill $V\subseteq P'$, a contradiction. This proves the oddness assertion.

\subsection{Completing the relative converse}\label{subsec:4.7}

Return to $\Delta \le D_4 \times D_3$ with ordinary permutation image $B \le S_4 \times A_4$, continuing to assume the centralizer counts~(4.4) on every subgroup with a normal generator for every choice of that generator.

\textbf{One abelian projection.} If either projection of $B$ is abelian, it is cyclic and generated by the image of $x$, so its inverse image in its central cover is abelian. Consequently $\Delta'$ embeds into the other factor compatibly with centralizers across all subgroups, and \S~4.6 shows that the map on centralizers in~(4.4) is an isomorphism.

\textbf{Two alternating images.} Suppose both projections equal $A_4$. Because $A_4 \times A_4$ does not have cyclic abelianization it cannot be normally generated by one element, so the Goursat classification of \S~4.5 forces $B$ to be either a graph or the linked cubic subgroup
\[
B=V\rtimes C_3
\]
with $V$ elementary of order $4$ or $16$. The projection of $x$ generates $B/V$, lies in an order-$3$ subgroup, and acts without nonzero fixed vectors on $V$. Write $t$ for its $3$-part \textbf{in $S$}; its stable closure $P = S_S(t)$ still projects onto $B$ because $t$ shares the same projected value and normally generates $B$.

In the full image $\Delta$ the kernel over $B$ is central. The derived intersection with this kernel is generated by commutators of $V$-lifts by \S~4.5. In fact
\begin{equation}\tag{4.6}\label{eq:4.6}
\pi(P')=\Delta',\qquad
                \Delta'\text{ a two-group}.
\end{equation}
For the first assertion use that $\pi(P)$ surjects onto $B$ so that multiplication by the central kernel gives all of $\Delta$. For the second, the derived permutation image is $V$ and the central commutator subgroup generated by basis lifts has exponent at most two. Thus (4.4) on $P$ gives that $|C_{P'}(t)|$ is a power of two, possibly one. Since $t$ has three-power order, counting orbits implies $3\nmid|P'|$.

Each element of $\Delta'$ fixed by $\pi(t)$ consequently has a fixed lift in $P'$ by counting on its fibre. Equality of the centralizer orders gives uniqueness per element. The element $x$ normalizes $P$ and commutes with $t$. Its image acts on $\Delta'$ in the same way as $\pi(t)$, the difference lying in the central kernel. Therefore each fixed lift is fixed by $x$. This gives a surjection of $C_{S'}(x)$ onto $C_{\Delta'}(\pi(x))$, hence injection by (4.4), as required.

\textbf{The remaining products.} If the alternating-side projection is nonabelian it is the whole alternating group. A nonabelian two-group cannot be the other projection since it is normally generated by one element. The only remaining nonabelian images on that side are $S_3$ and $S_4$. Each projects onto its own sign group and has no cubic quotient, so by Goursat the remaining $B$ is either $S_3\times A_4$ or $S_4\times A_4$. In either case write $B=B_4\times B_3$ with $B_4=S_3$ or $S_4$ and $B_3=A_4$. Let $\Delta_i$ be the projection of $\Delta$ inside the corresponding central cover. Then
\[
\Delta'=\Delta_4'\times\Delta_3' .
\]
Indeed lift a pair of arbitrary permutation elements in one coordinate with the other permutation coordinate trivial. Their commutator in the first coordinate is independent of the chosen central lifts, and in the other it is trivial. Those commutators generate both displayed derived groups separately. Nothing requires that $\Delta$ itself be a direct product.

The element $x$ projects in the first coordinate to a two-element normally generating $B_4$, and in the second to a three-cycle. Take its two-part $u$ and three-part $v$. They commute with $x$. Put $P_2=S_S(u)$ and $P_3=S_S(v)$. By iteration the ordinary projections of $P_2$ and $P_3$ are respectively $B_4\times1$ and $1\times B_3$. Thus
\[
\pi(P_2')=\Delta_4'\times1,\qquad
                 \pi(P_3')=1\times\Delta_3' .
\]
Here once again, matching the ordinary group suffices to match the full derived subgroup in a central cover.

On each $P_i$ the other coordinate is abelian. Apply the one-abelian-projection case with the hypothesis on \textbf{all its subgroups}. The fixed elements in each displayed image under $u$ or $v$ have unique fixed lifts in $P_i'$ for that respective element. On the respective coordinate the action of $x$ differs only by a central lift, so the fixed image elements are precisely those fixed by $x$. As $x$ also normalizes each $P_i$ and commutes with both generators, uniqueness forces all those lifts to commute with $x$. Their products give every element of $C_{\Delta'}(\pi(x))$. By (4.4) $C_{S'}(x)$ therefore maps isomorphically onto that group. In particular $C_{S'\cap N}(x)=1$. Taking $S=S_G(x)$ proves (1.6), in fact for all elements. This completes the finite assertion of B.2.

\subsection{The five-letter criterion}\label{subsec:4.8}

Write $B$ for $A_5$ or $S_5$, $Q\to B$ for the central extension and $Z$ for its kernel. Let $P$ be the perfect residual of $G$, that is, the last derived term, and let $D=G/P$. Put $R=Q'$. For $B=A_5$ we have $Q=RZ$ and $R$ perfect. For $B=S_5$ let $Q_0$ be the inverse image of the alternating group. Its derived group $R_0$ is perfect and $Q_0=R_0 Z$. Then $Q/R_0$ is generated by a central subgroup and one element, so is abelian. Hence $R=R_0$ here as well. In either case any subgroup projecting onto a group containing $A_5$ contains $R$. Take commutators in the intersection with $Q_0$, using $Q_0=Q$ in the alternating case. Conversely every subgroup containing $R$ maps onto a group containing $A_5$.

Suppose complex span on $G$ alone. By \S~4.1 we can remove auxiliary towers. Every accessible subgroup contains $P$ since a perfect group maps trivially to each successive cyclic quotient. On $P\cap N$ both the line and the quotient type are trivial on each coset summand, by normality and perfection of $P$. Thus all the allowed characters take the value at the identity throughout $P\cap N$. Character separation gives $P\cap N=1$. The image of $P$ is $R$ by the derived series, since the image of a derived group is the derived group of the image. Inflating a character of $D$ and taking $P$-invariants in its formula leaves just subnormal line inductions on $D$. Indeed $P$ fixes each coset, the line is trivial on it and the invariant space of the quotient type factors through an abelian subgroup of $Q/R$. By B.1 this proves necessity.

For sufficiency identify $P$ with $R$ and embed $G$ in $Q\times D$. Take $H\le G$ whose image in $Q$ projects onto a group containing $A_5$. The last derived image of $H$ must then be $R$, so $H$ contains $P$. For an irreducible of $H$ take a $P$-type $\theta$ and its stabilizer $J$ in $H$. The latter contains $P$. In fact $[H:J]\le2$ since the inverse image of $A_5$ acts on $R$ by inner automorphisms. The type extends to the image of $J$ in $Q$. Indeed first extend its scalar character on the intersection with $Z$ to the relevant elements of $Z$ and combine with $\theta$ on $R$. If a remaining quotient of order two occurs, its generator preserves this extension because $Z$ is central and the type is invariant. An invariant irreducible extends across a cyclic quotient by rescaling an intertwiner to satisfy the power relation.

Pull this extension back to $J$. The multiplicity space is then an ordinary irreducible of $J/P\le D$. Use B.1 on this subgroup and pull back the resulting subnormal line induction. Tensor projection and induction in stages give exactly one induction of the required form on $H$. The restriction of the extended type at the final inducing subgroup is still irreducible because $P$ remains present. Every step is accessible, including the possible initial index two. This works for linked quotients as well as direct products.

Every remaining $H$ is solvable. Indeed intransitive permutation images lie in a four-letter group or $S_2\times S_3$, and a transitive subgroup not containing $A_5$ lies in the normalizer $C_5\rtimes C_4$ of a five-Sylow. For the latter statement, the number of five-Sylows is either one or six, and all six generate $A_5$ by simplicity. The two-by-three case is a central extension of a subgroup of $S_3$ with extra central two when viewed in the permutation group. To deal with arbitrary \textbf{further} central covers, note that the commutator of two commuting lifts downstairs need not vanish after another central lift.

For a four-letter image apply B.2 for the single central cover. The needed condition holds by projecting $S_H(x)'\cap N$ injectively to $D$ and then into $S_D(\bar x)'$, where $\bar x$ denotes the $D$-image. For a subgroup of $S_2\times S_3$ use the scalar argument instead. For each irreducible remaining irreducible on the derived group, \S~4.2 first makes the relative kernel scalar. As in Lemma 4.2 every element of the center of the current quotient acts projectively trivially. Thus the projective action factors through the permutation image inside $S_2\times S_3$. The kernel of its projection to $S_3$ is again central there. Applying the same self-twist test a second time, the projective action factors through a subgroup of $S_3$. The derived image is then projectively cyclic, hence represented by commuting matrices, and irreducibility on the derived group forces a line. This works on each smaller subgroup as well. Use \S~4.1 for all irreducibles.

For a subgroup of $C_5\rtimes C_4$ the projective action factors through that subgroup by the same argument. The derived image is again projectively cyclic, with the same conclusion. This proves B.3. In particular the reduction to the single base used the fact that invariants under the perfect residual leave an abelian quotient.

\subsection{Strong matching and two obstructions}\label{subsec:4.9}

Theorem B.1 follows directly from class field theory and cyclic induction. For B.2, consider the terminal free representation over a subgroup field constructed in \S~4.5. An ordinary standard $3$-dimensional representation of $S_4$ is a cubic line induction. Every projective binary factor, on the other hand, lifts to a finite-image linear representation of solvable image by Tate~\cite[\S~1.1 and Theorem 2.1.1]{Pat}, and any two lifts differ by a finite scalar character. Section~2.7 provides strong automorphic matches for each factor, and also for the binary-by-binary and binary-by-ternary products. In the common cubic case of \S~4.5, the two planes supply the two projective binary factors. Absolute Galois lifting is used here only for realization. The fact that the block factors through the given finite quotient, up to a single line twist, was already proved in \S~4.5.

Now induce back through the prime cyclic steps. Each step preserves irreducibility and keeps conjugates distinct, so the corresponding cusps stay distinct, by Chebotarev or directly by the pole calculation of \S~2.2. This proves strong Artin matching over all subgroup fields, and Artin holomorphy for all nontrivial irreducibles. Next, pair the induced strong match of any relative twist over $F$ with a positive symmetric cusp twisted by a line from $F$. No Rankin--Selberg pole can occur. The finite side has zero archimedean angular exponents, while the symmetric cusp keeps at least two distinct angular exponents even after twisting and shifting. Section~2.1 therefore gives entire completed products, also after any cyclic tower from $F$ with a native line. The analytic realization in Theorem~B.3 is proved separately, in \S~7.

\textbf{Six dimensions.} Take the external tensor product $\rho$ of the standard $3$-dimensional representation of $S_4$ and the natural binary representation of $\mathrm{SL}_2(3)$ in the unit quaternions. Its restriction to $A_4 \times Q_8$ remains irreducible because the first factor has three Klein weights permuted transitively and the second carries anticommuting quaternion units, while the abelianization is cyclic $C_2 \times C_3$. Expanding the indicator of a generating coset of the derived group in abelianization characters shows that $\rho$ has mean squared absolute trace $1$ on that coset and is orthogonal there to every irreducible outside its twist orbit, whereas all proper accessible inductions vanish on that coset. Hence no complex combination of accessible inductions of blocks of degree at most $5$ can produce $\rho$, even after auxiliary cyclic towers by \S~4.1, and direct products with groups of B.1 preserve both this obstruction and condition~(1.6).

\textbf{Why the span in B.2 uses all subgroups.} Let $\omega^2+\omega+1=0$ over $\mathbb Z/4$ and take the free rank-$2$ algebra with this relation and involution $\bar\omega=\omega^2$. Denote its additive group by $V$, let $a$ act on $V$ via multiplication by $\omega$, and let $y$ act by
\[
v\longmapsto (1+2\omega)\bar v .
\]
Because $1 + 2\omega$ has norm $3 \equiv -1 \pmod 4$, one obtains $y^2 = -1$, $y$ has order $4$, and conjugation by $y$ inverts the order-$3$ element $a$. Set
\[
G=V\rtimes(\langle a\rangle\rtimes\langle y\rangle),
\]
a group of order $16 \cdot 3 \cdot 4 = 192$ whose quotient by $2V \rtimes \langle y^2 \rangle$ is the affine group $\mathrm{AGL}_1(\mathbb F_4) \rtimes \operatorname{Gal}(\mathbb F_4/\mathbb F_2) \cong S_4$. Taking this surjection as $\pi$, invertibility of $a - 1$ gives $G' = V \rtimes \langle a \rangle$ and cyclic abelianization $G/G' \cong C_4$.

\textbf{On the ground group.} Any nontrivial linear self-twist gives one of order $2$ with metabelian kernel $V \rtimes \langle a, y^2 \rangle$, where \S~2.6 and \S~4.1 supply subnormal line inductions. Otherwise the restriction to $G'$ is irreducible: any nontrivial weight of $V$ has an $a$-orbit of length $3$ that must be stabilized by $y^2 = -1$, and since the centralizer of a $3$-cycle in $S_3$ is $C_3$, negation fixes every weight in the orbit, forcing each weight to have order $2$ and thus killing $2V$ (trivially so for the trivial weight). Modulo $2V$, the element $y^2$ is central and acts by a scalar sign that is absorbed by a character of $G/G' \cong C_4$, so the representation factors through $S_4$ and the ground-group formula holds.

\textbf{On the subgroup of order 48.} Inside $H = 2V \rtimes \langle a, y \rangle$, the abelianization is again cyclic $C_4$ generated by $y$ (so $y$ normally generates $H$) and $H' = 2V \rtimes \langle a \rangle$. On $2V$, the involution $y$ reduces to field conjugation modulo $2$ and fixes a nonzero element lying in $\ker\pi \cap H'$, so~(1.6) fails on $H$ and hence on $G$. Equivalently, $\pi(H) \cong S_3$ allows only blocks of dimension at most $2$, whereas $H/\langle y^2 \rangle$ is a \emph{different} $S_4$ (with Klein group $2V$) whose standard $3$-dimensional representation is free under twisting on $H$ and therefore lies outside the complex span of permitted $\pi(H)$-inductions by \S~4.1 (even though it is a cubic line induction on its own). Thus ground-group positive formulas can yield strong Artin matching and entire symmetric-power products over all intermediate fields even when the hereditary subgroup condition fails.

\subsection{Every exact Fitting height}\label{subsec:4.10}

We give the construction because testing all subgroup bases might otherwise suggest a bound on solvable height. The Fitting height of a solvable group is the minimum length of a normal series with nilpotent factors. Fix $h\ge2$.

Fix distinct primes $p_1,\ldots,p_h$ with
\[
M_i=\prod_{j<i}p_j^{i-j}\mid p_i-1,\qquad
           e_i=\max(1,h-i).
\]
Use one for the empty product. Thus $p_1=2,p_2=3$ are permitted, and later primes exist by Dirichlet. Set $G_0=1$. At level $i$ we use a nonempty finite set $B_i$ and monomial representations of $G_{i-1}$ on that basis, indexed by $1\le d\le h-i+1$. They all have the \textbf{same} permutations of the basis, with unit coefficients of finite order
\[
e_b\longmapsto u_i^d(g,b)e_{gb}.
\]
The superscript $d$ indexes a family of multipliers. Use $B_1$ a singleton and all its coefficients one. The following properties will be preserved.

\begin{itemize}
  \item The prime-to-$p_i$ scalar $u_i^1$ has order dividing $M_i$. More generally each $u_i^d$ has order dividing $\prod_{j<i}p_j^{i-j+d-1}$.
  \item For each prime dividing the order of $u_i^d(g,b)$, the valuation of the order at that prime in $u_i^{d+1}(g,b)$ is \textbf{one larger}, whenever both labels exist. New primes may also appear.
  \item On any nontrivial permutation cycle of any $g$ the product of $u_i^1$ around the cycle is different from one.
\end{itemize}
Identify $\mu_{M_i}$ multiplicatively with the subgroup of that order in the units of $\mathbb Z/p_i^{e_i}$, writing $[z]$ for the image of $z$. This uses only prime-to-$p_i$ roots, available by reduction and Hensel. Use
\[
A_i=(\mathbb Z/p_i^{e_i})^{B_i},\qquad G_i=A_i\rtimes G_{i-1},
\]
acting on the module by the monomial matrices for label one under this identification. Here $G_{i-1}$ acts on $A_i$, and $A_i$ has its additive meaning. For $i<h$ put
\[
B_{i+1}=B_i\times\mu_{M_i}.
\]
On these new positions let $g$ in $G_{i-1}$ act by
\[
(b,z)\longmapsto (gb,z/u_i^1(g,b)).
\]
For the monomial matrices on this new set with label $d$ give this permutation the coefficient $u_i^{d+1}(g,b)$. On the same basis let $a\in A_i$ act diagonally with entries
\begin{equation}\tag{4.7}\label{eq:4.7}
\exp\left(2\pi\sqrt{-1}\,[z]a_b/p_i^d\right).
\end{equation}
The notation uses any integral representatives. We have $d\le h-i=e_i$. The rule gives representations of $G_i$. The scalar factors satisfy the cocycle law by the preceding monomial action. Conjugating (4.7) is correct because the coordinate of $ga$ at $gb$ is $[u_i^1(g,b)]a_b$, cancelled by the inverse multiplier of $z$. This construction never asks for a multiplicative splitting between two groups of roots of unity of successive $p$-power orders.

\textbf{Cycle products and stabilizers.}

The first two assertions follow by induction, since the scalar from (4.7) has $p$-primary order for $p=p_i$ and the other scalar is prime to $p$. If a $p$-part is already present its exponent increases by one with $d$ by the explicit denominator. For an element $a g$ the two multipliers are evaluated at positions independent of $d$. In particular the asserted order bound at the next level is exactly the old bound with label $d+1$ times $p_i^d$.

Let $k$ be the length of the $g$-cycle of $b$, let $u=u_i^1(g^k,b)$ and let $t$ be its order. The length of the cycle through $(b,z)$ in $B_{i+1}$ for $a g$ is $kt$. If this is greater than one then $t>1$. Indeed $k>1$ implies $u\ne1$ by the preceding cycle assertion. On this cycle the part of the new label-one product prime to $p_i$ equals
\[
(u_i^2(g^k,b))^t .
\]
This is not one by the second assertion. Thus no nontrivial permutation cycle has product one at the new level. This completes the induction.

Every stabilizer of a character of $A_i$ in $G_{i-1}$ is subnormal. First the stabilizer of a basis \textbf{line} is subnormal by induction. At the next level it is the inverse image under $G_i\to G_{i-1}$ of the stabilizer of $b$ \textbf{with coefficient one} in label one, a normal subgroup of the old line stabilizer by its scalar character. This starts with the trivial group. On the dual module the action is again monomial with inverse scalar, so a fixed vector must vanish on nontrivial cycles. In fact the cycle product minus one is a unit when the product is nonidentity, by prime-to-$p$ reduction. At each position with nonzero coordinate the position must be fixed and the multiplier must equal one, again by reduction even if the coordinate is not a unit. Conversely these conditions suffice. Thus the stabilizer is an intersection of subnormal subgroups, hence subnormal. This argument uses the \textbf{raised} scalar order. Merely permuting the old weight labels would permit a fixed vector summed around a cycle.

\textbf{All subgroups.}

Induct on $i$. For $J\le G_i$ put $W=J\cap A_i$ and let $D$ be the image of $J$ in $G_{i-1}$. Up to conjugation $J=W\rtimes D$. Indeed its lifts modulo $W$ are a cocycle of $D$ on $A_i/W$, a coboundary by averaging since $|D|$ is prime to $p_i$. For a character $\alpha$ of $W$ let $U$ be its stabilizer in $D$. Extend it to $A_i$ and average that extension over $U$ in the additive character group, dividing there by $|U|$, which acts invertibly. The result extends $\alpha$ and has stabilizer in $D$ exactly $U$, since the latter is maximal for that property by definition. By the stabilizer calculation and intersection $U$ is subnormal in $D$.

Take a weight $\alpha$ in any irreducible of $J$. Its weight space is an irreducible of $W\rtimes U$ and induces back by transitive decomposition into the distinct weights. The subgroup is subnormal in $J$. The weight extends to it by one on $U$. Dividing out this line gives an ordinary irreducible of $U$, which by induction on the layer is induced from a line of a subnormal subgroup of $U$. Inflate, restore the weight and induce in stages. Thus the group satisfies B.1 even on subgroups containing no entire layer.

\textbf{Exact height.}

For every $i>1$ we have $[A_i,A_{i-1}]=A_i$. Indeed on each coordinate of $A_i$ there is an element of $A_{i-1}$ acting diagonally by a nonidentity $p_{i-1}$-th root by (4.7), whose difference from one is invertible. In any nilpotent quotient of a group containing the two layers their images commute by coprimality. Therefore the nilpotent residual of $G_h$ contains $A_2,\ldots,A_h$. Its own nilpotent residual contains $A_3,\ldots,A_h$, and so on. This gives the lower bound $h$ by iterating, and the displayed tower gives the upper bound.

\textbf{Mixed realizations.} Choose $p_1=2$ and $p_2=3$. Start with the cyclic field of degree $2^{h-1}$ inside a prime cyclotomic field of conductor congruent to $1+2^{h-1}$ modulo $2^h$, using Dirichlet. It is nonreal since the involution in the cyclotomic group has nontrivial image. Realize each odd layer by the split construction of \S~8.4 using characters of order $p_i^{e_i}$, with no special case of Grunwald--Wang at odd exponents. The involution of $A_1$ is a representative of complex conjugation by Sylow conjugacy. It acts as minus one on $A_h$. Indeed on the initial generator the scalar on the final layer is the label $h-1$ scalar from layer two, a primitive $2^{h-1}$-th root. Earlier layers see only lower orders on this involution's coordinate permutations. More explicitly, to permute the positions in $B_h$ one uses only the label-one scalars through level $h-1$, of two-part order at most $2^{h-2}$ on that generator. Thus its involution fixes the positions and negates the final vectors. The involution subgroup is core-free and fixes a mixed field with this minimal closure. Vary the last ramification prime.

\textbf{Beyond the line span.} For $h\ge3$ let $B$ be the preceding group with $p_1=2,p_2=3$. It has height $h$, satisfies B.1 and has the realization just constructed with conjugation an involution $t$ having nontrivial action on the final module. The subgroup generated by $t$ has trivial core. Choose also a quartic with two simple real roots and one complex pair and with Galois group $S_4$. Impose the open real conditions on coefficients and impose separable patterns $(4),(3,1),(2,1,1)$ at three large primes. Transitivity and the three-cycle give double transitivity and the conjugates of a transposition generate the symmetric group. At another odd prime unramified in the chosen $B$-field prescribe the local algebra of two split points and a ramified quadratic by approximation on a polynomial with disjoint factors, using Krasner. This makes sign ramify. Every nontrivial quotient of $S_4$ has the sign quotient, so the two closures are disjoint. The sign prime can be varied away from all preceding closures.

Take the product closure and
\[
G=S_4\times B,\qquad H=S_3\times\langle t\rangle,
                   \qquad E=L^H .
\]
The core is trivial on both factors, and complex conjugation is a pair consisting of a transposition and a conjugate of $t$; because both coordinates can be aligned inside $H$ or moved outside, the field $E$ is mixed, with Fitting height $h$ by the direct product and the Klein, alternating, and symmetric series of $S_4$.

Inside the subnormal subgroup $S_4 \times 1$, a transposition and a $4$-cycle both normally generate the factor and lie in the same coset modulo its derived group, yet the permutation representation on $G/H$ takes respective traces $2[B:\langle t \rangle]$ and $0$ there. By Mackey's double-coset formula, restricting any subnormal line induction to $S_4 \times 1$ produces subnormal line inductions, which are constant on every generating coset (proper subnormal terms vanish while full lines are constant); taking invariants as in \S~4.1 extends this exclusion to auxiliary towers, even with infinite-order inducing characters.

By the product observation in \S~4.9, projection to $S_4$ satisfies~(1.6), so the entireness conclusion of B.2 holds on every intermediate field. For a single non-CM elliptic curve over $\mathbb Q$ (modular by~\cite{BCDT}), \S\S~2.4 and 3.1 then yield the signed Sato--Tate law in every relative class. This remains a single-curve conclusion: in the notation of A.2 with $N = G$, the element $y = ((12), 1)$ has stable closure $S_4 \times 1$ and centralizes $((12)(34), 1) \in A_4 \times 1$, so~(1.2) fails. Similarly, a transposition paired with the identity fixes two letters and violates the fixed-point condition of E.1, whereas E.1's alternative hypothesis (matched blocks of degree at most $3$) holds by Lemma 4.2 and the single-cover case of \S~4.5, separating those two criteria as well.

\section{Exact binary twists over an odd comparison field}\label{sec:5}

Let $X$ be a number field. Assume a non-CM elliptic curve $A/X$ has its true binary cusp $U$ there and all its symmetric cusps on one odd solvable Galois extension $M/X$. We prove C.1. We work with virtual local parameters, using addition for direct sum and multiplication for tensor product. At finite places we retain the auxiliary special linear group. All polynomial identities below are identities of characters when evaluated on group elements. We distinguish carefully the places where an identity of full characters is needed from those where equality of local factors suffices.

\subsection{Alternating quartic change}\label{subsec:5.1}

Here is the low-rank result used in the proof. We include the exterior-square argument for alternating quartics associated with Junwu Wang, deriving the assertion from the published transfers.

We use the character converses, genericity verification, solvable plane realization and cubic line induction of \S~2.7. In particular the upgrade of a weak binary match there uses solvability only to obtain the weak match. Once given, the comparison by Brauer equations, holomorphy by inserting tempered finite-image factors on the right, reflection and the character converse also applies to a finite binary with nonsolvable projective image.

Let $L_1/k$ have group $A_4=V\rtimes C_3$, with $V$ the Klein group, $Y=L_1^{C_3}$, $K=L_1^V$. We first realize
\[
\sigma=\operatorname{Ind}_{W_Y}^{W_k}\theta
\]
for every unitary line $\theta$. The four weights on $W_{L_1}$ are either equal or distinct by double transitivity. When they are equal the projective action factors through $A_4$. A line summand gives the permutation up to twist, with its three induced from a nontrivial Klein weight over $K$. Otherwise the decomposition is two plus two. Indeed the matrix algebra on an irreducible summand is spanned by at most twelve lifts of the projective group elements, so has degree at most three. Apply the binary assertion.

For distinct weights the restriction to $W_K$ is irreducible, since the regular Klein action is transitive on its four weight lines. Induce the line by two cyclic quadratic steps \cite[Ch. III, Theorem 6.2]{AC}, with all-place compatibility by the restriction and induction argument of \S~2.2. The orbit sets at each step are disjoint from their translates outside the corresponding subgroup, so the inductions are cuspidal. This realizes the restriction as a cusp invariant by the cubic action, by good comparison. Choose its descent $B$ on $k$ with determinant $\det\sigma$. The quotient of the determinants factors through the cubic, and raising to the fourth power is bijective there.

The six lines of $\bigwedge^2\sigma$ are indexed by unordered pairs of the four letters before any weights are combined. Over $K$ they group in three planes indexed by pairs of opposite edges. Each plane is induced from the line of a single edge on the preimage of its Klein stabilizer of order two, including the sign of an interchange. Different planes have disjoint weights on $W_{L_1}$ since edges in different planes share one vertex. The cubic permutes the planes transitively. Inducing one plane cyclically from $K$ therefore realizes the whole exterior square, allowing a reducible plane. By \cite[Theorem 5.3.1]{Ki}, \cite{Hen} the exterior square of $B$ is available with its local parameters. Its change to $K$ is this same upper list by uniqueness. Every constituent of that list has orbit length three, since the weight sets of the planes are disjoint. Hence every descent of the list is the sum of the corresponding cyclic inductions with the prescribed multiplicities, by the cyclic fibre theorem. The exterior squares agree everywhere.

At a local element projecting outside $V$, the list of $\sigma$ is
\[
a,\ b,\ b\omega,\ b\omega^2
\]
where $\omega$ is a primitive cube root of unity. The cubes on $B$, the product $ab^3$ and all six pair products are known. If $a^3\ne b^3$, the three pair products over $a^3b^3$ are distinct. Thus the three entries over $b^3$ exhaust the choices and the determinant fixes the last entry. Otherwise take $b=a$ by reordering. After division by $a$, the four exponents modulo three have sum zero and each pair sum occurs twice. Four equal exponents fail this count. Three equal force the fourth equal. Two equal pairs would be opposite, giving at least four zero sums. The remaining multiplicities $2,1,1$ force the repeated exponent to be zero. This is the desired list. On the preimage of $V$ the comparison already holds by cyclic change, and monodromy vanishes by restriction. This proves strong induction.

Finally restrict a binary or ternary cusp of $k$ to $Y$. Its character tests are the Rankin products against the preceding inductions by projection. A pole up to translation requires a twist of the dual of a constituent of equal rank. Such a constituent occurs only in the equal-weight case. It is scalar on $W_{L_1}$, hence splits into lines on $W_Y$ by cyclicity of the quotient. Restrict directly in this case. Otherwise all character tests are entire with the required equations and bounds. Apply \cite{JL} in rank two and \cite[Theorem 1]{CPS} in rank three with the exceptional set empty to obtain strong change. This proves the assertion used in \S~2.7. For any subgroup acting on the same four letters use its orbits. The possible orbit lengths are one, two, three and four. A length-three orbit comes from a cyclic three. A transitive four-letter action inside the alternating group is Klein or alternating. Thus all orbits except the full alternating case require only cyclic steps.

\subsection{The recurrence and the range of the tests}\label{subsec:5.2}

Write $P_i = C_i(U)$ for the prescribed symmetric parameters and apply Lemma 2.4 with $S_0 = 1$. The resulting candidates $S_i$ are self-dual and tempered, stay cuspidal in every positive degree on towers, match the prescription at infinity and through degree $4$, and carry rational arithmetic support at every finite Weil element by the coefficient argument of \S~2.4. Over an arbitrary number field $X$, the strong irreducibility needed for Lemma 2.4 follows from Serre's open-image theorem~\cite{Se72}, and Lemma 2.3's root-exchange argument operates directly on the elliptic system over $X$ without needing a totally real base.

Regularity in the indicated shift follows from the prescribed elliptic archimedean type on $M$, while \cite[\S~2.1]{CT} supplies local coefficient equivariance in Tate normalization. At potentially multiplicative places, restriction to $M$ yields a single monodromy block of full length (hence likewise downstairs), whose arithmetic extremal line is rational; any relative discrepancy is therefore a rational root of unity of odd order, hence trivial.

Set
\begin{equation}\tag{5.1}\label{eq:5.1}
R_i=S_i-US_{i-1}+S_{i-2}\quad (i\ge5),\qquad
 S_m-P_m=\sum_{i=5}^m C_{m-i}(U)R_i .
\end{equation}
The second equality is the inhomogeneous binary recurrence with zero initial difference. Coefficients in the next calculations are integral sums of products of inductions of unitary lines along towers. Their tensor products have the same form by Mackey, since components of composita of towers are again reached by towers. For any such coefficient polynomial $F$ of degree at most three, the product for $F(U)R_i$ with any line on any tower has a meromorphic equation with its prescribed local factors. Indeed expansion requires one candidate against powers of $U$ only through the fourth, supplied by the low lifts and Clebsch--Gordan. The rank and infinite parameters of the difference vanish.

When the first traces of such a test vanish at all retained places of absolute degree one, they still vanish after any tower. The estimates in \S~2.5 apply, since the surviving virtual terms are tempered and unimodular (so the local logarithm at each fixed $p$ is absolutely convergent at one half), the bounded terms at absolute exponent two have mass $O(1/j)$ at one half in the $j$-th unit logarithmic interval, and higher exponents are summable there. We obtain vanishing of all good power traces and by \S~2.6 vanishing of all local line multiplicities after subnormal restriction wherever monodromy is zero. In detail a subnormal chain in a finite solvable local quotient refines to prime cyclic steps. Realize each prescribed local step successively by Grunwald--Wang \cite{NSW}, preserving the local degree. At the last step prescribe the inverse of the desired local line, allowing enlargement of global character order. Localization and the order at zero give the stated multiplicity. Fourier inversion therefore gives zero trace sum on each abelianization fibre of every such subgroup. For a metabelian finite joint image this gives pointwise zero. In fact a weight of its abelian derived group has a subnormal stabilizer, and the projective multiplicity action has a nilpotent finite central lift since its quotient is abelian. Monomiality there, with scalar restoration as in \S~3.7, gives induction of each irreducible from a subnormal line.

\subsection{The arithmetic roots and the split supersingular places}\label{subsec:5.3}

Put $C=\mathbb Q(\omega)$, $\omega^2+\omega+1=0$, and let $c,d$ be the quadratic characters of $C,\mathbb Q(\sqrt{-1})$ respectively. All rational data below are restricted to the current field, including both components of a split induction. The six units of the Euclidean ring $\mathbb Z[\omega]$ map bijectively onto its residue units modulo three. The unique ideal generator congruent to one modulo three therefore defines an algebraic Hecke character $\psi$ on ideals prime to three. Let $\psi^\circ$ be its unitary normalization and $\kappa$ its arithmetic reduction modulo two, lifted to the cube roots of unity by inverse reduction. Write
\[
W_0=\operatorname{Ind}_{C/\mathbb Q}\psi^\circ,\qquad
 W=\operatorname{Ind}_{C/\mathbb Q}(\psi^\circ\kappa^{-1}).
\]
The two characters in each restriction to $C$ are reciprocal. Use $x,w$ for traces of $U,W$.

At potential good reduction over $p$, take a Weil element with positive absolute Frobenius exponent $h$, that is, the product of its local exponent with the absolute residue degree. On the geometric special fibre it acts, in arithmetic units, by a relative Frobenius of degree $p^h$ followed by an isomorphism. To see this, extend the descent maps over a Galois good reduction field using the N\'eron property, and reduce. The description applies to the actual prime-to-$p$ torsion action \cite{Sil}, \cite{Ro}, with the inverse Frobenius on the covariant Tate module under the cohomological convention. The degree of one minus this endomorphism gives its integral trace. Taking a power over the good reduction field gives absolute values $p^{h/2}$, and slopes $0,h$ in the ordinary case or $h/2,h/2$ in the supersingular case, with $v_p(p)=1$. In the supersingular case the normalized roots are roots of unity, by integrality and Kronecker's theorem. So the semisimple normalized Weil image is finite; here one uses that inertia is finite and that a power of Frobenius centralizes it. Throughout, identities at positive exponents suffice. Indeed, fix inertia $i$ and a lift $g$ of Frobenius. By Cayley--Hamilton, each trace sequence at $ig^a$ satisfies an invertible recurrence, also for virtual tensor operations, and so the identities extend backwards.

At ordinary slope the root ratio has infinite order, so the prescribed arithmetic monomials in any one degree are distinct, even after common odd powering to $M$. Take a powered value. The entry over it in either rational list lies in the field of that value, because it is unique and is therefore fixed by every automorphism fixing the value. So any discrepancy produces a nonidentity odd root of unity in the quadratic root field. This forces the field $C$, and the unequal valuations force $p$ to split. By unique factorization, the two roots are a unit times the $h$-th power of one prime generator, together with its conjugate. In particular this applies at good absolute degree-one places of nonzero trace outside a finite deletion, since supersingularity there forces zero trace for $p>3$. At an ordinary discrepancy, and with the adjusted generator, the trace in arithmetic units is even precisely when the remaining unit is a sign. Equivalently, the action on the three nonzero two-torsion points is then not a three-cycle. The reason is that the adjusted generator reduces to one, while the other two units have trace one modulo two.

We claim that at every split supersingular prime the candidates are prescribed. Such a prime is at least five. The special fibre cannot have $j=0$, since for $y^2=x^3+b$ the coefficient of $x^{p-1}$ in $(x^3+b)^{(p-1)/2}$ is nonzero when $p\equiv1\bmod3$. Thus its origin-preserving automorphisms have order dividing four. For even $h$ the endomorphism above is multiplication by $p^{h/2}$ followed by such an automorphism. Indeed both compared maps are purely inseparable of degree $p^h$, and a purely inseparable subfield of that index in the function field contains all $p^h$-th powers, already of that index. For odd $h$ the squared normalized trace is an integer at most four with $p^h x^2$ a square, hence zero. The normalized operator then squares to minus identity.

It follows that the local image on $A[4]$ is a two-group. Every element can be represented at positive exponent and has two-power order by these descriptions. Pass to $X_1=XC X(A[4])$, globally a solvable Galois extension by reduction modulo two. At the places in question $U$ is now unramified scalar. Finite inertia in the level-four principal kernel is trivial by the two-adic logarithm, and a Frobenius there has arithmetic trace two modulo four, excluding the trace-zero cases. On $X_1$ test
\[
(U^2-W^2)R_i .
\]
At retained degree-one primes the trace is two modulo four, so ordinary, and the preceding unit calculation gives vanishing. By \S~5.2 its local standard factor at the designated place is one. There $W$ is unramified with eigenvalues $z,z^{-1}$ of infinite order by the distinct valuations of the split generator. At power $k>0$ the multiplier is $4-(z^k+z^{-k})^2>0$. Thus every power trace of the inertia invariants of $R_i$ is zero. Induction in $i$ starting with the genuine low degrees recovers the full prescribed lists on inertia invariants of $S_i$, since $U$ is unramified. Power sums determine the nonzero eigenvalues with multiplicity, so the invariant space already has full dimension. Each original local element now has a two-power with both lists the same scalar and an odd power with equal lists by comparison over $M$. The odd power is injective on the possible roots of the common scalar. This returns equality downstairs.

\subsection{A fourth-degree relation for the line tests}\label{subsec:5.4}

Let $s,V$ be the sign and standard plane of the permutation on nonzero two-torsion. Put $J=1+s-V$ and $K_0=1+s+2V$. Their traces are three on three-cycles and six on the identity respectively, zero elsewhere. The plane is induced from the alternating subgroup in $S_3$, with all components taken on restriction. Consider
\begin{equation}\tag{5.2}\label{eq:5.2}
\begin{aligned}
 Q_*(t)&=(t^2-W^2)(t^2-2(1+s)W^2)
                  +J((2W^2-2)t^2+3-2W^2-W^4),\\
 Q(t)&=Q_*(t)+(1-c)(-2t^2+J(t^2-1))
                          +K_0(1-d)(t^2-W^2).
 \end{aligned}
\end{equation}
We prove $Q(U)R_i=0$ on every local group. The three rows of $Q_*$ for identity, transposition and three-cycle respectively are
\[
(t^2-w^2)(t^2-4w^2),\qquad t^2(t^2-w^2),\qquad
                        t^4-(6-w^2)t^2+(w^2-3)^2 .
\]
At an ordinary element where the trace of $R_i$ is nonzero (otherwise the product $Q(U)R_i$ vanishes trivially), the even row has $x^2=w^2$. On the odd row the two possible traces up to a common sign are $\omega z+\omega^2z^{-1}$ and $\omega^2z+\omega z^{-1}$ with $w=z+z^{-1}$. Their sum is $-w$ and product $w^2-3$. This verifies the third row and both corrections vanish on the required values.

For odd supersingular $p$ the squared trace is $0,1,4$ for even $h$, and zero or $p$ for odd $h$, with the latter nonzero case possible only at three. For inert $p\ne2$ the inert prime generator is $-p$. For odd $h$ we have $x=w=0$ and $J=0$. For even $h$ we have $w^2=4$, $c=d=1$. At $x^2=1$ use the three-cycle row, at $4$ the even row. At zero the permutation must be a transposition since a matrix equal to identity modulo two has trace congruent to one plus its determinant modulo four, here two.

At $p = 3$ one has $d = (-1)^h$, and the $2$-torsion permutation is a $3$-cycle when $x^2 \in \{1, 3\}$, the identity at $x^2 = 4$ (by scalarity), and a transposition at $x = 0$ for even $h$. Whenever $c = 1$, a uniformizer $1 + 2\omega$ has angular square $-1$ and the finite unit factor of the primary character takes values in the sixth roots of unity by the principal id\`ele relation (with cubic adjustment), so
\[
w^2 \in \{0, 3\} \quad (h \text{ odd}), \qquad w^2 \in \{1, 4\} \quad (h \text{ even}).
\]
Accordingly, at $x^2 = 3$ and $x^2 = 1$ the third row evaluates to $w^2(w^2 - 3)$ and $(w^2 - 1)(w^2 - 4)$ respectively; at $x^2 = 4$ the first row vanishes; and at $x = 0$ the transposition row vanishes, while for the identity at odd exponent the corrected second factor becomes $x^2 - 4w^2 + 12$. When $c = -1$, one has $w = 0$ and the first two terms of $Q$ yield $x^2(x^2 - 4)$ for $J = 0$ and $(x^2 - 1)(x^2 - 3)$ for $J = 3$, with the final correction entering only at the identity of odd exponent where $x = 0$. This establishes $Q(U)R_i = 0$ away from $p = 2$.

\subsection{Dyadic fibres}\label{subsec:5.5}

At a remaining dyadic place use the finite joint image of the normalized binary, the comparison group and the auxiliary records. The candidates factor through the binary and comparison images together, since on the kernel of the latter they equal the actual symmetric powers. The angular records are finite here. The local image $H$ in the odd comparison has cyclic tame inertia $I$ and cyclic quotient. To test a particular element with coordinate $h_0$ we may restrict subnormally to the preimage of $\langle I,h_0\rangle$. In this smaller image
\begin{equation}\tag{5.3}\label{eq:5.3}
H'=[h_0,I],\qquad h_0H'=\{a h_0 a^{-1}:a\in I\}.
\end{equation}
This follows by taking the image of the commutator homomorphism on the cyclic inertia.

Write $D$ for the determinant-one binary image (under the cohomological convention, passing to inverse Frobenius on covariant torsion preserves the scalar and permutation tests below). A cyclic or dihedral projective image lifts to a metabelian image, since the rotations lift into a torus. In the remaining solvable cases the projective group is tetrahedral or octahedral, by the finite subgroups of the projective linear group in dimension two. The lifts of different Klein involutions anticommute, giving the full central sign. For even absolute exponent we can normalize on a three-adic lattice by the unit $2^{-h/2}$. The finite image injects on reduction by torsion-freeness of the level-three kernel. Scalar reduction is detected projectively too, after multiplying by a possible central sign. Thus the even-exponent projective group embeds in $A_4$. Equivalently the four lines of the three-torsion carry the projective permutation with sign the determinant modulo three, namely $c$.

Over $XC$ the two-torsion image at two is abelian. Indeed a full $S_3$ would have trivial wild inertia, cyclic inertia of order three and unramified quadratic quotient. Inversion on that inertia requires odd absolute residue degree, so adjoining $C$ removes the quotient. The angular records split into lines there. In the nonmetabelian even-exponent case $D$ is binary tetrahedral. Its derived group is quaternion, of order coprime to $|H'|$. The commutator of the joint group therefore projects onto $D'\times H'$ and is trivial on the abelian records. On a nontrivial cubic coset there are two equally large binary classes with traces $1,-1$. Their separate values are constant as the other coordinate ranges over $h_0H'$. In fact an inertia conjugator in (5.3) can be lifted and its binary coordinate adjusted by $D'\times1$ to a power of the binary element under test, since the latter generates $D/D'$. Each binary class is an orbit under $D'$ itself. Consequently sums over an abelianization fibre with weights $1,x$ separate the two values. On the quaternion subgroup one uses subnormal restriction to its preimage and metabelianity.

Here are the tests to use with this calculation. On the even-exponent group $x^2\in\{0,1,4\}$ and $w^2\in\{1,4\}$, with $w^2=4$ just when $\kappa=1$.

\begin{itemize}
  \item For $x=0$ the projective residual image of the element at three is an involution. Over $XC$ take the inverse image of its order-two subgroup, subnormal through the Klein group. Let $\lambda$ be the nontrivial sign on this subgroup. The test $(1-\lambda)R_i$ has zero first traces in absolute degree one. Indeed such primes are split in $C$ and a discrepancy forces repeated eigenvalues modulo three by the ordinary generator calculation or is excluded by \S~5.3. The binary image on this local subgroup is projectively cyclic. Section 5.2 gives $R_i=0$ in trace at the element.
  \item For $J=3$ the third row vanishes at $x^2=1$ and at $x^2=4,w^2=1$. If $x^2=w^2=4$, restrict to the projective kernel at three, retaining the element. The test $(1+\kappa+\kappa^{-1})J R_i$ vanishes in first trace at degree one. A scalar matrix modulo three has discriminant divisible by nine. A nontrivial cubic part of the unit multiplying the primary generator would make the difference of the roots have three-adic valuation $1/2$, since the generator is one modulo three. Thus only a sign remains, and when $\kappa=1$ both roots reduce to one modulo two. This forces $J=0$ at such a discrepancy. Locally the binary is scalar on the kernel and the test has multiplier nine at the selected element. The line tests apply.
  \item For $J=0$, $x\ne0$, use $(3-J)(U^2-W^2)U^aR_i$ for $a=0,1$. The first traces vanish by parity and \S~5.3. When $x^2\ne w^2$ the multiplier without $U^a$ is nonzero and constant on the two classes being separated. The fibre calculation, or metabelianity after the Klein restriction for a scalar, gives the assertion. When $x^2=w^2$ the displayed polynomial already vanishes.
\end{itemize}
For odd absolute exponent use on $X$
\begin{equation}\tag{5.4}\label{eq:5.4}
(1-c)UR_i,\quad (1-c)U^2R_i,\quad (1-c)J R_i .
\end{equation}
At an inert degree-one prime nonzero trace precludes an error, and zero trace makes both $x$ and $J$ zero. At the dyadic place $w=0$ on this coset. In the metabelian case use the first test for $x\ne0$ and the last for $x=0,J=3$. At $x=0,J=0$ the polynomial vanishes.

In the remaining case the full group is binary octahedral. Indeed odd exponent gives squared trace zero or two, so parity factors through $D$ and the binary tetrahedral group has no quadratic quotient. The parity is sign. Since $D^{\mathrm{ab}}$ has order two, the binary and odd groups have no common nontrivial quotient and their joint image is the full product. There is one class of transposition lifts with trace zero, since a disjoint transposition exchanges the two lifts, and two equally large classes above four-cycles with traces $\sqrt2,-\sqrt2$. By (5.3) the first two sums in (5.4) on an abelianization fibre give, up to nonzero factors, the difference and sum of the latter two class values of $R_i$. Thus both vanish. For trace zero with $J=3$ the two-torsion image is abelian, since the full symmetric image would have sign $c$ and yield a transposition. Include this abelian record in the fibre. The last test isolates the trace-zero class, proving the assertion. This finishes $Q(U)R_i=0$ everywhere.

\needspace{12\baselineskip}
\medskip\noindent \textbf{Lemma 5.1 (Summary of local cases for $Q(U)R_i=0$).} \emph{For every finite place $v$ of $X$ and every local Weil element of positive absolute Frobenius exponent $h$, the vanishing $Q(U)R_i=0$ established in \S\S~5.3--5.5 falls into the exhaustive classification below (with $J,c,d,x,w$ as in \S~5.4 and vanishing automatic whenever $\operatorname{tr} R_i=0$):}

\begin{center}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{2.95cm} >{\raggedright\arraybackslash}p{1.25cm} >{\raggedright\arraybackslash}p{2.10cm} >{\raggedright\arraybackslash}p{2.50cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Local type} & \textbf{$c,d$} & \textbf{$2$-torsion class ($J$)} & \textbf{$(x^2, w^2)$} & \textbf{Vanishing mechanism} \\
\midrule
Potentially multiplicative / split supersingular & any & any & -- & $R_i=0$ directly (\S\S~5.2--5.3) \\
\addlinespace[2pt]
Ordinary, $\operatorname{tr} R_i\ne0$ ($p\equiv1\bmod3$) & $c=1$ & id / transp. ($J=0$) & $x^2=w^2$ & Even rows of $Q_*$ vanish; corrections vanish \\
\addlinespace[2pt]
Ordinary, $\operatorname{tr} R_i\ne0$ ($p\equiv1\bmod3$) & $c=1$ & $3$-cycle ($J=3$) & $x=\pm(\omega z+\omega^2 z^{-1})$ & $3$-cycle row of $Q_*$ vanishes; corrections vanish \\
\addlinespace[2pt]
Supersingular inert $p\ge5$, $h$ odd & $c=-1$ & id / transp. ($J=0$) & $(0,0)$ & Both $J=0$ rows and all corrections vanish at $x=w=0$ \\
\addlinespace[2pt]
Supersingular inert $p\ge5$, $h$ even & $c=d=1$ & id / transp. / $3$-cycle & $(4,4),(0,4),(1,4)$ & Id ($x^2=4$), transp. ($x=0$), or $3$-cycle ($x^2=1$) row of $Q_*$ \\
\addlinespace[2pt]
Supersingular $p=3$, $c=1$, $h$ odd & $c=1,d=-1$ & id / transp. / $3$-cycle & $w^2\in\{0,3\}$, $x^2\in\{0,3\}$ & $3$-cycle at $x^2=3$; transp. or $K_0(1-d)$ at $x=0$ \\
\addlinespace[2pt]
Supersingular $p=3$, $c=1$, $h$ even & $c=d=1$ & id / transp. / $3$-cycle & $w^2\in\{1,4\}$, $x^2\in\{0,1,4\}$ & Id ($x^2=4$), transp. ($x=0$), or $3$-cycle ($x^2=1$) row of $Q_*$ \\
\addlinespace[2pt]
Supersingular $p=3$, $c=-1$ & $c=-1$, $d=(-1)^h$ & $J\in\{0,3\}$ & $w=0$, $x^2\in\{0,1,3,4\}$ & $Q$ reduces to $x^2(x^2-4)$ ($J=0$) or $(x^2-1)(x^2-3)$ ($J=3$) \\
\addlinespace[2pt]
Dyadic $p=2$, $h$ even (over $XC$) & $c=1$ & $J\in\{0,3\}$ & $x^2\in\{0,1,4\}$, $w^2\in\{1,4\}$ & $3$-cycle row or fibre tests $(1-\lambda)$, $(1+\kappa+\kappa^{-1})J$, $(3-J)(U^2-W^2)U^a$ \\
\addlinespace[2pt]
Dyadic $p=2$, $h$ odd & $c=-1$ & $J\in\{0,3\}$ & $w=0$, $x^2\in\{0,2\}$ & $Q$ vanishes at $x=0,J=0$; fibre tests (5.4) kill $x\ne0$ and $x=0,J=3$ \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{The single line equation}\label{subsec:5.6}

For a monic polynomial $D$ let $r_j(t;D)$ denote the remainder of $C_j(t)$ modulo $D(t)$. By (5.1) we have the integral identity
\begin{equation}\tag{5.5}\label{eq:5.5}
P_m=S_m-\sum_{i=5}^m r_{m-i}(U;Q)R_i .
\end{equation}
All its twists by a line over any tower therefore have the completed meromorphic equation of finite order by \S~5.2. For completeness, in $U^bR_i$, $b\le3$, the three candidate ranks are $i+1,i,i-1$ and the partner ranks are at most $b+1,b+2,b+1$. The only equal ranks occur at $i=5,b=3$. The two leading constituents each occur once, giving with the same line $\xi$ the quotient
\[
\frac{\Lambda(s,P_3\times(P_3\xi))}
               {\Lambda(s,P_4\times(P_4\xi))}.
\]
Both self-pairings have a simple pole at the same translated point or are both units there. This uses absence of self twists on every tower, as in \S~3.3. Every other term is a unit on the right exterior. Reflection proves the left assertion. In particular (5.5) gives a line equation without any power or branch ambiguity.

\subsection{Quadratic remainders and the four letters}\label{subsec:5.7}

A fourth-degree relation leaves too many tensor copies of $U$ for a binary twist. We next construct an integral expression using only quadratic remainders. Here we need agreement at degree-one good primes, at infinity, at monodromy and at two. Section 5.8 will recover exactly the other local data required.

First suppose $C\subset X$ and the image on $A[3]$ lies in a cyclic six in $\mathrm{SL}_2(\mathbb F_3)$. Use a line $\gamma$ reading the scalar sign, trivial on the three-part. In particular it takes a repeated eigenvalue to the corresponding sign. Set $W_\gamma=\gamma W$ and
\begin{equation}\tag{5.6}\label{eq:5.6}
Q_\gamma(t)=t^2+W_\gamma t+W_\gamma^2-3
                                        -(3-J)(W_\gamma^2-1).
\end{equation}
At any ordinary discrepancy the cubic adjustment in $W$ reduces to one at the prime above three, so the remaining unit cubed is the residual sign. In the even row $x=w_\gamma$, and the last summand cancels $3(w_\gamma^2-1)$. In the odd row the two choices have sum $-w_\gamma$ and product $w_\gamma^2-3$. This proves vanishing of $Q_\gamma(U)R_i$ in first trace at all retained degree-one primes, the zero cases following from \S~5.3. The same applies on towers. At two the normalized projective binary image injects into the cyclic residual image by \S~5.5. The other records are abelian there except for the tame odd image, itself metabelian. Thus \S~5.2 proves the identity at two on the entire local group. Put
\[
V_m(D)=S_m-\sum_{i=5}^m r_{m-i}(U;D)R_i .
\]
For $D=Q_\gamma$ this agrees with the true prescription in the indicated comparisons. After multiplying by a native binary test the expression is analytic in the required meromorphic sense with its own exact equation. Indeed the partner of any candidate involves at most $U^2=1+P_2$ times the binary, available by \cite[Theorem M]{Ram} and \cite[Theorems A and 5.1]{KS} with the local conventions of \S~2.7. Lines used in the coefficients only require cyclic changes.

Return to arbitrary $X$. Put $D_0(t)=t^2-W_0^2$, $V^0=V_m(D_0)$. This expression too has the required analytic products. The projective residual action at three is in $S_4$ with sign $c$. From its quotient $S_3$ by the normal Klein four take the character
\[
F_0=3-(1+\operatorname{sgn}-V_2),
\]
where $V_2$ is the standard plane of that quotient. It is zero on projective three-cycles and three elsewhere. We claim the first traces of $F_0 D_0(U)R_i$ and its multiple by $U$ vanish at degree one. For an ordinary discrepancy the repeated residual eigenvalue forces a scalar or a projective three-cycle. In the scalar case the discriminant argument in \S~5.5 leaves only a sign relative to the unadjusted generator. For an inert zero trace both traces $x,w_0$ vanish and at split supersingular primes \S~5.3 applies.

At two on the even-exponent subgroup we need only the preimage of the normal Klein four, a subnormal restriction. The projective injection there makes the binary image metabelian. The angular, permutation and tame comparison records together with it still have metabelian image. On the odd coset $F_0=3$ and $w_0=0$ in trace. In a metabelian binary group the individual tests suffice. Otherwise use the octahedral argument of \S~5.5 with weights $x^2,x^3$, which separate the two nonzero traces, the zero trace being killed already. Thus at two $F_0 D_0(U)R_i=0$ as a parameter. By (5.1) the error $P_m-V^0$ in these comparisons is supported on projective three-cycles.

On $X'=XC$ use the four-letter character of $A_4$ in its two forms
\begin{equation}\tag{5.7}\label{eq:5.7}
B=\operatorname{Ind}_{C_3}^{A_4}1
                  =1+\operatorname{Ind}_{V_4}^{A_4}\eta ,
\end{equation}
where $\eta$ is a nontrivial Klein line. The nonconstant three has exactly those three nontrivial weights. Use all orbits on restriction to the actual image. Every three-cycle fixes exactly one letter. For each component field $Y$ of the first expression we have the true binary by \S~5.1. The residual image at three there is contained in a cyclic six. To obtain fresh higher candidates let $P=MX'(A[3])$. It has the true family by solvable change over $M$. Over $Y$ its group embeds in the product of the original odd group and a cyclic six. Its Sylow two has order at most two. The possible involution fixes $M$ and acts on $A[3]$ by $-I$, the unique involution in that cyclic six. It therefore centralizes all of $\operatorname{Gal}(P/M)$, since $X'\subseteq X(A[3])$ by the Weil pairing and the action on $A[3]$ is faithful over $M$. The fixed field of this Sylow subgroup is Galois of odd degree over $Y$ and carries the true family by cyclic changes from $M$, since the fixing subgroup is central in the solvable group $\operatorname{Gal}(P/M)$. Use this field for the comparison on $Y$. In particular no original high candidate is changed through a nonnormal quartic.

On $X'$ form
\[
D'=\sum_Y\operatorname{Ind}_{Y/X'}V_{m,Y}(Q_\gamma)
                                      -B\,V^0|_{X'}.
\]
Use the second expression in (5.7) for the last term, so only cyclic change is needed there. At degree-one primes the fixed letters have relative degree one, and at two all local identities have been proved on full groups. Thus in these comparisons $D'$ represents the restriction of $P_m-V^0$. At infinity and potentially multiplicative places all component comparisons are exact. For $X'=X$ take $V=V^0+D'$. Otherwise let $\theta$ be a nontrivial line of $A_4/V_4$ pulled to $X'$ and set
\begin{equation}\tag{5.8}\label{eq:5.8}
V=V^0-\operatorname{Ind}_{X'/X}(\theta D').
\end{equation}
The two angular orientations of the cubic quotient are interchanged by an odd permutation, so the induced line has trace $\omega+\omega^{-1}=-1$ on every projective three-cycle. Off these cycles the error being corrected vanishes. This proves the claimed comparisons for $V$ without a denominator.

On any tower from $X$ take all base extension components. Over each old component field the new one is a tower, and a binary cusp native to the final base changes to every new component by the quadratic, cyclic and alternating quartic cases of \S~5.1. If the changed binary splits, keep both line summands on that component. Thus $V$ has meromorphic completed products of finite order with its own equation for every such binary test and every line on every tower. All inductions use the ordinary local projection laws, whose global induction constants multiply to one.

\subsection{Local factors at the remaining odd places}\label{subsec:5.8}

Set $D = P_m - V$; it is a tempered virtual prescription of rank zero that vanishes at infinity, at all dyadic places, and at every place of nonzero monodromy. By \S\S~5.6--5.7, its completed product twisted by any line on any tower satisfies the predicted functional equation and has vanishing first traces at retained absolute degree-one primes. Its tempered unimodular support guarantees absolute convergence of the fixed-$p$ logarithm at $1/2$, with summable squared masses at exponent two as in \S~5.2 and total signed degree zero, so the phase lemma of \S~2.5 forces all good power traces to vanish and kills $D$ at every unramified place.

At each remaining finite place $v \in S$, we claim that the standard and dual local factors of $D_v$ twisted by any local line equal $1$. Prescribing a finite character at $v$ and highly ramified characters at $S \setminus \{v\}$ via Grunwald--Wang suppresses all other discrepancies, leaving a lone ratio that together with its dual is a unit on $\Re s \ge 1/2$ by temperedness and hence has no divisor anywhere by reflection. Being rational in $q_v^{-s}$ with constant term $1$, it is identically $1$, and vertical translations cover arbitrary unramified twists while the same argument holds on all towers.

Fix a global additive character and its trace pullbacks. Because the global epsilon product of $D$ equals $1$ after any finite-order twist, prescribing the twist locally at $v$ and trivially on $S \setminus \{v\}$ leaves the local epsilon quotient invariant; translating by finite-order unramified characters gives arbitrarily small imaginary periods to an exponential of integral conductor exponent, forcing conductor exponent zero. Hence the local epsilon quotient is a twist-invariant constant $e_v$ with $\prod_{v \in S} e_v = 1$. Given any quadratic extension of $X_v$, weak approximation of square classes furnishes a global quadratic extension having that completion at $v$ and splitting at $S \setminus \{v\}$. Upstairs the product-one relation yields local epsilon quotient $e_v^2$, so any local plane induced from a line over that quadratic has trivial standard and dual factors against $D_v$ and epsilon quotient $e_v^2$, since $\dim D_v = 0$ eliminates the induction constant.

At every odd residue characteristic, every irreducible Weil plane is induced from a quadratic extension. Indeed, after an unramified twist its image is finite because a Frobenius power centralizing inertia is scalar by Schur's lemma, and it is solvable. Tetrahedral and octahedral groups have neither a nontrivial normal odd wild subgroup nor a cyclic-by-cyclic tame quotient, leaving cyclic images (which are abelian) or dihedral images (where rotations lift to commuting operators whose two eigenlines swap). For a special block of length $a$ and basic type $T_0$, because $D_v$ has trivial monodromy, the basic twist has zero virtual inertia-invariant Frobenius list, making all shifted standard factors and the extra determinant factor equal to $1$ and giving epsilon quotient $e_v^{a \dim T_0}$ even for nontempered twists. Consequently, for any binary family all standard and dual factors agree place by place and the global epsilon products match, without assuming nilpotence of the odd local comparison image.

Finally, to check exterior nonvanishing against a native binary cusp $\Theta$, compare the true product with the Rankin--Selberg product against $S_m$, whose Euler factors differ only on a set $\mathcal E$ of natural density zero by \S~3.3. Approaching $1 + it$ from the right along real part $\sigma > 1$, Cauchy--Schwarz bounds the modulus of the incomplete logarithmic difference by the geometric mean of
\[
4(m+1)^2\sum_{v\in\mathcal E,\ j\ge1}\frac{q_v^{-j\sigma}}j,\qquad
       \sum_{v,\ j\ge1}\frac{|\operatorname{tr}\Theta_v(g_v^j)|^2}
                                  {j q_v^{j\sigma}} .
\]
Partial summation makes the first term $o(\log(1/(\sigma - 1)))$, whereas the incomplete self-pairing converges for $\sigma > 1$ by Rankin--Selberg theory or the positive-series argument of \S~7 and makes the second $O(\log(1/(\sigma - 1)))$, so the meromorphic quotient has order zero at $1 + it$. Finite omitted factors are units on $\Re s \ge 1$ by temperedness on the elliptic side and the strict center bounds on the $\Theta$ side~\cite[\S~1.1, discussion following (1.1) and n. 1]{BB}, while reflection handles $\Re s \le 0$ and only $m = 1$ allows a translated dual pole. This completes Theorem~C.1, including a native line alongside $\Theta$.

\section{Successive elementary layers over the real or CM field}\label{sec:6}

We prove C.2 and the examples of C.1. The layer tests concern the action of the specified stabilizer. In particular a large three-subgroup of an auxiliary Galois group need not itself have exponent three.

\subsection{Two observations about the stabilizer}\label{subsec:6.1}

Suppose $N_0 J$ is solvable with $N_0$ normal and let $K_0\triangleleft J$ lie in $N_0$ and be subnormal there. On an elementary layer $A_i/A_{i-1}$ of an $N_0J$-normal series for $N_0$, set
\[
W_i=A_i/\big(A_{i-1}(A_i\cap K_0)\big).
\]
The subgroup $K_0$ acts trivially on every simple $J$-factor of $W_i$. Indeed iterated commutation of $A_i$ with $K_0$ eventually enters $A_i\cap K_0$ by subnormality. The commutator filtration is $J$-stable by normality in $J$.

We use the affine filtration proved in \S~8.1, recalling its effect on a single layer. Between the two subgroups $A_iJ$ and $A_{i-1}J$, quotient first by $A_{i-1}$ and then by the intersection of the translation layer with the image of $J$. This intersection is normal since the layer is abelian. The quotient is split. Refining the remaining translation module by a composition series gives steps with effective closure $V\rtimes D$, where $D$ is the image of $J$ on the corresponding simple factor $V$. The kernel of that action is normal in the split group and fixes the point field. In particular the factors in use are subquotients of $W_i$.

Let $J/K_0$ be nilpotent and write $J_2$ for the full preimage of its Sylow two. Under just the two-element hypothesis of C.2, $J_2$ is subnormal in $N_0J$. Indeed $N_0J_2$ is subnormal since $N_0J/N_0$ is nilpotent. In this smaller group apply the filtration with point group $J_2$. Its effective actions factor through $J_2/K_0$. In characteristic two a two-group has only the trivial simple module. In odd characteristic each two-element acts trivially on the whole module $W_i$, by semisimplicity of this single operator and the assumption on the original simple factors. Elements of two-power order lift to such elements by taking primary parts. All effective actions are trivial, giving cyclic steps. This also explains why restricting to smaller acting groups causes no problem for the cross-characteristic tests.

\subsection{The fields on which to compare}\label{subsec:6.2}

Let $K,H,N,L,R$ be as in C.2. In the construction of \S~2.3 let $R_0=R$ in the real case and $R_0=R^+$ in the CM case. Apply \cite[Theorem 5.4.1]{BLGGT} to $R_0/F$ with avoidance extension $L/R_0$, obtaining $B_0$ totally real, Galois over $F$ and linearly disjoint from $L$ over $R_0$. Put $B=B_0R$. Thus $R\subseteq B$, $B/F$ is Galois, totally real or CM, $B\cap L=R$ by disjointness, and the true symmetric powers are available over $B^D$ whenever $D\le\operatorname{Gal}(B/F)$ is solvable. Here the binary attachment, the good comparison after a finite character correction and the recovery of tempered local lengths take place within totally real or CM fields. The simultaneous choice can also be made before fixing the degrees by using the binaries and then \cite[Theorem A]{NT}.

Set $P=BL$ and use $u$ for restriction to $L$. The subgroup $N_0=\operatorname{Gal}(P/B)$ identifies with $N$ and $K_0=N_0\cap u^{-1}(K)$ with $K$. It is normal in $\operatorname{Gal}(P/E)$ and subnormal in $N_0$. For a tower $T/E$ write $\Gamma=\operatorname{Gal}(TP/T)$, regarded by restriction as a subgroup of $\operatorname{Gal}(P/E)$. Inflate the finite twist through $TL^K/T$. It is trivial on $\Gamma\cap K_0$. Apply integral Brauer induction on $\Gamma/(\Gamma\cap K_0)$. For each preimage $I$ of an elementary inducing subgroup put $J=IK_0$. Then
\begin{equation}\tag{6.1}\label{eq:6.1}
\Gamma\cap J=I,\qquad (TP)^I=TP^J,\qquad
                J/K_0\simeq I/(\Gamma\cap K_0) .
\end{equation}
The middle field on the right is the compositum of $T$ and $P^J$, hence a tower over $P^J$. All inducing characters combine with the pulled native line on that field. Under $u$ the modules in \S~6.1 are precisely the prescribed $K$-removed modules, restricted through $J$.

Write $\bar J$ for restriction to $B$. The starting field $P^{N_0J}=B^{\bar J}$ has both true families, since $\bar J$ is a quotient of $J/K_0$. The field $P^{J_2}$ is a tower over it by \S~6.1, and
\[
P^{J_2}/P^J
\]
is odd nilpotent Galois. In particular the two-element test alone gives the signed pair assertion with all indicated finite twists. Apply \S~3.3 on each $P^J$, make the cyclic changes to $TP^J$ and use \S\S~3.1 and 3.6. This application needs no binary match on $P^J$ before odd descent.

\subsection{Obtaining the binary on the comparison field}\label{subsec:6.3}

Let $J_{23}$ denote the full preimage in $J$ of the product of the Sylow $2$- and $3$-subgroups of $J/K_0$, and start over $P^{N_0 J_{23}}$. On every effective simple module for the point group $J_{23}$, the action factors through this nilpotent $\{2,3\}$-group. On odd layers the $2$-part acts trivially, while the $3$-part acts trivially in characteristic $3$ (by normality and the invariant-vector lemma) and in characteristics exceeding $3$ by hypothesis. On binary layers the normal $2$-part acts trivially, leaving a $3$-group of exponent dividing $3$.

To justify binary transfer in that last setting, consider an extension with normal $2$-group and $3$-group quotient of exponent dividing $3$; we show that any binary cusp remaining cuspidal at the top admits strong base change to every intermediate field. Proceeding by induction on the order of the Galois closure, factor the path into primitive steps (since the group hypothesis passes to sections). In any nonnormal faithful primitive action of a solvable group, the minimal normal subgroup of translations is an elementary abelian regular subgroup $V$; the normal $2$-group must have nontrivial image (as a $3$-group has only prime cyclic primitive actions), so its image contains $V$ by transitivity and coincides with $V$ because the faithful irreducible complement $D$ has trivial normal $2$-core. The complement $D$ is therefore a $3$-group of exponent $3$, and when $D$ is cyclic and nontrivial its faithful simple binary module is a plane (from the factorization of cubic roots over $\mathbb F_2$), so \S~5.1 supplies the transfer.

When $D$ is noncyclic, every proper subgroup $D_1 < D$ already admits the prescribed cusp over its fixed field (moving first to the fixed field of $V D_1$ and working inside $V D_1$). Descending from the fixed field of an index-$3$ normal subgroup of $D$ to the point field with the unique prescribed determinant (invariance being guaranteed by the upper good Euler lists), one obtains a candidate whose base changes to the fixed fields of all cyclic subgroups of $D$ match the known cusps over the common top; because determinants force the relative discrepancy character on each cyclic subgroup to have square one, it is trivial. Since every local Weil element maps into a cyclic subgroup, the local restriction at the corresponding prolongation captures that element with its full $\mathrm{SL}_2$ coordinate, establishing a strong comparison (and cuspidality persists since any splitting would survive to the top).

This supplies both true binaries over $P^{J_{23}}$. The remaining Galois degree down to $P^J$ is prime to $6$, and at each descending prime cyclic step of order $r \ge 5$ the determinant-normalized descent of the elliptic binary has rational arithmetic support by \S~5.2. At any finite Weil element with trivial monodromy, the entries have the prescribed $r$-th powers, so ratios of paired entries lie in a compositum of two fields of degree at most $2$ over $\mathbb Q$, whose Galois group has exponent at most $2$ and therefore excludes nontrivial $r$-th roots of unity; at a monodromy place the determinant and odd restriction fix the special line, while infinity splits. Iterating down yields both true binaries on $P^J$.

Applying \S~5 over $P^J$ with the odd comparison field $P^{J_2}$ (and the binary of the second curve where needed; an equal-rank pole would force projective equivalence by \S~3.2) and projecting the functional equations via~(6.1) preserves finite meromorphic order and exterior units while cancelling induction constants globally, completing Theorem~C.2. In particular, when $N$ is supported on $\{2,3\}$, $H/K$ has odd order, and every $3$-element of $H/K$ has order at most $3$, every $2$-element of $H$ and every cube $t^3$ of a $3$-element $t \in H$ lie in $K$, so both act trivially on all simple factors by \S~6.1 (and there are no layers of characteristic $> 3$). For a $2$-group $N$ with $K = 1$, only the cube condition on binary layers remains; for instance, if every $3$-element of $\operatorname{Gal}(R/F)$ has order at most $3$, then every cube upstairs lies in the $2$-group $N$ and is trivial.

We distinguish a stronger input used in \S~9.4. Suppose that the starting field already carries the true symmetric cusps and that the stabilizer of the target contains a subnormal subgroup of index prime to six in the solvable closure. Here the index is taken inside the stabilizer. By \S~8.1 each effective affine complement on the route to that target is a quotient of the stabilizer killing this subgroup. On an edge with group $V\rtimes D$ the field of $V$ is reached by cyclic steps since $D$ is solvable. All further intermediate fields above it are reached by cyclic steps inside $V$. Thus the upper availability in Proposition 8.1 is satisfied on that edge.

The lower field of the edge can be mixed. Its actual elliptic family retains irreducibility under every finite restriction, the arithmetic weight one of the binary determinant and rational arithmetic polynomials. An absolute degree-one prime there lies over an absolute degree-one prime of the original field with the same polynomial. At nonzero trace the only possible odd prime-order ambiguity in its quadratic splitting field has order three, excluded because $|D|$ is prime to six. At zero trace the binary auxiliary and cancellation by the scalar square and odd power in Proposition 8.1 apply. The simultaneous local tests of \S\S~2.6--2.7 restore the omitted places on that edge. Hence the input at each subsequent lower field is again strong. Only with this extra prime-to-six argument do we obtain the two unrestricted genuine symmetric cusps needed in \S~9.4. The odd comparison at the end of \S~6.2 alone gives density-one agreement for the higher powers.

\subsection{A construction with alternating elementary layers}\label{subsec:6.4}

We give the group construction in a form used again in \S~9. Begin with $N_1=C_q$ and an independent $C_r=\langle s\rangle$ for an odd prime $r\ne q$, acting trivially on $N_1$. Here $q$ is prime and may be two. Let $k$ be generated over the binary field by a primitive $r$-th root of unity. Set
\[
V_2=k[N_1],\quad N_2=V_2\rtimes N_1,\quad
                  K_2=V_2,\quad B_2=k e_1 .
\]
Use the additive group of the group algebra. The action of $N_1$ is left translation, $s$ acts by the primitive scalar, and $e_1$ denotes the identity coordinate. The orbit of this vector spans the module over the binary prime field. The point subgroup $B_2$ has trivial core in $N_2$ and is normal in $K_2$.

For $i\ge3$ take $A=N_{i-1}$, $B=B_{i-1}$ and $D_0=V_{i-1}$. Let $k_i$ be the prime field of characteristic three for odd $i$ and two for even $i$. Use
\begin{equation}\tag{6.2}\label{eq:6.2}
\begin{aligned}
 U_i&=k_i[A]/k_i[A]^{D_0},&
 V_i&=U_i\big/\bigcap_{a\in A}a[U_i,B],\\
 N_i&=V_i\rtimes A,& K_i&=V_i\rtimes K_{i-1},&
 B_i&=[V_i,B]\rtimes B .
 \end{aligned}
\end{equation}
Here $[U_i,B]$ is the span of the differences under $B$. The automorphism $s$ permutes the basis through its action on $A$ with no scalar on these layers. Both quotients are stable under it. Averaging over $D_0$ alone gives $[V_i,D_0]=V_i$. It is important that no averaging over the whole of $A$ or over $s$ is required.

For the induction assume $B$ core-free in $A$ and $D_0\cap B<D_0$. For $v\in D_0\setminus B$ use the linear functional given by
\[
\mathbf1_B-\mathbf1_{Bv}.
\]
It is left $B$-invariant and has zero sum over every $D_0$-orbit, since right translation by $v$ preserves each such orbit by normality. Thus it descends to $V_i$ and kills $[V_i,B]$. It detects the identity coordinate. In particular $[V_i,B]$ is proper. In odd characteristic the positive support forces a member of the kernel of the $A$-action to lie in $B$. In characteristic two intersect the supports $B\cup Bv$ for two distinct nonidentity right cosets in $BD_0$, possible because $[D_0:D_0\cap B]$ is then a nontrivial power of three. The kernel again lies in $B$, hence is trivial by normality. The last quotient in (6.2) gives trivial intersection of the translates of $[V_i,B]$. Projection to $A$ followed by intersection with $V_i$ proves core-freeness of $B_i$ in $N_i$. Its subnormality in $N_i$ and $K_i$ follows by induction since $B_i$ is normal in $V_i\rtimes B$ by the coinvariant quotient.

The Fitting subgroup of each $N_i$ for $i\ge3$ is $V_i$. The preceding group has trivial normal core at the new prime, by induction from the binary Fitting subgroup at level two. A normal subgroup at any other prime centralizes $V_i$ and is trivial by faithfulness. The same proof works for $K_i$ with the restricted faithful action. For $q=2$ the group $N_2$ is itself a two-group. For odd $q$ its Fitting subgroup is $V_2$ by faithfulness. Consequently $K_h$ has Fitting height $h-1$ for either choice.

Use Lemma 8.3 at each step with the identity vector, which generates all the required quotients under translation. At the first binary layer over the totally real starting field arrange one flip above each real place of the ground field. Its image is conjugate to $e_1$. At later layers retain that section involution by the odd-kernel and paired-coordinate arguments of \S~8.4. The latter is applied to the regular module before taking the quotient.

The resulting $G_1=N_h\rtimes C_r$ has derived group $K_h$, generated first by commutation with $s$ on $V_2$ and then with each preceding kernel. In fact $[G_1,K_h]=K_h$. The normal closure of the chosen real flip is $K_h$ by translation, scalar multiplication and the same commutators. At the third layer the image of the identity coordinate in $V_3/[V_3,B_2]$ is nonzero by the functional above, and its representative is fixed by $s$. This remains true for $r=3$, even though the cubic cannot be averaged in characteristic three. At the last step varying the new inertia prime outside all earlier ramification sets gives distinct normal closures.

\subsection{An arbitrary fixed real quadratic base}\label{subsec:6.5}

Fix the real quadratic $X$ of \S~1.1 and any cyclic cubic field over the rationals. Use them for $N_1=C_2$ and $C_r=C_3$ respectively, with the notation meaning that their compositum has these two Galois factors. Let $h\ge4$, let $L$ realize $G_1$ over the rationals and put
\[
H=B_h\rtimes\langle s\rangle,\quad
             E=L^H,\quad M=L^{B_h},\quad R=L^{K_h}.
\]
Then $R$ is the initial compositum and the maximal totally real field of $L$, and $E\cap R=X$. Some conjugates of the flip belong to $H$ and others do not, giving mixed signature. The largest subnormal subgroup in $H$ is $B_h$ over either base. Indeed an element projecting nontrivially onto the cubic would, by repeated commutation on $V_2$ in the level-two quotient, force all of $V_2$ into the projection of that subgroup, contradicting $B_2<V_2$. The core over the rationals is trivial by core-freeness in $N_h$. By \S~8.1 the common smallest tower is $M=ER$, cubic over $E$.

The group above the maximal real subfield of the minimal closure over $X$ still has height $h-1$. If $I$ is the core of $H$ in $K_h H$, the intersection of all its $G_1$-conjugates is trivial. Thus $K_h$ embeds in the product of its images modulo those conjugates. The images are isomorphic, and height is monotone on subgroups and quotients and takes the maximum on products. The image in the closure $L^I$ is precisely the group over $R\cap L^I$, its maximal real subfield.

For the permutation obstruction over $X$, the stable closure of $s$ contains $K_h$ in its derived subgroup by successive commutation. Its fixed points include the identity coset and the coset given by the third-layer vector above. The average number of fixed points on $K_hs$ is one by transitivity of $K_h$. Over the rationals both base cosets modulo $K_hH$ lift to fixed points since $N_1$ commutes with $s$, and the identity coset again lifts at least twice. The average there is two. Thus the permutation varies on a coset of the derived group of the stable closure. Every element of that coset normally generates the closure. Any subnormal subgroup containing one contains the closure, and every line on it is constant on that coset. This applies after conjugation as well, excluding even a complex span of such inductions. Auxiliary towers do not alter the obstruction by the invariants argument of \S~4.

Every non-CM elliptic curve over $X$ is modular \cite[Theorem 1]{FLHS}. Thus $M$ has the genuine family by \cite[Theorem A]{NT} and cyclic changes. On the path from $X$ to $E$ the effective complements are quotients of the cubic by \S~6.1. In characteristic three the action on each simple module is trivial. In characteristic two the only nontrivial step is an alternating quartic. Thus the binary over $E$ is true by \S~5.1. Apply \S~5 to every native binary on every tower over $E$. All simultaneous twists through the remaining relative cubic are sums of lines. For an independent second curve the rank-two coincidence is excluded by \S~3.2. For all pairs of degrees the odd descent of \S~3.3 over $E$ gives the signed prime law by \S~3.6 with each relative cubic character, also after a tower. This proves the concrete assertion of C.1 and the example of \S~1.1.

\section{The five-letter groups and a common half-plane for finite twists}\label{sec:7}

We finish Theorem B and prove C.3. We use the finite reduction of \S~4 with quotient $Q$ and perfect residual $P$. In the five-letter case it identifies $P$ with the derived group of $Q$ and embeds the ambient group in $Q\times G/P$. We first work over the totally real ground field. All real conjugations in the five-letter action are assumed to be double transpositions.

\subsection{The central alternating case}\label{subsec:7.1}

Let $Q$ be a central extension of $A_5$. We give the binary construction and the character calculation for an arbitrary central kernel. The even permutations act by rotations on the real four-space of coordinate sum zero. On the two summands of its exterior square cut out by the Hodge star they give maps to $\mathrm{SO}_3=\mathrm{PU}_2$. For a rotation with plane angles $\alpha,\beta$ the two new angles are $\alpha+\beta,\alpha-\beta$ by taking wedges. At a five-cycle the plane angles may be taken as $2\pi/5,4\pi/5$. Thus the two maps are faithful by simplicity and the two traces on the five-cycle classes are interchanged.

Take the fibre product $J$ of $Q$ and the two pulled-back special unitary double covers over $A_5$. Write $Z$ for the central kernel of $J\to A_5$, $U,V$ for its two binary representations, and $\kappa$ for the commutator of lifts of a Klein basis. It has square one since the squares of the lifts are central. In each binary cover it maps to minus identity. Otherwise the two commuting lifts would lie in a common torus, whose rotation image has only one half-turn. A character $\chi$ of $Z$ extends to $J$ precisely when it kills $\kappa$. Indeed it then extends over the Klein preimage by abelian extension after killing its commutator, and over the cyclic three and five preimages. Determinants of the induced characters extend $\chi^{15},\chi^{20},\chi^{12}$. The exponents have greatest common divisor one.

The two rows of types, up to lines, are
\begin{equation}\tag{7.1}\label{eq:7.1}
\begin{array}{c|l}
       \kappa & \text{types}\\ \hline
       +1 & 1,\ \operatorname{Ad}U,\ \operatorname{Ad}V,\
                    U\otimes V,\ \operatorname{Sym}^4 U\\
       -1 & U,\ V,\ \operatorname{Sym}^3 U,\ U\otimes\operatorname{Ad}V .
 \end{array}
\end{equation}
Indeed put $a=\operatorname{tr}\operatorname{Ad}U$ and $b=\operatorname{tr}\operatorname{Ad}V$. At orders one, two and three both give $3,-1,0$. At the two five-cycle classes their values are the roots of $t^2-t-1$ in opposite order. The squared absolute traces in the two rows are respectively
\[
\begin{aligned}
     &1,\ a^2,\ b^2,\ (1+a)(1+b),\ (a^2-a-1)^2,\\
     &1+a,\ 1+b,\ (1+a)(a-1)^2,\ (1+a)b^2 .
 \end{aligned}
\]
Each has average one with class sizes $1,15,20,12,12$. These are irreducibles and the repeated dimensions within a row are distinguished even after scalar twists. For a fixed central character choose its row and correct each entry by a line using the extension test. The squared dimensions sum to $60=[J:Z]$ in each row, exhausting the central character by reciprocity. This includes all irreducibles pulled back from $Q$.

Lift the two projective Galois actions by Tate \cite[Theorem 4]{Se77}, \cite[\S~1.1 and Theorem 2.1.1]{Pat}. The lifts are finite, irreducible and totally odd, since each real conjugation lifts to a nonscalar involution. The weight-one theorem of Pilloni and Stroh \cite[Th\'eor\`eme 0.3]{PS} gives weak cuspidal matches. The binary upgrade of \S~2.7 as observed in \S~5.1 gives all places. For the adjoints use \cite[Theorem 9.3]{GJ}, since no nontrivial line stabilizes an icosahedral binary. Such a self twist would be quadratic by determinants and would make the binary dihedral. Use \cite[Theorem M]{Ram} for the binary product, \cite[Theorems A and 5.1]{KS} for the binary by ternary product and \cite[Theorem B and Theorem 6.1]{KS} for the cube. Restore the determinant twists in the adjoints and fourth power as in \S~2.7. In particular the degree-six entry uses the binary times the other adjoint. At each step a fixed projective identification leaves only a finite scalar character, because both actions are linear. Correct by that character. For a finite irreducible any unitary isobaric match is cuspidal. Indeed the pole order at one of its incomplete endomorphism product is one by Brauer induction, Hecke nonvanishing and reciprocity on the finite side. On the automorphic side it is the sum of the squares of the multiplicities. This proves cuspidality of the adjoints and the cube before using the transfers requiring them, in particular \cite[Theorem 7.3.2]{Ki} for the fourth power. Thus no general symmetric fifth-power theorem for weight one enters.

\subsection{The symmetric four-dimensional type at every place}\label{subsec:7.2}

Now let $Q = S_5$ and let $D$ be its totally real sign quadratic field. The nonidentity coset swaps the two $5$-cycle classes and hence exchanges the two $3$-dimensional irreducibles of $A_5$, so quadratic induction of either yields the $6$-dimensional irreducible of $S_5$. By~(7.1), the $4$-dimensional permutation complement $V_4$ restricts projectively over $D$ to the tensor product of a binary lift with its Galois conjugate, because the positive row contains a unique $4$-dimensional representation up to scalar and conjugation swaps the two projective embeddings. Any operator commuting with this representation up to scalars yields a character of the perfect group $A_5$ and hence acts as a scalar by Schur's lemma; the projective centralizer is therefore trivial, so the tensor induction and $V_4$ agree projectively over the full base group $F$.

The quadratic binary Asai transfer~\cite[Thm. D(a)]{Ram02}, \cite{Kr} provides a weak automorphic match to this tensor induction, and twisting by the finite scalar character from the projective comparison matches $V_4$. The two Asai sign choices differ by the sign character of $D/F$, so reversing sign on odd permutations is absorbed into the same twist, with orientation pinned down by $\operatorname{tr} V_4((12)) = 2$. The endomorphism pole count guarantees cuspidality, uniqueness identifies its quadratic base change with the true alternating $4$-dimensional cusp, and consequently the lower cusp is tempered with prescribed archimedean parameters (as every real place splits in $D$).

To avoid appealing to a general all-place Artin comparison, we check finite places directly. At any finite place, the decomposition group has solvable image in $S_5$: every intransitive subgroup lies in $S_4$ or $S_2 \times S_3$, while a transitive solvable subgroup lies in the affine normalizer of a Sylow $5$-subgroup (otherwise it contains all six Sylow $5$-subgroups, which generate $A_5$). Both $S_2 \times S_3$ and the affine normalizer are metabelian, so all their irreducibles are subnormal line inductions by \S~5.2. Inside $S_4$, the standard $3$-dimensional representation (up to sign) is induced from a Klein weight extended to its index-$3$ stabilizer, whereas every proper subgroup lies in a Sylow $2$-subgroup, a point stabilizer, or $A_4$ and thus uses only subnormal line inductions or binary types; together these account for every local type in the restriction of $V_4$.

Each local test arises as the local restriction of a global finite probe admitting a strong isobaric match: Grunwald--Wang globalizes lines (allowing order enlargement), successive cyclic prime steps with one prolongation of the chosen place globalize cyclic-tower line inductions, polynomial approximation plus \S~2.7 handles nonnormal cubics, and the binary of $S_4$ descends from $S_3$ via quadratic induction (with the same applying to dual types).

Comparing the cusp and the finite prescription against the dual of each globalized probe uses standard Rankin--Selberg functional equations on the automorphic side and Brauer induction on the Artin side. Twisting by a character trivial at the selected place and highly ramified at all other exceptional places yields equality of local factors and hence of pole orders at $s = 0$ by temperedness and \S~2.6. Since tempered pole orders pair equal irreducible Weil types with equal $\mathrm{SL}_2$ lengths and every finite prescription has length one, the cusp contains each type with full multiplicity, matching the finite squared norm; comparing endomorphism products equates the two squared norms and positivity forces equality, proving strong matching at every finite place (and likewise for the sign twist).

\subsection{The comparison of the two fives}\label{subsec:7.3}

Let $\epsilon$ denote sign, and $W$ the complement of $1+V_4$ in $\operatorname{Sym}^2 V_4$. The standard summand is given by coordinatewise products projected to the coordinate-sum-zero space. The determinant of $W$ is one and its trace is
\[
r(g)=\tfrac12(v(g)^2+v(g^2))-1-v(g),\qquad
                    v(g)=\#\operatorname{Fix}(g)-1.
\]
On $A_5$ the values are $5,1,-1,0,0$ in the order of \S~7.1, of norm one. The strong match on $D$ is the fourth power in (7.1) corrected by the inverse square of the binary determinant. It is invariant by the finite polynomial comparison and isobaric uniqueness, and has a unique quadratic descent $B$ of determinant one by odd rank. This descent is self-dual by uniqueness, tempered by its change to $D$, and has trivial exponents on the complex Weil subgroups. Together with sign twists the degrees $1,1,4,4,5,5,6$ exhaust the ordinary group.

For a retained prime let $g$ denote any power of Frobenius and $a$ the corresponding trace on $B$. Even permutations give exact agreement by restriction to $D$. At odd permutations the reciprocal spectrum of product one has prescribed squares, giving the following table.
\begin{equation}\tag{7.2}\label{eq:7.2}
\begin{array}{c|r|c|c}
 \text{cycle type}&r& a &(a^2-a)-(r^2-r)\\ \hline
 (2)&1&5,1,-3&20,0,12\\
 (4)&-1&3,-1&4,0\\
 (2,3)&1&3,1,-1&6,0,2
 \end{array}
\end{equation}
For a transposition the entries are signs. For a four-cycle they are three signs and the pair $i,-i$. For order six there is one entry one and two reciprocal pairs each of sum $1$ or $-1$. In each row the first trace determines the list. The incomplete quotient
\[
\frac{L(s,B\times B)L(s,B\otimes\epsilon)}
            {L(s,W\otimes W)L(s,W\otimes\epsilon)}
\]
has a nonnegative Euler logarithm, including every power, by (7.2). It is a unit at one by the two simple endomorphism poles and nonvanishing of the other terms, on the Artin side by Brauer induction. Its logarithm is therefore analytic near one on the branch from the right.

We recall the positive-series argument. A Dirichlet series with nonnegative coefficients cannot be analytic at a finite real abscissa of convergence. Otherwise expand at a point just to its right in a disc extending strictly to the left of that abscissa. In the Taylor series toward the left all derivative contributions from individual summands are nonnegative. Interchanging by monotonicity sums the original series farther left, a contradiction. Since every wrong first list costs at least two, the exceptional set $\mathcal B$ of primes for either five satisfies
\begin{equation}\tag{7.3}\label{eq:7.3}
\sum_{v\in\mathcal B}q_v^{-\beta}<\infty
                       \quad\text{for some }1/2<\beta<1 .
\end{equation}
This argument needs only a neighborhood of one. It supplies no exact equation for the discrepancy on the whole plane.

\subsection{Induced twists and the sextic field}\label{subsec:7.4}

Return to the full extension. The perfect type in \S~4 is first realized on the ground field or, for the exchanged pair, on the totally real sign quadratic. In the central alternating case the type extends over the central product by extension of its character on the scalar intersection. The multiplicity representation comes from a subgroup of the solvable quotient satisfying the line criterion of Theorem B. Change the realized type through the corresponding cyclic steps, twist by the inducing line and induce back. The restriction is still irreducible on $P$. Thus the endomorphism pole calculation gives cuspidality, including after final irreducible induction. With the five present in the ordinary symmetric case the same argument gives a cuspidal candidate. The exceptional primes started on the ground field, so all lifted exceptions and their projections are over the original set in (7.3), apart from finite omissions. The correcting endomorphism logarithm converges absolutely near one. This justifies the same pole count.

For a nontrivial irreducible on an intermediate field, its induction to the base contains no trivial constituent. Hence in the strong cases its Artin function is entire. For a positive symmetric degree of the Hilbert source pair its genuine cusp over $F$ with the induced finite type by Rankin theory, including the line from $F$. The finite type has one angular exponent at each embedding even after a common twist. The symmetric cusp has distinct angular exponents. This rules out a translated pole, and gives entireness with the bounds of \S~2. The assertion uses projection of the finite twist to $F$ and does not require a transfer of the high cusp to the intermediate field.

For the ordinary symmetric quotient $P=A_5$, write $W$ also for the alternating five. The multiplicity of $W$ in the restriction of $\operatorname{Ind}_H^G\lambda$ to $P$ is
\begin{equation}\tag{7.4}\label{eq:7.4}
[G:PH]\,
          \langle\lambda|_{H\cap P},W|_{H\cap P}\rangle.
\end{equation}
Every Mackey term gives the same inner product since $W$ is invariant under $G$. Thus the vanishing condition of B is exact for avoiding this type. For the trivial twist it holds precisely for $H\cap P$ equal to $A_5$ or an $A_4$. Indeed on $A_4$ the five is the three plus the two nontrivial lines. On $S_3$ it is one plus twice the plane, on the order-ten dihedral group one plus the two different planes, and on the Klein group one plus the regular representation. The cyclic cases follow directly from the displayed values on $A_5$. This exhausts proper subgroups by the orbit and Sylow argument of \S~7.2.

There is also a reduction of the general meromorphic equation. Write $K$ for the symmetric extension, $L_0=L^P$, and $X$ for the sextic field of the five-Sylow normalizer in $K$. Thus $K\cap L_0=D$ and $KL_0=L$. On the six Sylow groups the permutation restricts to $1+W$ on the alternating group by the order-ten restriction above. A transposition is in no affine normalizer since a nontrivial affine involution fixes only one point of the five. Its trace on the permutation is zero, so
\[
\mathbb C[S_5/F_{20}]=1+\epsilon W .
\]
For each tower $U/F$ inside $L_0$ missing $D$ the same formula holds for $XU/U$. It suffices to obtain the exact meromorphic equation on these sextic fields with every line from $U$ and trivial finite twist. Divide by the ordinary standard function on $U$ to isolate $\epsilon W$, and twist the line by sign to obtain $W$. If $U$ contains $D$ the alternating five is already available by cyclic change from $D$, intersecting the tower subgroups with the sign subgroup. For any intermediate above $U$ induce its finite twist first to $\operatorname{Gal}(L/U)$. The multiplicity inductions in \S~4 have fields still reached by cyclic steps inside $L_0$, so the same argument there covers all terms, with their inducing lines. Conversely the sextic tests are special cases. Division in this equivalence preserves the exterior units and meromorphic equations, with no implication of entireness.

\subsection{Finite twists of unbounded dimension}\label{subsec:7.5}

We now prove the finite approximation needed for C.3 over any number field $k$. Suppose $O\triangleleft G$ has class at most two and order prime to $r$, with $G/O$ an $r$-group, $r=2$ or $3$. Assume $r$-th powers in the quotient act trivially on $O/O'$. For $r=2$ we also allow instead, for every two-element $t$ on $V=O/Z(O)$,
\begin{equation}\tag{7.5}\label{eq:7.5}
t^4=1,\qquad |(t^2-1)V|\le9 .
\end{equation}
Each irreducible of every subgroup has a tempered unitary cuspidal candidate with trivial complex exponents, matching all good polynomials outside a set satisfying (7.3). We prove the assertion for one group, explaining inheritance along the way.

Write $G=O\rtimes P_r$ with $P_r$ a Sylow group. Under the first assumption each $t^r$ for $t\in P_r$ centralizes $O$. In fact an automorphism trivial on $O/O'$ fixes $O'$ by class two and its difference from identity is a homomorphism from $O/O'$ to $O'$. This kernel has order prime to $r$. The conclusion passes to subgroups by Sylow conjugacy. Condition (7.5) also passes, since the new central quotient is a subquotient of $V$.

For an irreducible choose an $O$-type $\sigma$. Its stabilizer is $O\rtimes P_0$ with $P_0\le P_r$. The type extends there. The cocycle of intertwiners on $P_0$ has class killed by $\dim\sigma$ by determinants and by $|P_0|$ by determinants in the twisted regular representation. These integers are coprime. The multiplicity space is now an ordinary irreducible of $P_0$, induced from a line by nilpotence. Induction in stages reduces the problem to an irreducible $\tau$ on a subgroup containing $O$ with irreducible restriction to $O$. This reduction uses only subnormal induction since the quotient is a prime-power group.

Rename this subgroup $G$. Over the field of $O$ we have the strong match of $\sigma$ by nilpotent monomiality and cyclic induction. There is a unique descent to $k$ with determinant $\det\tau$. Indeed descend through prime cyclic steps inside $P_r$. At each reached subgroup containing $O$, two descents with this cuspidal change differ by a character of the relative group, by Lemma 2.1. Equal determinants kill it by coprimality. Thus the already chosen descent is invariant at the next step by its top and determinant, and precisely one cyclic choice has the required determinant. This proves existence, uniqueness and compatibility under all changes to subgroups containing $O$. Temperedness and the complex exponents are read upstairs.

To test a given Frobenius $oy$, $o\in O$, $y\in P_r$, first change to the field of $O\rtimes\langle y\rangle$. There is a prolongation of relative degree one with this very Frobenius. The change is the determinant-normalized candidate there. Only finitely many subgroups occur, so estimates at these degree-one prolongations suffice. We may thus take a cyclic complement with generator $y$.

Let $Z$ be the inverse image of the scalars of $\sigma$ in $O$. Then $W=O/Z$ has a perfect alternating bicharacter by taking scalar commutators, with radical zero by Schur's lemma. Conjugation by the matrices of $O$ makes representative matrices for distinct elements of $W$ eigenvectors with distinct characters. They span the full endomorphism algebra by irreducibility, so give a basis and $|W|=(\dim\sigma)^2$. By coprime averaging split
\[
W=W^{y}\oplus (y-1)W=B\oplus A .
\]
The summands are orthogonal and separately perfect. For the given element $oy$ choose a maximal isotropic subgroup $I$ of $B$ containing the $B$-coordinate of $o$. This exists by enlarging its cyclic subgroup. Its perpendicular in $B$ equals $I$, since any additional perpendicular vector could be adjoined. Let $Y$ be the inverse image of $I\oplus A$ and $J=Y\rtimes\langle y\rangle$. This subgroup is normal with abelian quotient $B/I$. It contains $oy$ and all its conjugates.

The inverse image of $I$ acts by commuting matrices. Its weights form a torsor under the characters of $I$ by the perfect pairing and their common scalar on $Z$. There is a $y$-fixed weight since the number of weights is prime to $r$. Its stabilizer is $J$. Its space affords a representation $\tau_I$ irreducible on $Y$ by transitivity of $O$ on the weights and irreducibility on $O$. It induces to $\tau$ and has projective translation group exactly $A$, since the pairing on $A$ is nondegenerate. Its dimension is $\sqrt{|A|}$. We next compare this smaller representation at generator elements.

\subsection{The minimum of the character norm}\label{subsec:7.6}

First take $y^r$ acting trivially on $W$. In the representation on the weight space its action on the image of $Y$ is trivial. Indeed it fixes the scalar center, and an automorphism trivial on the central quotient and center differs from identity by a homomorphism to that center, of order prime to $r$. Thus $y^r$ acts by a scalar. If $A=0$ the block is a line. Otherwise on $J_0=Y\rtimes\langle y^r\rangle$ the representation has nilpotent image and is irreducible. Take its true cusp and descend through the cyclic step of degree $r$ with the specified determinant.

At every element $h$ outside $J_0$ its $r$-th power is scalar on the representation, since the sum of the $r$ powers of the corresponding action on $A$ vanishes by absence of fixed vectors. The endomorphism basis labelled by $A$ has just one fixed line under conjugation by $h$, the identity line with eigenvalue one. Thus the prescribed squared trace norm is one. The two lists have identical $r$-th powers and determinant. Divide by a common scalar so that they consist of $r$-th roots of unity.

For $r=2$ the rank is odd and the trace an odd integer. Norm one determines the counts up to interchange of two counts differing by one. Their determinants are opposite. For $r=3$ the norm for counts $a,b,c$ is
\[
|a+b\omega+c\omega^2|^2=
                  \tfrac12((a-b)^2+(b-c)^2+(c-a)^2).
\]
This integer equals $(a+b+c)^2-3(ab+bc+ca)$, so it is one modulo three because the dimension is prime to three. At equality two counts are equal and the remaining one differs by one. The dimension determines whether there is an excess or a deficit. The determinant identifies the exceptional root. Thus equality characterizes the true spectrum in both cases.

The logarithm of the incomplete Rankin endomorphism product divided by the corresponding Artin endomorphism product has nonnegative coefficients, with cost at least one at every incorrect first list. In the cubic case the preceding congruence forces a cost of at least three. The check applies to every power outside $J_0$, and inside it there is genuine equality. Both endomorphism poles at one are simple. The argument of \S~7.3 gives (7.3) for this block. Its change over the field of $Y$ is exact.

For (7.5) we need an exact intermediate result. If the action of a cyclic two-complement generator $t$ has square one on the central quotient and the moving subgroup has size at most nine, the determinant-normalized candidate is a strong match. Indeed apply the fixed-space construction of \S~7.5. The remaining nontrivial moving group with a perfect alternating pairing must be a plane over $\mathbb F_3$, since its order is an odd square at most nine. The involution acts there by inversion. A line in the plane is invariant and its inverse image acts by commuting matrices. The three weights are permuted transitively by translations. The stabilizer of one has index three and the weight space has dimension one. Use the cubic induction of \S~2.7, which allows a nonnormal stabilizer, followed by the abelian quotient induction in \S~7.5. The prescribed determinant and genuine change to the field of $O$ identify the result with the normalized candidate. The case of no moving subgroup uses just a line in the last block.

Apply this exact result to the subgroup with complement generated by $y^2$ in the moving block of (7.5). Descend with determinant through the quadratic step. For generator elements the fourth power is scalar, since $1+y+y^2+y^3$ vanishes on the moving group and $y^4$ acts by scalars as above. The squared lists coincide by the exact intermediate result. After removing a scalar the lists consist of $1,-1,i,-i$. Their real and imaginary trace parts are integers of opposite parity, with the parities fixed by the squared list. Norm one is attained by the prescribed trace by the endomorphism basis. It determines the axis by parity, and changing the sign exchanges two multiplicities differing by one, changing the determinant. The same nonnegative comparison proves (7.3). The exact intermediate result is essential because inert primes have quadratic residue degree in that step.

Induce the chosen candidate from $J$ by cyclic steps through the abelian quotient. Its change to the field of $O$ is the true representation $\sigma$. Indeed $OJ=G$ gives a single Mackey term and the change to the field of $Y$ is genuine. Local induction there gives $\operatorname{Ind}_Y^O(\tau_I|_Y)=\sigma$. The induced sum is cuspidal since its change is, and its determinant is the prescribed one by the transfer formula with the permutation sign. Thus it is the same candidate for \textbf{every} choice of $I$. At the chosen prime all places of the field of $J$ have relative degree one, since Frobenius belongs to the normal subgroup $J$. Taking the finite union of just the degree-one parts of the exceptional sets proves the polynomial comparison for the invariant type.

Finally return to the original induction from a subgroup containing $O$. A coset cycle of length $f>1$ has $r\mid f$. The upper Frobenius is conjugate to the $f$-th power of the lower one. On the central quotient of the image of $O$ its action is trivial in the first case, or has square one with moving group of size at most nine under (7.5). In fact the translation part acts trivially on this abelian quotient and the assertion passes to the subquotient of the chosen type. Change to the subgroup generated by $O$ and this upper element, using a degree-one prolongation. The exact case applies there. Thus only cycles of length one project exceptions. This proves (7.3) for the complete lists. Cuspidality of the induced sum follows from the endomorphism pole count since the correcting logarithm is absolutely convergent at one. This proves the finite comparison, including for every subgroup with its own ground field.

\subsection{The common strip and the prime law}\label{subsec:7.7}

For a fixed extension take the finite union of the exceptional sets on the base and the maximum of their exponents. For a finite twist on any intermediate first induce it to the base. Compare its actual local product against any tempered cuspidal input with the Rankin products of the finitely many base candidates. On $\Re s>\beta$ the correcting Euler logarithm converges absolutely locally uniformly, since the error of a power trace is bounded by a constant depending on the ranks and the sum over $\mathcal B$ converges there. Its exponential is a holomorphic unit. Finite omissions and gamma factors on either side are units in positive real part by temperedness. With the positive symmetric powers of the modular Hilbert source and arbitrary lines from the base there are no poles by the angular argument of \S~7.4. This proves holomorphy on that common half-plane and nonvanishing on $\Re s\ge1$. The width depends on the fixed extension. It is independent of the symmetric degree and of the finite and Hecke twists. The same calculation applies to the ordinary symmetric quotient of \S~7.3. Applying \S~3.1 gives the single-angle law in every relative class, with the determinant refinement by finite lines.

The ranks here can be unbounded. For an odd prime $p$ take a symplectic space of dimension $2a$ over $\mathbb F_p$ and multiply pairs by
\[
(v,t)(w,u)=(v+w,t+u+\tfrac12\langle v,w\rangle).
\]
Let the involution negate the vector. Each nontrivial central character gives a unique irreducible of degree $p^a$ by induction from a maximal isotropic preimage and the dimension count. It extends across the involution, with trace of modulus one there. The involution normally generates the semidirect product and fixes the center in its derived group, so the line criterion fails. To realize the example start with an imaginary quadratic and form $\mathbb F_p^a$ with negative involution by the split construction of Lemma 8.3, taking independent primes for the coordinates. Add the module of pairs $(w,c)$ with $w$ a dual vector, on which a translation $r$ acts by $(w,c+w(r))$ and the involution by $(-w,c)$. The coordinate dual vectors generate it. Quotient independent regular modules as before. Subtracting $w(r)/2$ from the central coordinate gives the displayed multiplication. This supplies actual Galois examples.

For clarity, the finite comparison also gives an individual class criterion over an arbitrary real or CM quotient as in A. Let $N$ have a normal odd class-at-most-two subgroup $O$ with two-group quotient. It is characteristic. Write $g=yz$ for the commuting two-part and odd part. On $V=O/Z(O)$ suppose $y^2=1$, or use (7.5) for $y$, and suppose $z$ acts trivially on $(y-1)V$. In (3.6) one has $A_y=D\langle y\rangle$ with $D=[O,y]$, and $U_g=D\langle g\rangle$ with $U_g'=D$. Indeed $O\langle y\rangle$ is subnormal in $N\langle y\rangle$ by the two-group quotient, $D\langle y\rangle$ is normal in it and $[D,y]=D$ by coprime action. A character irreducible on $U_g$ and nonzero at $g$ has no nontrivial self twist, hence stays irreducible on $D$ by the restriction norm formula of \S~4. Commutation with $z$ on its $D$-matrices gives a scalar character since $[D,z]\subset Z(O)\cap D$. This character is invariant under $y$, hence trivial since $[D,y]=D$. So $z$ acts by scalars. In the faithful image the odd subgroup generated by $D$ and $z$ has class at most two and central quotient a subquotient of $(y-1)V$. Its quotient in the whole image is cyclic of two-power order. Condition (7.5) holds also for powers of $y$ on this quotient, since $y^{2j}-1$ factors through $y^2-1$. All two-elements are conjugate to such powers by Sylow conjugacy. Hence \S\S~7.5--7.6 apply. These are all the probes needed for the $U_g$-class of $g$. Use the disjoint real auxiliary of \S~3.6, the odd descent of the symmetric cusp and ordinary Rankin products against the finite candidates. The two density-zero errors do not affect the prime mean. Projection by (3.2) proves the single signed law on this class without a binary modularity premise for elliptic curves.

\subsection{An additional real or CM extension}\label{subsec:7.8}

We give a version in which no disjointness of the initial extensions is assumed. Over totally real $F$, let $R/F$ be Galois totally real or CM, $L/F$ solvable Galois satisfying B.1 and $K/F$ Galois with group a central extension of $A_5$ or the ordinary $S_5$ and with the involutions of \S~7.1. Any factor can be omitted. On every intermediate of $RLK/F$, with any relative finite twist and any line from $F$, use the positive symmetric degrees of the Hilbert source or of a non-CM elliptic curve over $F$. In the central alternating case, or without $K$, these products have the exact equation. In the ordinary symmetric case they have meromorphic continuation on an open half-plane past one and are units on the right exterior. Here the continuation is given by a quotient of finite products of standard or Rankin functions of finite order times a holomorphic unit given by an absolutely convergent logarithm on that half-plane. Signed projection may leave poles at interior zeros of denominators. In either case the single-angle prime law holds in each relative class.

Induce the finite twist to $F$. Enlarge $R$ to $R_1$ by the totally real auxiliary over its real part in \S~2.3, retaining $F$ as lower field. Inflate the twist and Brauer-induce the trivial character on $\operatorname{Gal}(R_1/F)$ from elementary subgroups $J$. On $D=R_1^J$ there are genuine symmetric powers by \S~2.3. For the Hilbert source one compares the restricted systems by semisimplified local compatibility at a coefficient prime away from each finite place \cite[Theorem~$1^{\mathrm{ss}}$]{Va}, recovering lengths by temperedness, and uses the prescribed infinity type. For an elliptic input this step requires no modularity on $F$. The group of $R_1L/D$ embeds into $J\times\operatorname{Gal}(L/F)$ and satisfies the line criterion by \S~4.2 and projection of the stable closures to the two coordinates.

Over $R_1$ the image on $K$ still contains its perfect derived subgroup. In the alternating case the ordinary projection of this normal image is all of $A_5$, since otherwise the ordinary field would be inside a real or CM Galois extension, contrary to its noncentral real conjugations. Commutators then give the whole derived subgroup of the central extension. In the symmetric case a normal image missing $A_5$ would be trivial, again impossible. Passing further to $R_1L$ preserves the perfect subgroup by solvability. Thus over $D$ the relative group in the full compositum has this perfect residual and solvable quotient satisfying B.1. Indeed the kernel over $R_1L$ can differ from the perfect subgroup by an abelian factor only. More explicitly the group modulo the perfect subgroup embeds in the product of the group on $R_1L$ with the abelianization of the image on $K$, so B.1 applies by the same projection argument.

For CM $D$ start the finite-type constructions on $D^+$. The alternating projection is still full on $D$ and the given real involutions persist on $D^+$. If the symmetric image has dropped to $A_5$ on $D$, then $D$ contains the totally real sign field, hence so does $D^+$. Otherwise both images are symmetric. Apply \S\S~7.1--7.4 over the real field and change quadratically if needed. Now transport the types along the cyclic paths of the multiplicity factors. For the exchanged pair of threes the initial realization is on the sign field and one returns by quadratic induction as in \S~7.2. In the approximate case their exceptions lie above the original exceptional set on that real field, which remains summable after pullback. Pair with the restricted symmetric cusp and project using the lines from the elementary induction. A finite list of these comparisons gives a common exponent for the fixed fields and choices of binary auxiliary. Finite projection here is an identity of products on the initial right half-plane, so it does not require pushing an arbitrary sparse set down through higher residue degrees. The exterior units and \S~3.1 give the asserted prime law. When the source is modular and $R$ absent we can take $R_1=F$. Then the positive induction of \S~7.4 gives entireness in the strong cases and holomorphy throughout the comparison half-plane in the symmetric case.

\section{A fixed cubic field and strong symmetric change}\label{sec:8}

\subsection{The intrinsic tower}\label{subsec:8.1}

Let $L/F$ be solvable Galois with group $G$, and $E=L^H$. Write $B_G(H)$ for the largest subgroup of $H$ subnormal in $G$, which exists by \S~4.1. Uniqueness gives normality in $H$. Then
\begin{equation}\tag{8.1}\label{eq:8.1}
M_F(E)=L^{B_G(H)} .
\end{equation}
Indeed the field on the right is a tower from $F$, by refining a subnormal series. Any tower from $F$ containing $E$ has solvable normal closure by taking composita of the conjugates of successive steps. In the common normal closure its fixing subgroup projects to a subnormal subgroup of $G$ contained in $H$, so the tower contains the right side. This proves minimality even among towers outside $L$. In particular (8.1) can be computed in the minimal normal closure.

We will use a chain of intermediate fields from $F$ to $E$ whose primitive steps have effective groups
\begin{equation}\tag{8.2}\label{eq:8.2}
V\rtimes J
\end{equation}
with $V$ elementary abelian, $J$ a quotient of $H$ acting faithfully and irreducibly, and target the fixed field of $J$. All normal series below may be refined through a prescribed normal subgroup.

Take a normal series
\[
1=G_0\triangleleft G_1\triangleleft\cdots
                  \triangleleft G_b=G=\operatorname{Gal}(L/F)
\]
with every term normal in $G$ and elementary abelian factors, for instance a chief series. Descend the index from $b$ to zero in $D_i=L^{HG_i}$. These are fields between $F$ and $E$. In $L^{G_{i-1}}/D_i$ put $A=G_i/G_{i-1}$ and let $S$ be the image of $H$. Its group is $AS$ and the target $D_{i-1}$ is the field of $S$.

The intersection $A\cap S$ is normalized by $S$ and centralized by $A$, hence normal in $AS$. Dividing by it makes the group a split semidirect product
\[
\bar A\rtimes B,\qquad
              \bar A=A/(A\cap S),\qquad B\simeq H/(H\cap G_i).
\]
The quotient still contains the target field in the sense that its kernel fixes $D_{i-1}$. Now use a composition series of the finite $B$-module $\bar A$. The preimages of $B$ times the successive submodules give a chain to the same target. On a step between submodules $W'\subset W$ the relative group before removing the core is $(W/W')\rtimes B$. The kernel of the action of $B$ on $W/W'$ is normal in that group and fixes the desired field. Removing it gives (8.2) with $V=W/W'$. Faithful action makes the point stabilizer core-free, so this is the effective closure. No semisimplicity of the action on the original module has been used.

The intersection of the kernels of all the maps $H\to J$ so obtained is exactly $B_G(H)$. In fact in the associated maximal chain $G=T_0>T_1>\cdots>T_s=H$ let $D_j$ be the core of $T_j$ in $T_{j-1}$. The intersection through $j$ is normal in the preceding intersection, which is contained in $T_{j-1}$. The last intersection therefore lies in $B_G(H)$. Conversely a subnormal subgroup contained in $H$ has subnormal image in the primitive group at every step, disjoint from $V$. Repeated commutation with this image gives a filtration of $V$ with trivial successive actions, so the image is a group of order a power of the characteristic. It is also subnormal in $J$, hence lies in its corresponding normal prime-core. This core fixes a nonzero vector and by irreducibility fixes all of $V$. Thus the image is trivial. Finally the image of $H$ is the full point stabilizer on each step in the indicated chain. This proves the assertion. In particular the intrinsic group embeds as a subdirect product of the effective complements.

The same construction works from $L^{NH}$ to $L^H$ for a solvable normal $N$ in a possibly nonsolvable ambient group. Use a series from $1$ to $N$ normal in $NH$, for instance obtained by refining characteristic abelian layers by their primary and power filtrations. The resulting actions are the simple sections of the layers after removal of the intersections with $H$. The construction of (8.2) does not require $H$ to be solvable. When the effective complements are solvable the steps themselves have solvable closures.

\subsection{An odd comparison with the original roots}\label{subsec:8.2}

\medskip\noindent \textbf{Proposition 8.1.} Suppose the genuine cuspidal powers of a non-CM elliptic curve over the initial totally real field are available on a field $D$ above it, with their prescribed local parameters. The signature of $D$ is arbitrary. Take a solvable Galois extension $W/D$ with group $\Gamma$ and $U\triangleleft\Gamma$ of odd index. Suppose all the powers have genuine changes to every intermediate containing $W^U$. For an unramified good prime $v$ of $D$ write $d_v$ for the Frobenius order in $\Gamma/U$. Assume, off fixed omissions, at all primes of absolute degree one with nonzero trace that the splitting field over $\mathbb Q$ of the elliptic polynomial omits the primitive $r$-th roots of unity for each prime $r\mid d_v$. Then every power has strong cuspidal change on every intermediate of $W/D$.

\begin{proof}
For $Y=W^H$ let $M=YW^U$. The group of $M/Y$ is $H/(H\cap U)$, a subgroup of the odd group $\Gamma/U$. The assumed changes above $W^U$ supply the powers on $M$ for every $H$ simultaneously. By Lemma 2.4 there are self-dual candidates $S_{j,Y}$ with true change to $M$ in each positive degree. Their arithmetic polynomials are rational and their infinity parameters correct. They are tempered by the upper change. No preliminary binary change to $Y$ is needed.

At a good absolute degree-one prime $w$ of $Y$ over $v$ the original arithmetic roots $\alpha,\beta$ have product the rational prime $p$ below $v$ and sum $a_v\in\mathbb Z$. The local degree to $M$ is exactly $d_v$ by restriction of Frobenius. If $a_v\ne0$, the ratio $u=\alpha/\beta$ is nontorsion off finitely many primes. Otherwise $u$ belongs to the finite list of roots of unity of degree at most two and $a_v^2=p(2+u+u^{-1})$ has odd valuation at $p$ away from that finite list of nonzero factors. The prescribed monomials of any degree remain distinct after raising to $d_v$. Each powered entry has a unique preimage in the candidate list and in the true list. Both preimages belong to the field of the powered entry by rationality of the two lists. Their ratio is a $d_v$-th root of unity in the original splitting field, hence trivial.

If $a_v=0$ the original pair is $\alpha,-\alpha$ with $\alpha^2=-p$. The binary candidate entries are these up to roots of unity of odd order dividing $|\Gamma/U|$, since the two powers are distinct. For $p\nmid 2|\Gamma/U|$ the cyclotomic field $\mathbb Q(\zeta_{|\Gamma/U|})$ is unramified at $p$. At any place above $p$ the polynomial $X^2+p$ is Eisenstein. Thus the quadratic involution over this field negates both candidate entries and hence the candidate trace. Rationality forces that trace to be zero. The determinant is one in unitary normalization by Lemma 2.4. This gives the prescribed binary list. Proposition 2.6 applied simultaneously on all intermediate fields gives all good binary lists. Proposition 2.7 gives every remaining local binary parameter.

For general $j$ use the actual binary as the second argument of Proposition 2.6. The product traces agree at absolute degree one even at zero trace. Thus the good tensor spectra agree. To cancel the binary, write its unitary roots as $x,y$ and compare at a positive power $k$. If $x^k+y^k\ne0$ we can divide the traces. Otherwise $y^k=-x^k$ and the prescribed $k$-th powered monomials lie in $\{x^{kj},-x^{kj}\}$. The auxiliary trace is nonzero at all powers $2ka$, $a\ge1$. Hence the squared lists at power $k$ agree by Newton's identities. Every candidate $k$-th power lies in the same pair. Equality at the odd multiple of $k$ given by the local degree to $M$ determines the multiplicities of both signs. This proves all good powers. At this point the weak comparisons hold for every intermediate of $W/D$, with infinity already fixed by Lemma 2.4. Proposition 2.7 applies to the original symmetric power of the binary parameter on $D$, giving the omitted local parameters simultaneously. Cuspidality follows also by the genuine change to $W$.
\end{proof}

Among roots of unity of odd prime order, a quadratic field can contain only those of order three. This gives two useful versions. If $[M_F(E):E]$ is prime to six and the source powers exist over $F$, apply Proposition 8.1 on each step (8.2) with normal group $V$. All upper intermediates over the field fixed by $V$ are reached by towers, first through the solvable complement quotient, then within $V$. Thus the input to every subsequent step is genuine.

More generally suppose $K/F$ cyclic cubic in $L$ has the property that at almost all good absolute degree-one primes moving $K$ with nonzero trace the elliptic root field omits $\mathbb Q(\sqrt{-3})$. Arrange the series of \S~8.1 through $\operatorname{Gal}(L/K)$. The initial segment to $E\cap K$ is cyclic or trivial. On every later edge the translations come from the kernel on $K$. If the complement has odd order and the image of $H\cap\operatorname{Gal}(L/K)$ on it has order prime to three, an element moving the complement with order divisible by three must move $K$. Indeed on that edge every element has a lift in $HG_i$, with $G_i$ inside the kernel on $K$, and the action factors through the image of $H$. The condition holds in particular when
\begin{equation}\tag{8.3}\label{eq:8.3}
[M_F(E):E]\text{ is odd},\qquad
                     3\nmid[M_F(E):M_F(E)\cap EK].
\end{equation}
Indeed the image in the intrinsic group of $H\cap\operatorname{Gal}(L/K)$ has precisely that order. At a degree-one place of a later base the polynomial and the action on $K$ are read at the original degree-one prime. Proposition 8.1 proves strong change step by step. The same argument starts over a finite extension $X$ of $F$ whenever the source powers there are given, using $XK$ in place of $K$.

\subsection{One cubic for infinitely many curves}\label{subsec:8.3}

\medskip\noindent \textbf{Proposition 8.2.} For infinitely many real quadratic fields $F$ there are a fixed totally real cyclic cubic $K/F$ with group $S_3$ over $\mathbb Q$, and infinitely many geometric $j$-invariants of non-CM curves over $F$ satisfying the moving-prime test of \S~8.2 for that same $K$.

\begin{proof}
We use a cyclic subgroup of order $27$ over $F$. If $u,v$ are its line character and the quotient character on $27$-torsion, the cubic will be cut out by
\begin{equation}\tag{8.4}\label{eq:8.4}
(u/v)\bmod 9\quad\text{modulo signs}.
\end{equation}
Use the modular curve $X=X_0(27)$ with rational Fricke involution $W$, taking a cyclic isogeny to its dual \cite{DS}. The degree over the $j$-line is 36 by counting primitive pairs up to units. There are no elliptic stabilizers by the nonsquare $-1$ modulo three and the nonsquare $-3$ modulo nine. There are six translation orbits on the projective line. One is the affine chart $(1,t)$ and on the other representatives $(u,1)$ with $3\mid u$ the map $u\mapsto u/(1+u)$ has three fixed points and two orbits of length three. Hence $2g-2=-72+18+24+36-6=0$. The involution exchanges the rational cusps zero and infinity and fixes the point represented by $i/\sqrt{27}$. Its quotient therefore has genus zero and a rational point. The resulting double cover of the rational line has four simple branch values.

Near the common cusp image require two real lifts and two lifts over $\mathbb Q_5$, using local inversion at both cusps. On the latter branch near infinity require also $v_5(j)<0$ by the pole. To ensure that the global fibre is quadratic, write the cover as adjoining $\sqrt{D(T)}$ with $D$ a squarefree rational polynomial, up to a constant. At a fresh odd prime split completely in its splitting field, outside five and the bad primes, impose valuation one of $D$ by lifting a simple root modulo the square of the prime. Weak approximation meets all these conditions and avoids the branch values, cusps and exceptional invariants $0,1728$. Each new prime may be taken unramified in all previous fields. This gives infinitely many distinct real quadratic fields $F$.

Use the rational cusp at infinity as origin on $X$. Only finitely many points of degree at most two on this elliptic curve are torsion. For example, bound the prime-to-residue-characteristic torsion by reduction at each of two good rational primes, using residue degrees at most two, and combine the bounds \cite{Sil}. We can therefore take the chosen point $P$ above the indicated parameter to be nontorsion.

An elliptic curve over $F$ with this invariant carries the specified subgroup over $F$. Indeed the moduli point fixes its isomorphism class as a pair, and the only geometric automorphisms of the curve are the two signs, which preserve the subgroup. At the chosen place over five the curve is potentially multiplicative, hence non-CM, and is modular by \cite{FLHS}. The Tate curve description gives eigenvalue ratio five or its inverse on a Frobenius lift, as the quadratic twist cancels (passing to inverse Frobenius on covariant torsion merely replaces this ratio by its inverse, preserving its order modulo $9$ and $27$). Distinct residues modulo three identify the two diagonal characters in some order even modulo 27. The class of five up to sign has order three modulo nine, hence nine modulo 27. Let $K_9/F$ be cut out by the ratio modulo 27 up to sign. The conjugate isogeny is the dual up to a common twist. Its line character is the original quotient character since the image of the full 27-torsion is the dual kernel. Its quotient character is the original line character by determinants, up to the same twist. Conjugation consequently inverts the ratio. A lift of the involution squares to an inversion-fixed rotation, necessarily one. Thus $K_9$ has dihedral group of order eighteen over $\mathbb Q$. Its cubic subfield over $F$ is the desired $K$, with group $S_3$ over $\mathbb Q$. Both layers are totally real over $F$ by odd degree.

\textbf{An \'etale cover.} Over a noncuspidal point away from the exceptional $j$-values remember a generator, \textbf{up to sign}, of the order-nine subgroup in the given order-27 line. This defines the modular cover $Y$ of $X$ with group
\[
\Delta=(\mathbb Z/9)^\times/\{1,-1\}\simeq C_3 .
\]
In the classical congruence description the subgroup of $\Gamma_0(27)$ is the kernel of the upper left entry modulo nine up to sign, or its inverse if using the dual basis convention. For surjectivity, given a unit $a$ modulo 27, complete the first column $(a,27)$ to determinant one. The cover is geometrically connected, given analytically by this subgroup on the upper half-plane, and is defined over the rationals by the generator moduli problem. Its deck transformations are the multiplications of the chosen generator by units, also defined over the rationals. We use the usual compact modular curves in characteristic zero as in Diamond--Shurman.

There are no elliptic stabilizers modulo the central signs. At a cusp represented by a primitive column $(a,c)$ the width is $w=27/\gcd(c^2,27)$. Conjugating the translation by $w$ gives upper left entry $1-acw$. Now $9\mid cw$ in all cases. If $3\nmid c$ then $w=27$, if $3\parallel c$ then $w=3$, and otherwise $9\mid c$. The cusp stabilizer therefore acts trivially on the deck labels. There is no ramification at any cusp. This proves that $Y\to X$ is a finite \'etale torsor under the constant cyclic group of order three on the entire elliptic curve.

\textbf{Constancy on cosets.}

For $B\in X(F)$ let $d(B)$ be the Galois character on the fibre, with the deck group written additively. Then $d(B)-d(0)$ is a homomorphism in $B$ and thus vanishes on $3X(F)$. Here no $F$-point of $Y$ is required. Over an algebraic closure choose an origin $O$ on $Y$ above zero. By Riemann--Hurwitz $Y$ has genus one and the morphism is then an isogeny. The deck group acts by translations by the kernel. For $\gamma$ in the absolute group, the map $z\mapsto\gamma z-\gamma O$ preserves addition with respect to $O$ by the pointed elliptic-curve law. For lifts of two $F$-points, adding them and comparing their Galois translates therefore adds their two displacements and subtracts the displacement at $O$. This gives the formula. The rational deck translations identify the displacements with the same group $\Delta$ even if there is no rational origin upstairs.

On the moduli locus $d(B)$ is the line character $u$ modulo nine up to sign, in a fixed convention. The determinant is the cyclotomic character independent of $B$. Hence (8.4), given by the square of the line character divided by the determinant, is constant on $P+3X(F)$. In particular it is fixed at the distinct points $(1+3j)P$. To enforce the same negative valuation of $j$ at five one can pass to a subsequence approaching $P$ there. The group of local points of an elliptic curve is compact and infinitely many positive multiples of $3P$ approach zero, by taking differences or using the formal group. The rational function $j$ has finite fibres. Avoid the finitely many exceptional points. Any model over $F$ of the resulting invariant carries the indicated line since geometric automorphisms are just signs, and the characters modulo sign are unaffected by that choice.

Finally omit the primes above three. At a remaining good prime moving $K$ the two diagonal characters evaluated on Frobenius differ by an element of valuation at most one modulo $27$. The discriminant is their squared difference modulo 27, hence has valuation zero or two at three. It cannot have square class $-3$. This establishes the promised uniform exclusion with the same fixed field $K$.
\end{proof}

For a fixed non-CM curve over $F$, any geometrically isogenous curve over $F$ is $F$-isogenous up to quadratic twist. Indeed the rank-one homomorphism lattice has a sign action. The geometric invariants so obtained belong to the finite $F$-isogeny class by \cite{Fa}. Removing finitely many geometric isogeny classes therefore still leaves infinitely many choices for an independent pair.

\subsection{Split realizations and real conjugation}\label{subsec:8.4}

\medskip\noindent \textbf{Lemma 8.3.} Over a given Galois extension $Y/F$ of group $B$, every finite module $V$ generated by $v_1,\ldots,v_a$ over $(\mathbb Z/p^e)[B]$ with $p$ odd or $p^e=2$ can be realized as the kernel of a split Galois extension with full group $V\rtimes B$. For $V\ne0$ there are infinitely many realizations. At a binary step over totally real $Y/F$ one can prescribe at each real place of $F$ a coordinate flip mapping to a chosen generator, or zero, up to conjugacy.

\begin{proof}
Take one new prime of $F$ per generator, split completely in $Y$ and the $p^e$-th cyclotomic extension by Chebotarev \cite{Neu}, away from $p$ and all prior ramification. Over $Y$ prescribe a cyclic $p^e$-extension for each prime, with full order on tame units at one chosen place and trivial local characters at all the other places over the chosen primes. Use Grunwald--Wang \cite{AT}, \cite{NSW}. In the binary case also prescribe the real signs on the labelled embeddings, independently over each real place of $F$. The conjugates of all the characters are independent over $\mathbb Z/p^e$ by the inertia at their separate primes. The common closure has kernel a product of regular modules. To see that the extension splits, label the $p^e$ prolongations of each embedding by the cyclic group in each of the chosen extensions. The action is by translations on the labelled fibres and the regular action on the blocks, hence embeds into the corresponding semidirect product. It is faithful since these fields generate the closure, and equality of orders proves surjectivity. Map the free regular summands onto $V$ by the chosen generators and quotient by the kernel. A real coordinate flip has the stated image. Inertia at a new prime for any nonzero generator survives. This also gives disjointness from a fixed extension disjoint from $Y$ if the selected primes are unramified in it, since killing all their conjugate inertia kills the entire new kernel.
\end{proof}

At a binary step above a field where a real conjugation already has nonidentity image $c$, an involutive lift in the regular module is conjugate to the section lift. Indeed $c$ pairs the positions freely, so the space of fixed vectors is the image of $c-1$. Apply this before quotienting. At odd steps the analogous assertion follows by conjugacy of Sylow subgroups in the preimage of $\langle c\rangle$.

\subsection{A normal two-group and the odd quotient}\label{subsec:8.5}

Keep $F,K$ and the family of Proposition 8.2. Let $X$ be a finite extension of $F$, totally real or CM, on which the curve has its genuine powers. Let $L/X$ be solvable Galois containing $K$, with group $G$, and suppose $P\triangleleft G$ is a two-group with $L^P$ totally real or CM. Suppose $B\triangleleft G$ satisfies
\begin{equation}\tag{8.5}\label{eq:8.5}
\begin{aligned}
  P\le B\le\operatorname{Gal}(L/XK),&\qquad
  \bigl[\operatorname{Gal}(L/XK):B\bigr]\text{ prime to six},\\
  \operatorname{im}\bigl(B\to\operatorname{Aut}(P/\Phi(P))\bigr)&\text{ a two-group.}
\end{aligned}
\end{equation}
Here $\Phi(P)$ denotes the Frattini subgroup; under~(8.5), every positive symmetric power admits strong cuspidal base change on every intermediate field of $L/X$.

Indeed, $L^P/X$ is solvable Galois and all of its intermediate fields are totally real or CM, where the descent of \S~2.3 applies equally to CM bases: starting from the given symmetric powers on $X$, base-changing cyclically to $L^P$, and descending to each intermediate field using the restricted elliptic system to correct cyclic ambiguities recovers all local parameters via \S~2.3. For any $H \le B$, start over $L^{PH}$; since $C_H(P) \triangleleft PH$ and the kernel of the action of $\operatorname{Aut}(P)$ on $P/\Phi(P)$ is a $2$-group (it acts freely on lifts of an ordered basis of $P/\Phi(P)$, all of which generate $P$ and number a power of $2$), the quotient $PH/C_H(P)$ is a $2$-group. Because $C_H(P) \le H$, the subgroup $H/C_H(P)$ is subnormal in this $2$-group, and refining its subnormal series yields cyclic steps from $L^{PH}$ to $L^H$, supplying every intermediate field above $L^B$.

Finally, $G/B$ has odd order, and any Frobenius element of order divisible by $3$ in $G/B$ moves $K$ by~(8.5). Proposition 8.2 verifies the root condition at $3$, while the condition at primes $p \ge 5$ is automatic for rational quadratic root data. Applying Proposition 8.1 over $X$ with normal subgroup $B$ finishes the proof with no reduction or signature hypothesis on the target (taking $X = F$ via~\cite[Theorem 1]{FLHS} and \S~2.3, discarding only the finite $j$-list of~\cite[Theorem 5]{FLHS} for fixed totally real $X$, or passing quadratically from $X^+$ for fixed CM $X$).

\subsection{Active two- and three-parts on the same module}\label{subsec:8.6}

\textbf{Construction for D.1.} Fix an arbitrary finite $2$-group $P$ and an arbitrary finite solvable group $J$ of order prime to $6$. First embed $P$ into a finite $2$-group $W$ that admits a totally real Galois realization over $F$: left multiplication embeds $P$ into the symmetric group on its elements and hence into a Sylow $2$-subgroup on $2^a$ letters, which is built recursively by adjoining a binary permutation module on $2^{a-1}$ pairs (a transitive module generated by a single basis vector). Applying the split-prime regular construction of Lemma 8.3 with all real places split and quotienting onto each permutation module realizes $W$ over $F$ (taking $|W| = 2$ when $P = 1$).

Set $U = \mathbb F_5[W]$ with the left-regular $W$-action and realize $U \rtimes W$ over the fixed $W$-field by the same split construction (all odd-order layers over totally real fields remain totally real). Adjoin a disjoint totally real cyclic degree-$5$ extension with group $D$ via a fresh split prime and Grunwald--Wang at exponent $5$, letting $R$ be the resulting totally real extension with Galois group
\[
B=(U\rtimes W)\times D,
\]
which is disjoint from the fixed cubic $K$ by coprime orders. Choose a totally real $J$-extension $T/F$ disjoint from $RK$. For existence, apply Shafarevich's solvable inverse Galois theorem~\cite[IX \S~6]{NSW} to a high direct power of $J$: its coordinate fields are totally real by odd order and linearly disjoint over $F$, so at most $\log_2[RK:F]$ of them meet $RK$ nontrivially. For unbounded height alone, iterated split-prime regular modules alternating primes $7$ and $11$ also suffice.

Put $Y = RKT$ and define
\[
Q=W\times D\times C_3\times J,\qquad
           V=\mathbb F_2[Q],\qquad
           G=V\rtimes(B\times C_3\times J),
\]
with action factored through $Q$. Realize $G$ above $Y$ by the regular binary construction followed by this quotient: pick an element of $Y$ having valuation $1$ at one prime above a fresh split prime of $F$, valuation $0$ at its conjugates, and negative sign at one real embedding over each real place of $F$ (positive elsewhere). Independence of conjugate square classes yields a section, mapping the regular basis onto the $Q$-basis turns every complex conjugation into a coordinate vector while preserving the new ramification, and varying the split prime produces infinitely many closures $L$.

\textbf{The entire interval.}

Apply \S~8.5 with its base $X$ temporarily equal to $F$ and its normal two-group equal to $V$. The fixed field of $V$ is $Y$, totally real. Take the subgroup
\[
B_0= V\rtimes(U\rtimes W).
\]
This subgroup is normal, contains $V$, acts through $W$ and fixes $K$. The index over $K$ is $5|J|$, prime to six. Section 8.5 applies to the entire interval with no exceptional $j$-invariant. If $P$ is nontrivial, a normal nilpotent subgroup of odd index would have image in $U\rtimes W$ containing $W$ and its commutators with $U$, including the nonzero moving space of any nonidentity $w$ in $W$. That space is moved by $w$ by coprimality. This contradicts commutation of different Sylow groups in a nilpotent group.

\textbf{The target.}

Inside $Q$ take $D_0=P\times1\times C_3\times J$, using $P$ inside $W$. Identify it also with its indicated section in $B\times C_3\times J$. Let $V_0$ be the span of the basis indexed by $D_0$, and set
\[
H=V_0\rtimes D_0,\qquad E=L^H .
\]
The orbit of any complex conjugation is the entire coordinate basis. Some conjugates lie in $H$ and others outside it. Thus $E$ is mixed, with this behavior over each real embedding of $F$. The normal closure of these involutions is $V$, so the maximal totally real subfield of $E$ equals $X=R^P$, independent of $J$. The core of $H$ meets $V$ trivially since a translate of the support of $V_0$ is disjoint from it. A normal subgroup meeting $V$ trivially centralizes $V$, and the action of $D_0$ is faithful. Hence the core is trivial and $L$ is the minimal closure.

The largest subgroup of $H$ subnormal in $G$ is exactly $V_0$. Indeed projection to $U\rtimes W$ of any such subgroup lands in $P$. Repeated commutation of $U$ with any member of the projection must eventually vanish, since $U$ meets $P$ trivially. The action is semisimple for each such element and faithful, forcing the projection trivial. The remaining projection lies in $C_3\times J$. Any nonidentity element of that odd group acts on $V$ by permutations with a nontrivial cycle outside $D_0$, for instance on the translate by a nonidentity element of $D$. Its successive commutators with that subspace cannot eventually enter $V_0$ by coprimality. This contradicts subnormality. Conversely $V_0$ is normal in $V$. The Galois correspondence for (8.1) now gives $\operatorname{Gal}(M_F(E)/E)=P\times C_3\times J$. It also follows by taking images of subnormal subgroups in a larger closure to rule out a smaller tower from outside $L$.

Over $X$ the group of $L$ is $V\rtimes D_0$. Its quotient by $V_0$ acts with point subgroup $D_0$ and faithful action on $V/V_0$ since this quotient contains another full regular orbit. Thus the relative normal closure has group $(V/V_0)\rtimes D_0$ by the same core argument. Both $P$ and the cubic act faithfully on this moving module. The assertion about the intrinsic group uses the original base $F$. Over $X$ itself the smallest tower may be smaller since $V\rtimes P$ is a normal two-group there.

\subsection{Adding a nonsolvable real or CM factor}\label{subsec:8.7}

Let $R/F$ now be any fixed totally real or CM Galois extension. Take any $L/F$ satisfying (8.5) with $X=F$. We claim that after the indicated finite deletions every field of $RL/F$ has the true powers, including the fields cut out by diagonal subgroups.

Write $S=\mathrm{Gal}(L/F)$, let $P$ denote the normal two-group in (8.5), and $B$ its specified larger subgroup. Set $Z=RL$, $G=\mathrm{Gal}(Z/F)$ with restrictions $r:G\to\mathrm{Gal}(R/F)$ and $s:G\to S$. For $E=Z^H$ set
\[
X=E\cap R,\qquad N=\ker r,\qquad C=H\cap\ker s .
\]
Then $\mathrm{Gal}(Z/X)=NH$. The subgroup $C$ is normal in $H$, and centralizes $N$ since each embeds in a different factor of the product. It is therefore normal in $NH$. The field $Z^C$ contains $E$ and $K$. Its group $G_0=NH/C$ over $X$ is solvable. The subgroup $N$ embeds in $S$ and $H/C$ embeds in $S$, and the quotient by the image of $N$ is a quotient of $H/C$. This does not require $H$ or $r(H)$ solvable. The larger $Z/X$ itself can be nonsolvable.

The map $s$ descends to a map $s_0:G_0\to S$. Use the normal two-group
\[
P_0=(N\cap s^{-1}(P))C/C ,
\]
which embeds by $s$ in $P$. Its fixed field in $Z^C$ lies in $RL^P$, hence is totally real or CM. Indeed the compositum of finitely many totally real and CM fields lies in a CM Galois field over the rationals, by taking their normal closures and, if necessary, adding an imaginary quadratic. Every subfield is totally real or CM. The same statement applies to $X$.

Take $B_0=s_0^{-1}(B)$. Its action on $P_0$ has two-power image, since $B$ acts on $P$ through a two-group by the Frattini argument, and the embedding of $P_0$ is compatible with conjugation. It contains $P_0$ and fixes $K$, and
\[
[\mathrm{Gal}(Z^C/XK):B_0]\ \mid\
                    [\mathrm{Gal}(L/K):B].
\]
This follows by applying the restriction map, including its whole kernel in $B_0$. Thus all group conditions of (8.5) hold on the solvable overfield just constructed.

\textbf{The initial field.}

Remove the union of the finite exceptional $j$-lists of Freitas--Le Hung--Siksek over the totally real subfields of $R$ containing $F$, including $F$. For a CM intersection $X$ first use $X^+$ and then the quadratic change. This already supplies the genuine binary and all symmetric cusps over $X$ with full local parameters. For completeness the totally real modularity statement at good places identifies the binary Galois system by Chebotarev and Faltings, including irreducibility after all finite changes. At finite places recover the local parameter by \cite[Theorem~$1^{\mathrm{ss}}$]{Va} and the support comparison of \S~2.3. At infinity use weight two. Then use Newton--Thorne over the totally real field and cyclic change. In the CM case one uses no general symmetric power theorem over $X$ itself.

We may now apply \S~8.5 over $X$, since the fixed field of $P_0$ is itself totally real or CM. The binary data on $X$ are actual restrictions with the same rational coefficients, weight one and original determinant. The argument needs only the given symmetric cusps on $X$ and the upper changes, the binary system and the exclusions at absolute degree one. The generic nonsplitting estimate is pulled from $F$. The cubic exclusion holds on every moving prime over $X$ by the displayed divisibility and Proposition 8.2. In the prime-to-six version the root-field test is automatic. Thus all powers change to $E$, proving the theorem.

In this argument the exception set uses only subfields of the fixed $R$. When $R/F$ is solvable \S~2.3 removes it altogether. The same proof without the cubic works for an arbitrary totally real $F$ and non-CM elliptic curves outside the finite set for $R$ and its real subfields, including $F$, provided $[G:B]$ in (8.5) is prime to six.

\textbf{An active nonsolvable permutation group.} Fix a totally real Galois extension $R/F$ of group $S_n$, $n\ge5$. Let $P$ be any two-subgroup of $S_n$. There is a fixed finite excluded $j$-list, independent of $P$ and of the next choices. For every solvable group $J$ of order prime to six there are infinitely many Galois extensions $L/F$ with
\[
G=V\rtimes(S_n\times C_3\times J),\qquad
                    V=\mathbb F_2[S_n\times C_3\times J]
\]
with regular action, having a mixed point field $E$ with minimal normal closure $L$ and maximal totally real subfield $X=R^P$, such that every curve of the family outside the list has \textbf{actual strong cuspidal change in every positive symmetric degree to every field between $X$ and $L$}. This includes all the corresponding intervals for all $P$ at once. There is no restriction on the height of $J$. The entire symmetric group, including its alternating subgroup, acts faithfully on the mixed layer. In this construction we assert strong change for the indicated intervals.

Take $T$ totally real Galois with group $J$ disjoint from $RK$ as in \S~8.6. The fields $R$ and $K$ are disjoint since $S_n$ has no cubic quotient. Use the full split regular binary construction of \S~8.6 above $RKT$, with a sign change above each real place of $F$. Set
\[
B=P\times C_3\times J,\quad W=\mathbb F_2[B]\subset V,
                       \quad H=W\rtimes B .
\]
Here $W$ has the basis indexed by $B$, a proper subset of the full basis. The point field $E=L^H$ is mixed. The intersection of the translates of $W$ is zero, and the centralizer of $V$ in $G$ is $V$. Hence $H$ has trivial core. The normal closure of complex conjugation is $V$, giving the stated maximal real field. Over $X$ the normal closure of $E$ has group $(V/W)\rtimes B$, with faithful action by the other regular orbits. The action on the coordinate basis by left multiplication is the same one at each height.

The group over $X$ is $V\rtimes B$. Apply \S~8.5 there with two-kernel $V$ and larger subgroup $V\rtimes P$, normal since $P$ is a direct factor in $B$. Its fixed field contains $K$ and the remaining index after adjoining $K$ is $|J|$. The exclusions for modularity are finite even after taking the union over all $P$, because $R$ is fixed. This proves the assertion simultaneously. Any $n\ge5$ occurs. Choose a monic polynomial with $n$ distinct real roots at every embedding and separable cycle types $(n)$, $(n-1,1)$ and $(2,1,\ldots,1)$ at three large finite primes by weak approximation. Its group is transitive, the second cycle makes a point stabilizer transitive on the other letters, and conjugates of the transposition give all transpositions.

\subsection{Entire pair products and large heights}\label{subsec:8.8}

Suppose that on every intermediate field between $Y$ and $Z$, where $Z/Y$ is Galois, the true symmetric powers exist for the curve (or for both independent curves). Let $T/Y$ be any cyclic tower and set $\Gamma = \operatorname{Gal}(TZ/T)$. By restriction, every subgroup of $\Gamma$ corresponds to a field $TU$ with $Y \subseteq U \subseteq Z$, and cyclic base change carries the symmetric cusps from $U$ genuinely to $TU$ with cuspidality preserved by \S~2.3. Decomposing any finite twist of $\Gamma$ by integral Brauer induction (or into a positive sum of monomial line inductions when asserting entireness) and pulling back the native character of $T$ yields, via projection in \S~2.1, the prescribed local parameters, completed functional equations, and epsilon factors. Every resulting factor is a standard or Rankin--Selberg product of genuine cusps, and in equal positive ranks no translated dual pole can occur by the joint derived-image argument of \S~2.3; this establishes the product assertions, including entireness and vertical-strip bounds for positive decompositions, as well as the corresponding joint prime laws via \S~2.4.

To establish the all-twist assertion, we show that whenever a finite group possesses an abelian normal subgroup $A$ whose quotient is a direct product of a $2$-group, a $3$-group, and a solvable group $J$ supported on $\{5, 11\}$, every subgroup is monomial. Begin with a primitive irreducible representation of a cyclic central extension of a subgroup of $J$, and let $R$ be its projective image (a section of $J$ by Schur's lemma). If the degree exceeds $1$, then $R$ is nontrivial; pick a minimal normal subgroup $A_0 \triangleleft R$, necessarily elementary abelian of some characteristic $p$.

The scalar commutator defines an $R$-invariant alternating pairing on $A_0$ that must be nondegenerate: its radical is $R$-invariant, and if the pairing vanished identically then all lifts would commute, decomposing the space into weight spaces permuted by $R$, which by primitivity would collapse to a single scalar weight contradicting faithfulness of $R$. Minimality therefore forces zero radical, so $A_0$ is a self-dual irreducible $R$-module of even positive dimension, with $p$ odd and noncyclic Sylow $p$-subgroup in $J$, and the $R$-action on $A_0$ is nontrivial (else $\dim A_0 > 1$ would admit an invariant line).

Let $B$ be a minimal nontrivial normal subgroup of the image of $R$ in $\operatorname{Aut}(A_0)$, elementary abelian of prime characteristic $l \neq p$ (since a normal $p$-group has a nonzero fixed subspace in characteristic $p$ and hence acts trivially by irreducibility). Over $\overline{\mathbb F}_p$, decompose $A_0$ into nontrivial $B$-weights; these form a single orbit under the commuting actions of $R$ and the $p$-power Frobenius (as any orbit sum descends to $\mathbb F_p$ and is $R$-invariant), where Frobenius acts with order dividing $\operatorname{ord}_l(p)$. Because $\operatorname{ord}_{11}(5) = 5$ and $\operatorname{ord}_5(11) = 1$, this orbit has odd cardinality; yet self-duality of $A_0$ pairs weights by inversion with no fixed weight (as $l$ is odd), a contradiction.

Hence every primitive irreducible has degree $1$, and any imprimitive irreducible induces from the stabilizer of an irreducible block (which contains the central scalar kernel), yielding by induction a positive monomial induction with no denominators or virtual signs. For the full group with abelian normal subgroup $A$, pick a weight of $H \cap A$ in any irreducible of a subgroup $H$; its weight space is irreducible for the stabilizer $I$ and induces to the original representation, while its projective action factors through $I/(H \cap A)$, a direct product of subgroups of the three coprime factors. Lifting via determinant-$1$ representatives produces a cyclic central extension in which the preimages of distinct factors commute elementwise (as their commutators are central and killed by coprime orders downstairs), so the extension is a quotient of the direct product of those three preimages.

Pulling back splits the irreducible into a tensor product of three irreducibles: the first two factors are central extensions of nilpotent groups (hence nilpotent) and the third is monomial by the preceding argument, so their transitive systems of lines combine into a transitive system of lines on the tensor product that descends modulo scalars; inducing from a line stabilizer in stages to $H$ proves monomiality. In \S~8.6 one takes $A = V \times U$ (normal abelian since $U$ acts trivially on $V$) with quotient $W \times C_3 \times (D \times J)$ ($|D| = 5$), and in \S~8.7 over $X$ one takes $A = V$ with quotient $P \times C_3 \times J$; when $J$ is supported on $\{5, 11\}$ this applies to every subgroup, including after arbitrary towers, requiring no subnormality of the final inducing subgroup because true cusps already exist throughout the interval.

Finally, to achieve unbounded Fitting height, start from $C_5$ and iterate semidirect products with the additive regular module of the alternating prime in $\{5, 11\}$: each new translation module is self-centralizing and the preceding group has trivial normal core at the new prime, so the Fitting subgroup at each stage is precisely the newly adjoined module and Fitting height grows by one (and likewise in the relative normal closures over the fixed real intersection of \S~8.6 by projecting onto $J$).

\subsection{A change of base for the prescribed interval}\label{subsec:8.9}

We record the general form of the argument needed for the graph construction in \S~9. It applies even when the full group of the compositum is nonsolvable.

\medskip\noindent \textbf{Lemma 8.4.} Take the family of Proposition 8.2 over $F$ with its cubic $K$. Let $S_0/F$ be any solvable totally real or CM Galois extension containing $K$, and let $R/F$ be a fixed totally real or CM Galois extension of arbitrary group. Put $S=S_0R$. Let $Y/F$ be a finite extension and put $X=Y\cap S$. If $YK$ is a tower from $X$, then every member of the family outside the finite exception set of \S~8.7 has all positive symmetric powers strongly cuspidal on $Y$. The exceptional set depends only on $R$ and is empty when $R/F$ is solvable.

\begin{proof}
The input on $X$ can be supplied uniformly even as $S_0$ varies. Start on $X\cap R$ with the true powers, using only the exclusions from \S~8.7. In the group of $S/(X\cap R)$ the subgroup fixing $X$ and the normal subgroup fixing $R$ have product the whole group. The part of the former fixing $S_0$ centralizes the latter and is normal in the product. After dividing it out the group is solvable since the normal subgroup embeds in the solvable group on $S_0$ and the quotient is a quotient of a subgroup of that group. Its field contains $X$. The real or CM descent of \S~2.3 supplies the powers there.

Take now the normal closure of $YK/X$, solvable by taking successive composita of the conjugate cyclic steps. By (8.1) we have
\begin{equation}\tag{8.6}\label{eq:8.6}
Y\subseteq M_X(Y)\subseteq YK .
\end{equation}
In particular the intrinsic degree divides three. Use the affine series through the kernel on $XK$ in \S~8.2. The point stabilizer fixing $YK$ is subnormal so every effective complement kills it. Each nontrivial complement is cubic and every prime whose Frobenius has nontrivial complement projection moves $K$. Proposition 8.2 supplies the required exclusion at absolute degree one, read at the underlying prime of $F$. Apply Proposition 8.1 at each step, or directly use (8.3) over $X$. This proves the lemma.
\end{proof}

The hypothesis can be checked by pulling back a chain with cyclic prime quotients and intersecting with a subgroup. Only the relative extension $YK/X$ in the lemma needs to be reached this way.

\section{Prescribing the intrinsic group}\label{sec:9}

We prove D.2. First we build a point field whose smallest tower has the prescribed group over the initial base. A second construction forces the same group even after replacing the base by the maximal totally real subfield of the point field. The two constructions have different uses. The first one accommodates the entire interval in (1.8).

\subsection{A fixed real factor}\label{subsec:9.1}

Let $D$ be any finite solvable group. To construct a totally real Galois group $W \supseteq D$ over $\mathbb Q$ or a fixed totally real field $F$ that is disjoint from a fixed finite Galois extension, pick an elementary abelian minimal normal subgroup of $D$ with quotient $D_0$. Choosing coset representatives embeds $D$ faithfully into the regular wreath product of that elementary group by $D_0$, where $D_0$ permutes fibres by left translation and the elementary group translates within each fibre.

Inductively embed $D_0$ inside a realized group $W_0$ and extend each regular coordinate module by zero off $D_0$ inside $W_0$ to obtain $D_0$-equivariant embeddings. It then suffices to realize finitely many regular elementary modules in a split extension of $W_0$ via Lemma~8.3, prescribing all real places to split at binary steps and choosing independent primes over the preceding field that split at the other selected primes and stay unramified in the avoided extension. Inertia independence supplies the full direct product of modules, while any common quotient with the avoided extension kills the new inertia generators and hence the entire new module, proving disjointness by induction.

Choose an odd prime $l\nmid |W|$ and realize the further totally real extension with group
\[
G_2=\mathbb F_l[W]\rtimes W .
\]
View $D$ in the section $W$. Every subgroup of $D$ subnormal in $G_2$ is trivial. Repeated commutation by each of its elements sends the regular module eventually into the intersection with that subgroup, which is zero. An operator of order prime to $l$ which is unipotent is identity, and the action is faithful. The same conclusion holds for the core.

\subsection{A graph over the initial field}\label{subsec:9.2}

Use $G_1=N_h\rtimes C_r$ of \S~6.4 with $q$ an odd prime different from $r$ and $h\ge4$. We use the same letters $K_h,B_h$ for the mixed kernel and point subgroup. Let $\varphi:D\to C_r$ be trivial or surjective and write $\widehat D$ for its graph, whose first coordinate belongs to the given section of $G_1$. Use a fixed totally real $C_q\times C_r$ extension disjoint from the second field. We can start with any prescribed totally real cyclic $r$-extension, selecting the other cyclic extension by fresh ramification and constructing \S~9.1 with avoidance. The two whole fields are disjoint since $G_1^{\mathrm{ab}}=C_q\times C_r$ and a nontrivial solvable common quotient would have a nontrivial abelian quotient. With $L$ their compositum set
\begin{equation}\tag{9.1}\label{eq:9.1}
\begin{aligned}
 G&=G_1\times G_2,& N&=K_h\times1,& B&=B_h\times1,\\
 H&=B\rtimes\widehat D,& E&=L^H,& M&=L^B .
 \end{aligned}
\end{equation}
The core of $H$ projects trivially to the second factor by \S~9.1, hence lies in $B$ and is trivial. For subnormal subgroups the same projection shows that $B$ is the largest one contained in $H$. Section 8.1 gives $M=M_F(E)$ and $\operatorname{Gal}(M/E)=D$. The subgroup generated by real conjugations is $N$. Some conjugates of the flip lie in $H$ and others outside, so $E$ is mixed. Its maximal real subfield is $X=E\cap S_0$ with $S_0=L^N$. The latter is the compositum of the fixed initial real fields and the fixed second field, and $X$ is its graph fixed field. It stays fixed while $h$ and the last ramification vary. The mixed kernel has height $h-1$.

For a nontrivial graph even the permutation character of $E$ is outside the complex span of line inductions along towers. Choose $d\in D$ with $\varphi(d)=s$ and put $x=(s,d)$. In the stable closure $S_G(x)$ the entire $K_h\times1$ lies in the derived group. Repeated commutation first retains $V_2$ by the fixed-point-free scalar, and then every successive module by commutation with the preceding kernel. One further commutator gives the derived inclusion at each step. On $G/H$ each fixed point of $x$ on the coarser space $G/NH$ lifts to a fixed point. Choose a representative with first coordinate in $C_q\times C_r$. It commutes with $s$ there and the second coordinate conjugates $d$ into $D$ with image $s$ by the fixed-point condition. The identity point has at least two lifts by the nonzero fixed coset of the third layer in \S~6.4. The average of the permutation trace of $ux$ over $u\in N$ is the count on the coarser space, by taking invariants. Hence the permutation is nonconstant on $xS_G(x)'$. The argument of \S~4.3 excludes the span, including with auxiliary cyclic towers by \S~4.1.

The layer hypotheses of C.2 apply directly in the cubic case, with $K=B$. The action on the surviving simple factors of $N$ factors through the cubic since the second factor centralizes $N$. On characteristic three the cubic acts trivially on each simple factor. On binary layers its cube acts trivially. Thus signed joint distribution and the exact single and $(m,1)$ equations hold with all native lines on towers and the relative finite twists of C.2. This conclusion uses the full action only on the indicated factors, even when $D$ itself has elements of large three-power order.

\subsection{Keeping the group over the maximal real subfield}\label{subsec:9.3}

We now work over the rationals. Replace $G_2$ in (9.1) as follows. Start with a totally real realization of $W$ containing $D$ as in \S~9.1 and an independent real quadratic with generator $a$. Realize $P_1\times P_2$, two groups of order two interchanged by $a$ and fixed by $W$. This transitive permutation module is a quotient of the regular module. Prescribe one real flip to obtain complex conjugation in the class of the generator of $P_1$. Choose a prime $l\ge5$ not dividing $|W|$. Use two copies $V^{(i)}=\mathbb F_l[W]$, with regular action of $W$ on both, interchange by $a$, and negation of the $i$-th copy alone by $P_i$. This is a cyclic module generated by one basis vector in the first copy, so the split construction applies. Put
\[
T_i=V^{(i)}\rtimes P_i,\qquad
             G_2=(T_1\times T_2)\rtimes(W\times\langle a\rangle).
\]
By the odd final kernel a lifted conjugation is conjugate to the indicated section involution. Its normal closure is $T_1\times T_2$ by commutation and interchange.

Choose the high factor with its initial primes away from this fixed second extension. Disjointness follows again by abelianization of $G_1$. Write
\begin{equation}\tag{9.2}\label{eq:9.2}
\begin{aligned}
        N&=K_h\times(T_1\times T_2),& R&=L^N,\\
        B&=B_h\times T_1,& H&=B\rtimes\widehat D,\\
        E&=L^H,& X&=E\cap R,\qquad M=L^B .
 \end{aligned}
\end{equation}
The normal closure of the pair of conjugations is exactly $N$. Differences of conjugates in the first coordinate generate $K_h\times1$ since their quotient in $K_h$ would be fixed by all of $G_1$ and $[G_1,K_h]=K_h$. The second conjugation and its conjugates now give both other blocks. Thus $R$ is the maximal totally real field in $L$. The field $X$ is fixed as before. The flip and the interchange give both a real and a nonreal embedding of $E$.

The core of $H$ in the full group projects to a normal subgroup contained in $T_1\rtimes D$. Its intersection with $T_1\times T_2$ is trivial by interchange. It therefore centralizes $V^{(2)}$, forcing trivial projection to $D$ by faithfulness. This leaves only the core in $B_h$, which is trivial. In $NH=\operatorname{Gal}(L/X)$ the subgroup $V^{(2)}$ survives and meets $H$ trivially. If $J\le H$ is subnormal in $NH$, each $j\in J$ acts unipotently on this copy by repeated commutation down its chain. Its action is exactly that of its $D$-coordinate and is of order prime to $l$, hence trivial. Thus $J\le B$. Conversely $B$ is subnormal in the full group, proving
\[
M_{\mathbb Q}(E)=M_X(E)=M,\qquad
                            \operatorname{Gal}(M/E)=D .
\]
The core in $NH$ also lies in $B$, so the second module survives in the minimal closure over $X$ with faithful $D$-action. The conjugate-product argument of \S~6.5 applies to $N$ unchanged. The groups over the maximal real fields of both minimal closures have height at least $h-1$.

For a surjective graph, the same fixed-point count as in \S~9.2 applies over both bases, taking $K_h \times 1$ as the averaging subgroup. The coarser fixed-point condition places the second coordinate in $T_1 \rtimes D$ with $D$-projection mapping to $s$, and over $X$ one may divide out $K_h$ so that the first coordinate lies in the $C_r$ section; every coarser fixed point therefore lifts, while the third-layer vector supplies an additional lift, establishing the obstruction over both bases.

\subsection{Positive projection and the exceptional cubic action}\label{subsec:9.4}

Use (9.2), and put
\[
E_0=L^{(B_h\times T_1\times T_2)\rtimes\widehat D},\qquad
  K=M^{V^{(2)}} .
\]
Then $X\subset E_0\subset E\subset M$ and
\begin{equation}\tag{9.3}\label{eq:9.3}
\operatorname{Gal}(M/E_0)=V^{(2)}\rtimes(P_2\times D),\qquad
       \operatorname{Gal}(K/E_0)=P_2\times D .
\end{equation}
Indeed $B$ is normal in the group defining $E_0$, and $E$ is the field of the section $D$ in the displayed quotient. Take independent non-CM elliptic curves over the rationals or curves with true modularity over $X$.

Suppose first that the graph is trivial or that $r\ge5$. We claim that every intermediate $Y$ of $K/E_0$ has the true symmetric powers. Write $J\le P_2\times D$ for the subgroup corresponding to $Y$, and $D_1$ for its projection to $D$; the index of $J$ in $P_2\times D_1$ is at most two. For the field of $P_2\times D_1$, start at $R^{\widehat D_1}$ inside $R$, where the graph acts through its projection. This field has the true families, either by \cite{BCDT}, \cite[Theorem A]{NT} and solvable real change and descent, or by the same reasoning over $X$. The point stabilizer in $\operatorname{Gal}(L/R^{\widehat D_1})$ is
\[
(B_h\times T_1\times T_2)\rtimes\widehat D_1 .
\]
Replacing $D_1$ by $\ker(\varphi|_{D_1})$ gives a subnormal subgroup of it, of index one or $r$. The reason is that, inside the kernel of the projection onto the first coordinate of the graph, this last group acts trivially on the high factor, so the subnormal chain for $B_h$ in $K_h$ pulls back. The intrinsic degree is therefore prime to six, and the last paragraph of \S~6.3, together with the possible quadratic step, applies to $Y$. This covers diagonal $J$ as well.

For a monomial twist $\operatorname{Ind}_{D'}^D\lambda$, project from $E$ to $E_0$. First induce $\lambda$ from $D'$ to $V^{(2)}\rtimes(P_2\times D')$. It extends by projection and the permutation is on $V^{(2)}\times P_2$. The second coordinate contributes the regular character of $P_2$, a sum of lines. On the first use the additive Fourier basis. Its lines are permuted by $P_2\times D'$. For each orbit the weight extends by invariance across its stabilizer $J$ there, giving an induction from $V^{(2)}\rtimes J$. Restore the two line factors and induce in stages. This is a positive decomposition with all fields of the terms between $E_0$ and $K$. Insert any line from $E_0$, in particular a line from $X$. Each standard or Rankin product is entire with the required bounds by the same pole exclusion as in \S~8.8. Integral Brauer induction gives the exact meromorphic equation for arbitrary twists. For example all twists work positively for the groups supported on five and eleven in \S~8.8, with the active graph onto a cyclic five. Their heights and the heights in \S~6.4 can grow independently.

Here is the component assertion after a tower $U/E_0$. Put $\Gamma=\operatorname{Gal}(MU/U)$ inside (9.3), $V_0=V^{(2)}\cap\Gamma$. After conjugating for the chosen component of $EU$ its stabilizer in $\Gamma$ is $\Gamma\cap D$. For a monomial representation of this group induce its line first from $D'\le\Gamma\cap D$ to $V_0\rtimes D'$. Fourier expansion again gives positive inductions from subgroups containing $V_0$. Their fields are $UK^J$ where $J$ is the image of the respective subgroup in $P_2\times D$. Thus each is reached by a tower from $K^J$, and the native line of $U$ is allowed. This proves the assertion on that single component for the monomial twists of its own relative group $\Gamma\cap D$, and by integral Brauer induction gives the meromorphic equation for every representation of that group. Restricting the characters of $D$ alone could miss classes fused in $D$. No other component of a restricted character identity has been discarded.

The active cubic case covers every finite solvable $D$ equipped with an epimorphism onto $C_3$. If $D$ has no such quotient, the trivial graph remains available, and the nontrivial-graph obstruction is not asserted. With $r=3$ and the graph active, the prime-to-six argument above cannot be used. Instead, after the same finite Fourier expansion, we apply C.2 to each term, whose stabilizer is
\[
(B_h\times T_1\times V^{(2)})\rtimes J,\qquad
                        J\le P_2\times\widehat D .
\]
The subgroup $B_h\times T_1\times V^{(2)}$ is normal in this stabilizer, and we remove it as the subnormal subgroup. In an elementary series that respects the factors, the surviving direction in the second block is $P_2$, with trivial action. On the high layers only the cubic acts on the surviving simple factors, as in \S~9.2, so both layer tests hold. The inducing line that comes from a Fourier weight is native to its field. It may be nontrivial on $V^{(2)}$, even though that subgroup was removed for the layer tests. This does no harm: C.2 imposes the quotient condition on the additional finite twist and leaves this native line unrestricted. The result is the exact products in degrees $m$ and $(m,1)$, and, by \S~6.2 and (3.1), the full signed joint distribution in the prescribed $D$-classes. The additional line may come from $E_0$, or from $U$ in the component assertion. In the other graph cases the signed joint law already follows from the entire or meromorphic pair equations and \S~3.1. This proves the assertions over both bases, with the stated line origins.

\subsection{The full interval over the fixed quadratic field}\label{subsec:9.5}

For (1.8) return to the \textbf{first} construction (9.1) over the real quadratic $F$ of Proposition 8.2. Use the fixed cubic $K/F$ there as the cubic in \S~6.4, take $q\ge5$ a different prime and fix the real $q$-field. Choose the second real factor disjoint from their compositum as in \S~9.1. Use either the trivial map or any epimorphism from $D$ onto $\operatorname{Gal}(K/F)$. The flip prescription is made over each real embedding of $F$. The core, mixed signature, height, fixed maximal real intersection and graph obstruction calculations of \S~9.2 apply over this $F$. In particular $M=ES_0$ since $H\cap N=B$.

Let $H_0$ be the kernel on $K$ inside $H$. It is reached by prime cyclic steps in $NH$. Indeed the kernel on $K$ in $NH$ is $NH_0$, with index one or three. Inside that kernel, $H_0$ is the preimage of $B_h$ under projection onto $K_h$ since its graph coordinate is trivial. Pull back the subnormal chain and refine by solvability.

Let $R/F$ be the specified totally real or CM Galois field, allowing $R=F$. Put $Z=LR$, $S=S_0R$, and let $u$ denote restriction to $L$. For $E\subseteq Y\subseteq MR$ put $J=\operatorname{Gal}(Z/Y)$, $U=\operatorname{Gal}(Z/S)$ and $X_1=Y\cap S$. Then $\operatorname{Gal}(Z/X_1)=UJ$ and
\begin{equation}\tag{9.4}\label{eq:9.4}
\operatorname{Gal}(Z/YK)=UJ\cap u^{-1}(H_0).
\end{equation}
Indeed, $u(U) \le N$ and $u(J) \le H$. For any element $ab$ on the right-hand side with $a \in U$ and $b \in J$, one obtains $u(a) \in N \cap H = B$, so $a$ fixes both $M$ and $R$ and hence fixes $Y$, while the kernel condition ensures that $ab$ fixes $K$; the reverse inclusion is immediate. Pulling back the subnormal chain from $NH$ and intersecting with $UJ$ produces normal steps of index $1$ or the corresponding prime, so $YK$ is a cyclic tower over $X_1$ even when $UJ$ is nonsolvable.

Lemma~8.4 now yields genuine strong base change in every positive degree throughout the interval, with finite exclusions depending solely on $R$ and empty whenever $R/F$ is solvable, without requiring any disjointness from $R$. Because $MR/E$ is Galois, \S~8.8 extends the result to every further tower above each $Y$ with arbitrary native lines, though here $D$ is prescribed over $F$ rather than identified as intrinsic over $X_1$ or $E \cap S_0$.

\section{Recognition of transfer}\label{sec:10}

In this section $L/F$ is finite Galois with $F$ any number field. Write $G=\operatorname{Gal}(L/F)$ and $E=L^H$. The local multiplicity arguments use the strict unitary range and the full monodromy variable of \S~2. Unless otherwise specified, matches are unitary isobaric and are required to be weak at all but finitely many finite places. The proofs of E.1 and E.3 are in Appendix I. The zero comparison is proved in Appendix II.

\subsection{A single match}\label{subsec:10.1}

Let $G$ be solvable. Take a regular algebraic isobaric source $A$ in the common shift $t$ of \S~2.3 with good arithmetic polynomials over a number field $B$. Take a single weak match $C$ on $E$. For $y\in H$ put $D=S_G(y)$ and $J=D\cap H$. Assume that
\begin{equation}\tag{10.1}\label{eq:10.1}
|(D/J)^y|=1\qquad(y\in H).
\end{equation}
At a finite place $v$ of $F$ and each prolongation $w$ to $L$, consider the elements $y\in H\cap G_w$, where $G_w$ is the decomposition subgroup. If $D\le H$, there is no local test. Otherwise on the completions of $L^D$ over $v$ used for these elements impose either of the following conditions on the restriction of the original source.

\begin{enumerate}
  \item Every basic Weil type is obtainable, up to an unramified unitary twist, by induction through cyclic local towers from lines, binaries or inductions of lines of index three, as in \S~2.7. This includes tame sources and the symmetric powers of a binary.
  \item For one prime $r\mid |D/D'|$, write $p$ for the residue characteristic, $a_r=[B(\zeta_r):B]$, $d_{p,r}=[B(\zeta_p,\zeta_r):B]$ and $c_2=4$, $c_3=3$, $c_p=5$ otherwise. For any two consecutive lengths sum the dimensions of basic types nontrivial on wild inertia, with multiplicities and without weighting by length. Let $b$ be the maximum. Require
\begin{equation}\tag{10.2}\label{eq:10.2}
b<c_p d_{p,r}\quad(a_r=1),\qquad
       2b\le c_p d_{p,r}\quad(a_r>1).
\end{equation}
\end{enumerate}
The bound on the original parameter at $v$ already suffices. Appendix I also supplies a test on individual multiplicity vectors, and under these conditions $C$ is strong. The idea of the proof is to isolate the normal generators of $D$ inside a weighted global comparison. On these generators, (10.1) leaves only a single term in the induced local error. Integral virtual multiplicities then determine its endomorphism pole order, even before the comparison is known.

For symmetric powers there is an alternative hypothesis that needs neither~(10.1) nor~(10.2). Let $A = \operatorname{Sym}^m f$ ($m > 0$) be attached to a non-CM regular algebraic Hilbert binary cusp $f$ over totally real $F$. Suppose the permutation character on $G/H$ is a rational combination of inductions, from subnormal subgroups, of finite representations of degrees at most $3$, each of which admits a strong unitary isobaric match over its fixed field. Then every weak match on $E$ is strong and cuspidal. In particular, this criterion applies in Theorem~B.2 for a single central cover of a subgroup of $S_4$. We do not infer it for general degree-$6$ blocks.

\subsection{A standard zero comparison for any finite group}\label{subsec:10.2}

Let $A$ be any unitary isobaric sum of rank $n$ over $F$. For each subgroup $H \le G$, consider all candidate unitary isobaric sums $B_H$ of rank $n$ over $Y = L^H$, with $B_G = A$, that have the prescribed restricted parameters at infinity and at the finite exceptional places and are unramified elsewhere. The finite exceptional places are the places of ramification of $A$ and $L/F$. There are only finitely many candidates. Indeed, partitioning the fixed local blocks among constituent ranks fixes finitely many infinitesimal characters, compact types, and a common open compact level. Bounded central characters with fixed archimedean components vary over a finite ray class group. Cuspidal finiteness~\cite{BJ} therefore yields finiteness. Now impose two conditions: conjugation compatibility across subgroups, and genuine cyclic base change along inclusions between cyclic subgroups, transported under conjugation. The candidate list may be empty, and an empty list directly obstructs simultaneous strong change.

For each $H$ choose a cleared Artin relation
\begin{equation}\tag{10.3}\label{eq:10.3}
d_H 1_H=\sum_{\substack{C\le H\\ C\ \text{cyclic}}}
                  b_{H,C}\operatorname{Ind}_C^H1,\qquad d_H>0,
\end{equation}
with integral coefficients. For the finite list of unitary Hecke characters $\chi$ of $Y$ unramified at finite places described in Appendix II compare
\begin{equation}\tag{10.4}\label{eq:10.4}
\Lambda_Y(s,B_H\chi)^{d_H},\qquad
              \prod_C \Lambda_{L^C}(s,B_C\chi_{L^C})^{b_{H,C}} .
\end{equation}
Move each negative exponent across the comparison. The two products have equal total degree over the rationals. In particular the comparisons over $Y$ use its own characters. The one with $H=G$ first identifies the cyclic family. At a good place the decomposition group is itself cyclic, so the compatible family there supplies a genuine list. Once the cyclic family is identified, applying (10.3) over each $Y$ recovers the power traces of the desired list at each prime. Thus the comparisons use only standard zeros.

More precisely, simultaneous strong change exists if and only if some assignment passes the test in E.2 for every pair (10.4). For a single pair per assignment enumerate the pairs by $j$ and replace their two sides by the corresponding products after translation of the $j$-th pair by $ij u$ with one common real $u$. All but a countable set of $u$ work. One need not enumerate the discrete spectrum effectively for this existence criterion. It does not show that any assignment passes.

\subsection{Two Sylow fields}\label{subsec:10.3}

Let $A$ have the hypotheses of E.3. Write $P_2,P_3$ for a Sylow two and a Sylow three in $G$, using the trivial group if necessary. The two fixed-field inputs in E.3 are equivalent to strong cuspidal change on the fields fixed by all nilpotent subgroups. They give the following additional consequences. Let $Y$ be any intermediate field and $T/Y$ any tower. Denote the prescribed parameter over $T$ by $R_T$. Then
\begin{equation}\tag{10.5}\label{eq:10.5}
\Lambda_T(s,R_T\otimes\tau\otimes\chi)
\end{equation}
has meromorphic continuation of finite order and its full predicted equation for every representation $\tau$ through $TL/T$ and native line $\chi$. This product is a unit on the closed exteriors if the change on $L$ stays cuspidal over $TL$, automatically when $T=Y$. For $\tau$ through $L/Y$, the pole order at one of the product for $R_Y\otimes R_Y^\vee\otimes\tau$ is $\dim\tau^{\operatorname{Gal}(L/Y)}$. Consequently any weak isobaric match on $Y$ is a cusp.

The two inputs suffice because rational arithmetic rules out the only small ambiguity from competing square and cube lists. At the ramified places it also excludes a primitive ternary basic type. This last assertion is local and is proved in Appendix I without any hypothesis about automorphy of primitive ternary Artin representations.

\section{Discussion}\label{sec:discussion}

Theorems~A--E separate four phenomena that are frequently conflated in the arithmetic of elliptic curves over mixed-signature number fields: induction of finite Galois characters along cyclic towers, equality of Frobenius prime averages, exact all-place completed functional equations for symmetric-power products, and the existence of global cuspidal automorphic representations. Over totally real fields, potential automorphy~\cite{BLGGT} and symmetric-power functoriality~\cite{NT} place all four on the same footing. Over mixed-signature intermediate fields $E = L^H$ and towers $T/E$, however, global modularity of $A_E$ and its symmetric powers can remain inaccessible even when folded Sato--Tate equidistribution, exact signed centralizer criteria, and all-place completed functional equations against every native unitary $\mathrm{GL}_2$ cusp hold unconditionally.

Three natural boundaries mark where the methods of this paper stop and point directly to the next open problems.

\begin{openquestion}[Signed Sato--Tate beyond the $2$-primary centralizer obstruction]\label{oq:signed-obstruction}
Theorem~A.2 proves that odd cyclic descent isolates every relative conjugacy class of $G = \operatorname{Gal}(L/F)$ if and only if $C_{A'_y}(y) = 1$ for every $2$-element $y \in G$, and Section~3.8 shows that uniform odd descent cannot separate elements within a single coset $B_g = g A'_y$ when $C_{A'_y}(y) \neq 1$. When $C_{A'_y}(y) \neq 1$ (for instance inside nonsolvable or non-nilpotent $2$-primary obstructions), can non-cyclic or nonlinear descent techniques still prove the signed Sato--Tate law $\mu$ in every conjugacy class of $L/E$ without first establishing global automorphy over $E$?
\end{openquestion}

\begin{openquestion}[The $6$-dimensional sextic obstruction for ordinary $S_5$]\label{oq:s5-sextic}
Theorem~B.3 and Section~7.4 resolve strong cuspidal Artin matching and entireness of twisted symmetric-power products for ordinary $S_5$ quotients whenever the finite twist on $H$ has restriction to $H \cap A_5$ disjoint from the $5$-dimensional irreducible of $A_5$, while Theorem~C.3 supplies a common holomorphic half-plane $\Re s > \beta$ ($\beta < 1$) unconditionally. Can the remaining $6$-dimensional sextic twist obstruction of Section~7.4 be resolved to establish entireness of all $S_5$-twisted symmetric-power $L$-functions across the full complex plane?
\end{openquestion}

\begin{openquestion}[Native elliptic curves over mixed-signature fields]\label{oq:native-mixed}
Theorems~A, C, and~D start from one of two kinds of input. The first is an elliptic curve defined over a totally real base field $F$; the argument then passes to arbitrary mixed-signature extensions $E$ and cyclic towers $T/E$. The second is an elliptic curve over an arbitrary number field $X$, equipped with a strong binary cusp on $X$ and with strong positive symmetric powers over one odd solvable extension $M/X$. Now let $A$ be an elliptic curve defined natively over a mixed-signature field $X$, not isogenous to a curve descended from a totally real or CM subfield. Do the folded Sato--Tate law and the all-place completed functional equations for $\operatorname{Sym}^m A \otimes \Theta$ hold unconditionally for such $A$?
\end{openquestion}

\appendix
\renewcommand{\thesection}{\Roman{section}}
\section{A local comparison and two recognition theorems}\label{app:I}

\subsection{Gluing on cyclic subgroups and comparison at infinity}\label{subsec:I.1}

For the moment let $G$ be arbitrary and $A$ any unitary isobaric sum on $F$. Suppose that we have unitary isobaric weak matches $A_C$ over $L^C$ for the cyclic subgroups of $G$, including the identity. Representatives up to conjugation suffice. For $C'\le C$ actual change along a tower from $L^C$ to $L^{C'}$ yields the stated match by good comparison and uniqueness. Conjugation transports the assignments, by the same argument. In particular all these compatibilities hold at every place. Fix a place $v$ and a prolongation with decomposition group $D\le G$. For a local Weil element $g$ let $x$ be its image in $D$ and use the parameter on the completion of $L^{\langle x\rangle}$ to evaluate its character at $g$, keeping the entire special linear argument at finite places. This completion corresponds to the preimage of $\langle x\rangle$ in the local Weil group. The value is unchanged when evaluated by means of any larger cyclic subgroup containing $x$. Denote this class function by $c$.

Take a relation $b1_G=\sum_C a_C\operatorname{Ind}_C^G1$ as in (10.3). Such a relation follows by evaluating the permutation characters on generators of representatives of cyclic subgroups, ordered by size. The matrix is triangular with nonzero diagonal and the constant function depends only on the cyclic subgroup generated. Clear the denominators. On a finite completion $k=F_v$ put
\begin{equation}\tag{I.1}\label{eq:I.1}
R=\frac1b\sum_C a_C\sum_{w\mid v}
                      \operatorname{Ind}_{(L^C)_w/k}(A_C)_w .
\end{equation}
Its character is $c$ since each fixed coset gives that value, and the weighted fixed-coset count is $b$. Thus $R$ is a rational virtual parameter restricting to the actual data on all cyclic preimages. The same argument at infinity gives a genuine parameter since the whole decomposition group there is cyclic.

At infinity compare $b$ copies of the standard product of $A$ with the same signed combination of products over $L^C$, after a common unitary Hecke twist from $F$. Suppress all finite exceptional factors and their duals by an additional character trivial at infinity and sufficiently ramified at the given places. Such a finite-order character exists by Grunwald--Wang, allowing order enlargement. The remaining ratio of gamma products is a unit in $\Re s\ge1/2$ by \S~2.1, hence everywhere by reflection. The ratio is the aggregate of the comparisons with $R$ to multiplicity $b$. We prove that this determines every individual infinity parameter.

Specify arbitrary signs at the real places and arbitrary integral angular indices at the complex places. At one finite prime, or finitely many, correct the product on the global roots of unity by a unit character. This is possible since reduction into a finite unit quotient is injective on this finite group for sufficiently deep level, and characters extend in finite abelian groups. The resulting archimedean and finite-unit prescription on global units factors through their logarithm lattice. Choose real norm exponents $t_v$ to cancel that character of the lattice. Indeed the lattice is full in the sum-zero hyperplane for normalized absolute values, so lift the phases on a basis and solve the linear equations. The resulting character on infinite components and finite units, trivial on the intersection with the global multiplicative group, extends trivially across that group and then to the id\`eles. The residual quotient is the ideal class group, so extension follows by divisibility of the circle. The character is continuous since the prescribed subgroup is open.

One may add any integral multiple of $2\pi$ times an element of the dual unit lattice to the exponents. Choose a direction with pairwise unequal coordinates and a sufficiently large multiple to separate the shifted imaginary parts at different archimedean places. This follows by avoiding finitely many proper hyperplanes, and for one place it is unnecessary. Therefore equality of the total gamma divisors in the preceding comparison implies equality \textbf{separately at each place} for each of the prescribed sign or angular choices after undoing the common local norm shift.

\textbf{Inverting the gamma shifts.}

At a complex place a character has angular index $j$ and exponent $c$ with $|\Re c|<1/2$. Twisting by angular index $l$ gives complex gamma shift $c+|j+l|/2$. Equality of divisors determines the multiset of shifts, by subtracting pole multiplicities one unit apart.

For a rigorous inversion even with nonintegral $c$, represent each shift $a$ by a basis symbol $[a]$ of the free abelian group on complex numbers. Let $T$ add one half to its argument and let $P_l$ be the sum of the symbols of all shifts at $l$. Then
\begin{equation}\tag{I.2}\label{eq:I.2}
P_{l+1}+P_{l-1}-(T+T^{-1})P_l
                  =(T-T^{-1})\sum_{j=-l}[c] .
\end{equation}
Indeed the absolute value is affine except at zero. On finite sums $T-T^{-1}$ is injective, since translation by one has no nonzero finite invariant sum. Thus all pairs $(j,c)$ are determined. No integrality of the real parts of $c$ is needed.

At a real place first express each complex gamma factor of an induced plane as the pair of real gamma factors with shifts $c+j/2,c+j/2+1$ for $j>0$. Read the real gamma shifts individually by subtracting pole multiplicities two units apart. A sign twist leaves these plane terms fixed. For the lines with exponents $c$, subtraction of the two sign comparisons therefore gives their signed multiplicity difference separately for each $c$. The translates by one are disjoint from the original real-part interval $(-1/2,1/2)$. To determine their sum as well, observe that the real gamma poles alone can in general identify a pair of opposite lines with a formally shifted plane unless the ranges are used. Here is the full separation. Let $L$ denote the difference ($R$ minus $A$) in the positive-line exponent multisets in symbol notation. The difference for negative lines is the same $L$. If $P$ is the difference of the plane starts $[c+j/2]$, then
\[
(1+T^2)(L+P)=0.
\]
This proves $L+P=0$ by finite support. For $j=1$ a plane start can lie in $(0,1/2)$ when $c$ is negative. Use pairing of the unitary local parameters under reversal of the \textbf{real part} of $c$, with parity and angular index fixed. To spell this out, equality of the complex conjugate representation with its dual implies this pairing on the characters and on each induced plane. Thus any $L$ supported only on positive real parts is zero. Indeed $P$ has strictly positive real parts, forcing $L$ to that support, so $L=P=0$. Finally distinct $j$ might still have overlapping shifts. Take the largest $j$ occurring in the difference of the plane data. Among its coefficients a nonzero one has $\Re c\ge0$ by pairing. Its real shift is at least $j/2$, larger than every possible shift in smaller $j$. This contradicts $P=0$. The full parameter is recovered.

\subsection{Endomorphisms and mixed tests on the original group}\label{subsec:I.2}

At a finite $v$ let $P$ denote the parameter of $A$, $R$ that of (I.1). The endomorphism comparison uses the \emph{same coefficients} $a_C$ on the genuine self-pairings on $L^C$. At any local pair $(g,z)$ with Weil coordinate $g$ and special linear coordinate $z$, every fixed coset contributes $c(g,z)c(g^{-1},z^{-1})$. Thus the signed induced endomorphism parameter is $bRR^\vee$. Likewise for mixed tests multiply $A_C$ by the dual of a simultaneous finite probe of \S~2.7 restricted to $L^C$. In each comparison all good factors agree with the corresponding $b$ copies on $F$ by the permutation relation. Twist on one slot by a line from $F$. Section 2.6, with the infinity agreement just proved, yields
\begin{equation}\tag{I.3}\label{eq:I.3}
[R,R]_k=[P,P]_k .
\end{equation}
It also gives equality of the mixed factors with each indicated probe, clearing $b$ by orders or by expansion at the origin of the inverse norm variable. Indeed the strict center bounds and pairing persist on the induced terms because induction commutes with normalized norm twists and preserves unitary basic parts. The endpoint argument of \S~2.6 reads at every length and center the same multiplicity for each tested type. If all types occurring in $P$ are tested, $[R-P,P]_k=0$ and (I.3) imply $R=P$ by (2.8). This argument uses no effectiveness of the virtual parameter.

If weak matches are given on the fields fixed by elementary subgroups, that is, direct products of a prime-power group and a cyclic group of coprime order, then $R$ has \textbf{integral} virtual multiplicities. Maximal elementary subgroups up to conjugacy suffice by nilpotence. The character $c$ agrees on the preimage of every elementary subgroup with the corresponding assignment, by passing to cyclic subgroups. Use integral Brauer induction in the local image $D$,
\[
1_D=\sum_j n_j\operatorname{Ind}_{D_j}^D\lambda_j ,
\]
with elementary $D_j$ and linear $\lambda_j$. Restrict each local assignment to the corresponding preimage, multiply by $\lambda_j$ and induce. The fixed-coset argument gives exactly $c$, now integrally.

If $A$ has the common regular arithmetic shift and coefficient field $B$ of E.1, the arithmetic highest lines of $R$ at each length have characters fixed by $\operatorname{Aut}(\mathbb C/B)$. Indeed each cyclic candidate is regular in the same shift by I.1, and has $B$-rational good polynomials by powering. Apply \S~2.3 on each cyclic preimage. These preimages cover the whole local group, and passage to highest lines commutes with restriction. No assertion on a separate half-power of the norm being rational is needed.

\textbf{Repeating the norm comparison.} Realize any given finite extension $k'/k$ reached by local cyclic steps by a tower $T/F$ with a unique place above $v$ and completion $k'$. Refine to prime steps and use Grunwald--Wang at each, with full local degree. The group $\Gamma=\operatorname{Gal}(TL/T)$ embeds in $G$. For each cyclic subgroup $C$ of $\Gamma$ the field $TL^C$ is obtained by cyclic changes from $L^C$. Take the actual changes of $A_C$. The same holds for elementary subgroups when given. Thus the locally glued parameter is precisely $R|_{k'}$, since at each Weil element the same cyclic image can be used in $G$. The comparison with the genuine change of $A$ to $T$ gives (I.3) and all mixed tests over $k'$. No disjointness was required.

\subsection{A prime local step with signed coefficients}\label{subsec:I.3}

\medskip\noindent \textbf{Lemma I.1.} Let $W_0\triangleleft W$ be the Weil groups of a prime cyclic extension of degree $r$ of nonarchimedean local fields, of residue characteristic $p$. Let $P$ be a genuine and $R$ an integral virtual parameter on the lower field. Include the entire special linear argument in restriction. Suppose both are paired in the strict center range, with arithmetic highest-line lists at each length invariant over $B$ in a common shift. Assume they agree on $W_0$, satisfy (I.3), and have equal multiplicities at every length and center on the tested basic types of \S~10.1. Then (10.2) implies $R=P$.

\begin{proof}
Write $A_r=a_r$ and $A_{p,r}=d_{p,r}$ in (10.2). By Clifford theory a noninvariant orbit on $W_0$ has a unique irreducible induction above it, with multiplicity fixed by restriction even for virtual sums. Over an invariant irreducible there are $r$ extensions, differing by all the characters of $W/W_0$. For existence rescale an intertwiner for a generator lift so that its $r$-th power has its prescribed value. The discrepancy before rescaling is scalar by Schur. The quotient being finite, continuity is preserved. Each has the dimension $d$ of the given irreducible. Apply this at one length and center using the arithmetic representation on the highest line. For an extension $U$ write $T=U|_{W_0}$ in arithmetic normalization and let $C$ be $B$ enlarged by the character values of $T$. Then $u=[C:B]$ is its coefficient orbit size. Indeed there are finitely many conjugates, the traces distinguish them, and a finite tuple of traces suffices to separate a finite set. The stabilizer of $T$ acts on the torsor of $r$ extensions by affine substitutions with linear image of order $a=[C(\zeta_r):C]$. Thus $ua\ge A_r$. This argument applies to fibres present on restriction of either signed list. At a fibre of zero projected multiplicity which is absent altogether from $P$ it will suffice to keep the positive squared norm of the change.

Consider a fibre with nonzero change at some vertex, so at least one extension is untested. All extensions have the same status for the tests in \S~10.1, since a quotient character twists through induction by restriction, and available types are closed under line twists in both directions. Thus a contributing source type is also untested. We claim
\begin{equation}\tag{I.4}\label{eq:I.4}
d u a\ \ge\ c_p A_{p,r}.
\end{equation}
For clarity the unramified shifts in $U$ can be removed in finite image calculations, but all coefficient fields are those of the arithmetic top lines.

Restriction to inertia has $f$ distinct types of multiplicity one, each restricting to wild inertia with $s$ distinct types of multiplicity one of degree $e$. These two multiplicity assertions follow successively from the cyclic Frobenius and tame quotients, by extending an invariant type to its stabilizer. Thus $d=fse$, $e$ a $p$-power and $s$ prime to $p$. If $Q$ is the size of the residue field, write $s_0$ for the largest divisor of $s$ prime to $Q^f-1$. The type $U$ is induced along a cyclic tower from dimension $e s_0$. Indeed on the $s$ wild labels in one inertia type, tame inertia translates and an arithmetic Frobenius of exponent $f$ acts by $x\mapsto Q^f x+b_0$. On reduction of labels modulo $s/s_0$ this permutation image is nilpotent. On every prime-power factor of that modulus the multiplier is one modulo its prime, so the affine image is a group of that prime power order, and the joint image embeds in their product. The stabilizer of a residue class is subnormal. Its wild spaces induce by the transitive decomposition, after the initial unramified degree $f$ step. Here a subnormal chain can be refined to cyclic prime steps.

An untested type therefore has $e s_0\ge c_p$. Indeed degrees one and two are tested. If $e s_0=3$ and $p\ne3$, necessarily $e=1,s_0=3$, and the inducing ternary splits on wild inertia into three distinct lines permuted transitively. It is induced from one line over a cubic field, hence tested. At odd $p$ the remaining dimension $e s_0$ is odd since $2\mid Q^f-1$. This proves the stated constants. For $p=r$ we already have (I.4).

For $p\ne r$ any coefficient conjugation fixing $C(\zeta_r)$ sends $U$ to $U$ times a character of the prime step. This character is trivial on wild inertia. Untwist each conjugation by this unique character to permute the inertia constituents. These permutations compose by uniqueness. After stabilizing one, at index at most $f$, the induced permutations of its $s$ wild types commute with tame translations and the exponent-$f$ Frobenius. They are translations killed by $Q^f-1$, at most $\gcd(s,Q^f-1)$ in number. Stabilizing one wild constituent therefore costs at most $f\gcd(s,Q^f-1)$ in degree. Its character field contains $\zeta_p$ since its nontrivial finite $p$-group image has a central element acting by a primitive $p$-th scalar. The trace there is $e$ times that scalar. Consequently $A_{p,r}\le ua f\gcd(s,Q^f-1)$, which proves (I.4) by $s/\gcd(s,Q^f-1)\ge s_0$.

\textbf{Strict increase of the order.}

Index extensions by the common torsor over a fixed \textbf{unitary} type on $W_0$. At a vertex $i$ (length and real center) let $P_i$ be the vector of prescribed multiplicities and let $D_i$ be actual virtual multiplicities minus prescribed. Each $D_i$ sums to zero. Include vertices occurring only virtually. Join consecutive lengths when centers differ by one half. The strict bounds on centers give disjoint paths. The diagonal and neighboring terms of the endomorphism order give the following contribution to its change on each path by (2.7)--(2.8). The change is
\begin{equation}\tag{I.5}\label{eq:I.5}
\frac12\sum_J\left(\|D_J\|^2+2P_J\cdot D_J\right),\qquad
        D_J=\sum_{i\in J}D_i,\quad P_J=\sum_{i\in J}P_i.
\end{equation}
Here $J$ runs through the endpoint singletons and adjacent pairs, the singleton twice for a one-vertex path. In fact each vertex occurs twice and each neighbor pair once. Restriction to $W_0$ distinguishes unitary types on different torsors, so no cross term with another torsor is omitted.

For one $J$ put $m=\sum_x(P_J)_x$. When $D_J\ne0$ and $m>0$ we have
\begin{equation}\tag{I.6}\label{eq:I.6}
u d m\le b.
\end{equation}
Indeed the arithmetic highest-line exponents of neighbors differ by an integer, identifying their stabilizer actions on the same extension labels. At each of the two different lengths the $u$ translates of the restricted type have the same total prescribed multiplicity at that length. Each occurrence comes from an extension on $W$ within the orbit of a source extension, by literal conjugation of the highest-line list. Because the type is untested, its wild invariants vanish, and the same is true on every translate irrespective of what happens to the real center. This counts distinct occurrences, without requiring separate coefficient stability of those centers.

For $A_r=1$ also $a=1$, and (10.2) and (I.4)--(I.6) exclude $m>0$. Otherwise $2m\le a$ by the same inequalities. When $m>0$, a nonidentity translation in the affine image would act transitively on the $r$ labels, forcing $r\mid m$ although $m<r$. The image therefore injects into the multiplier group and has order $a$ prime to $r$. Averaging the orbit of any label in $\mathbb F_r$ gives a fixed point $z$. With this point as origin the action is by multiplication, so every other orbit has size $a$. As $m<a$, the vector $P_J$ is concentrated at $z$. The signed vector $D_J$ is invariant and sums to zero, so $a\mid (D_J)_z$. If this entry is nonnegative the term of (I.5) is strictly positive for $D_J\ne0$. Otherwise write it as $-l$ with $l\ge a$. The remaining squares sum to at least $l$ by integrality, so the term before the half is at least
\[
l(l+1-2m)>0 .
\]
When $m=0$ the same strict conclusion is immediate. The full order equality forces every endpoint change and adjacent sum to be zero, hence every change by subtraction. This proves the lemma.
\end{proof}

\textbf{A finite alternative.} At each vertex or adjacent pair of the prescribed parameter, including singletons even in longer paths, the following is sufficient on untested fibres in place of (10.2). Require the vector $P_J$ to be the unique shortest integer vector among all vectors fixed by the indicated affine stabilizer with the same total. This is finite to test since only competitors of at most its norm matter. Include both individual vertices and adjacent pairs, so that extra virtual vertices in (I.5) with zero prescribed vector do not affect the test. Their coefficients may have either sign. The proof is exactly (I.5). This also permits arbitrarily large uniform backgrounds on any fibre, since translating all vectors by a fixed constant preserves the norm comparisons at fixed total. A sufficient numerical variant replaces $m$ in $2m\le a$ by the total after subtracting the minimum multiplicity at all $r$ positions. For $a=1$ use constant backgrounds alone. These refinements concern only the local source list.

A true local extension on $W$ is being compared with an integral virtual one. Positivity of a competing extension vector cannot be assumed. For example for linear image of order $a=r-1$ the vector concentrated with mass $a-1$ at zero and the vector with value $-1$ at zero and one at each other point are both invariant of that sum. The order comparison is needed here.

\textbf{Consequence for elementary inputs.} In I.2 with the elementary hypotheses, for each finite place choose a tower of local cyclic prime steps ending where the basic source types are tested. Impose (10.2) at each step at its lower completion with the current restricted source, or use the finite alternative there. At the top (I.3) and the mixed comparisons give equality by positivity. Descend equality one local step at a time by Lemma I.1. The comparisons at each step are available by I.2. Integrality is preserved under restriction. The maximum wild dimension can only decrease, since the new wild subgroup is contained in the old one. Thus the original bound suffices for the numerical test. All elementary assignments are strong. The same proof allows the tower to terminate at a known strong match over a completion of $L$.

There always exists a tower terminating in tested types, independently of the numerical bound. Remove unramified twists from the finitely many source basic types and take their joint finite local quotient. The quotient by wild inertia has cyclic inertia and cyclic residue quotient, so pass by cyclic steps to the fixed field of the wild group. Each restricted type now has finite prime-power image up to unramified twist, hence is a sum of tower inductions of lines. In particular the comparison on wild inertia with every monodromy length follows already from equality at that last field, without the bound. The extra inequalities are for descending from it.

Given also a weak match $C$ on a further $Y=L^H$, apply the cyclic and elementary comparisons with base $Y$ and source $C$. The assignments over the elementary subgroups of $H$ are the original ones. The newly glued parameter is therefore the prescribed restriction from $F$ by the equality just proved, and I.1 identifies infinity. The norm and mixed comparisons are symmetric. Apply the same argument with the prescribed restriction on the genuine side and $C$ on the other. Extend the local towers to the completions of $Y$, dropping trivial steps. By Mackey restriction the tested types remain tested. In particular a binary may split and a cubic induction restricts to line inductions of degrees at most three. Numerical bounds from the original source persist. A finite alternative based on individual vectors must be checked again for these restricted lists. If one uses the known-top option, agreement with $C$ at that top is also needed, automatic for solvable $H$ by genuine change to $L$. The source-tower option has no such qualification.

\subsection{The single weak match}\label{subsec:I.4}

Let $A,C,G,H$ be as in \S~10.1. We first pass from (10.1) to a global test on generator cosets. Fix $s\in H$ and $D=S_G(s)$, $J=D\cap H$. Every $x\in D$ generating $D/D'$ normally generates $D$. If $x$ fixes a coset on $D/J$, conjugate it into $J$. That conjugate still has stable closure $D$ in $G$, so (10.1) gives exactly one fixed coset. Thus the count is at most one everywhere on the generating cosets. Its average on each such coset of $D'$ is one, since $D'$ is transitive on $D/J$ by $D=\langle s\rangle D'$. Consequently
\begin{equation}\tag{I.7}\label{eq:I.7}
|(D/J)^x|=1\qquad(xD'\text{ generates }D/D').
\end{equation}

Fix a finite place $v$ of $F$ and work there, with every prolongation to $L$. Compare characters of the prescribed and actual data at every local Weil element of $E$, with arbitrary special linear variable. Induct on the order of $D$ attached to its image $s$. If $D$ is contained in $H$, the field $L^D$ is reached from $F$ and $E$ by cyclic steps. The two resulting global sums there agree by weak matching and isobaric uniqueness, hence the proposed equality holds at the element. This includes the identity image.

Otherwise put $X=L^D$, $Y=L^J$. The fields $X$ and $Y$ are reached by cyclic steps from $F$ and $E$ respectively, since $D$ is subnormal and so is its intersection $J$ in $H$. Write $P$ and $S$ for the actual changes of $A$ and $C$ to $X$ and $Y$. Then $S$ is a weak match for restriction of $P$. The assertion on all elements over $Y$ whose images in $J$ do not generate $D^{\mathrm{ab}}$ is already proved by induction. Indeed such an image belongs to a proper normal subgroup of $D$, subnormal in $G$. Its smallest subnormal closure has strictly smaller order. This observation holds over every prolongation, with transport of the local element. Both $P$ and $S$ have arithmetic highest-line lists over $B$ by the power formula, Clozel arithmeticity and Tate normalization. For regularity change both to $L$ and compare the restrictions at the complex Weil groups. The sole remaining real sign is given by the determinant as in \S~2.3.

\textbf{Localizing the generators.}

Let $w$ be a positive integer $c$ times the indicator on $D$ of elements generating modulo the commutator. Choose $c$ the order of the abelianization. This $w$ is an integral sum of linear characters with signs by inclusion-exclusion on the proper maximal subgroups of the cyclic abelianization and the regular character of each quotient. By (I.7),
\begin{equation}\tag{I.8}\label{eq:I.8}
\operatorname{Ind}_{J}^{D} w|_J=w .
\end{equation}
Fix a place $u$ of $X$ above $v$. Compare actual standard products on $Y$ of $S$ with weight $w|_J$ against products on $X$ of $P$ with weight $w$. For a mixed test use on both sides additionally the dual of a simultaneous probe of \S~2.7 on $X$ and its strong change to $Y$. Use also the analogous comparison of the two endomorphism products without the probe. A weight here means a signed product twisted by the corresponding Hecke characters on one slot. These are genuine Rankin products, and (I.8) gives agreement at all good places by projection. No transfer of $P$ across $Y/X$ has been used.

Use a character on $X$ trivial at $u$ and sufficiently ramified at all other finite exceptional places, and its pullback to $Y$. This kills those factors also on the dual side. At infinity the known comparisons and (I.8) suffice, by (2.1). Reflection gives equality of mixed factors and equality of endomorphism orders at $u$, by \S~2.6. These are for the signed \textbf{weighted} products.

\textbf{Induction of the difference.}

On the local Weil group $W$ of $X_u$ put
\begin{equation}\tag{I.9}\label{eq:I.9}
R=P_u+\sum_{y\mid u}\operatorname{Ind}_{Y_y/X_u}
                    (S_y-P_u|_{Y_y}).
\end{equation}
This is integral virtual, paired, in the strict center range. Its highest-line lists are coefficient invariant since induction commutes with restriction of norm powers in the projection formula and with coefficient conjugation. On a local element $g$ projecting to a nongenerator in the abelianization of $D$ the induced error has trace zero by the induction hypothesis. On a generator there is exactly one fixed coset by (I.7). The trace of $R$ there is the trace of the corresponding $S_y$ at the transported element. This is the fixed-coset trace formula with the full special linear variable, valid equally at ramified places.

Consequently the mixed comparison at $u$ gives the local difference for $c(R-P_u)$ with the probe, by (I.8). The weighted endomorphism difference is
\begin{equation}\tag{I.10}\label{eq:I.10}
c(RR^\vee-P_u P_u^\vee).
\end{equation}
To verify~(I.10), note that both characters vanish on nongenerators, whereas on a generator the unique fixed coset yields the product of the two transported traces, namely the product of the $R$-traces at the element and its inverse (a step that would fail with multiple fixed cosets). Applying the local projection formula for standard factors of induced parameters removes the factor $c$ from both comparisons, giving in particular
\[
[R,R]=[P_u,P_u].
\]
When all original source types on this completion are tested, mixed comparisons yield $[R - P_u, P_u] = 0$ and strict positivity forces $R = P_u$. Otherwise, if no Weil element at $u$ maps to a generator then equality holds already; if $W$ maps onto $D^{\mathrm{ab}}$, the preimage of its index-$r$ subgroup defines a prime cyclic local step on which $R$ and $P_u$ agree by induction, so Lemma~I.1 (using the tests from~(I.8) and basic orbit recovery, with no positivity assumption on $R$) gives $R = P_u$.

Hence $R = P_u$ in every case. At the original element projecting to $s$, the identity coset in $D/J$ is the unique fixed coset, so~(I.9) equates the desired traces with the full $\mathrm{SL}_2$ variable; this closes the induction and proves the theorem (bounding $b$ in~(10.2) by the dimension at $v$ via restriction, without assuming that the action on $\ker(D \to D^{\mathrm{ab}})$ is abelian, nilpotent, or fixed-point-free on proper powers of $s$). Note that no simultaneous weak match is required, and counting fixed points only inside the local decomposition group in place of~(I.7) would fail to produce the global Euler comparison.

\subsection{A symmetric power with blocks of degree at most three}\label{subsec:I.5}

Assume the last hypothesis of \S~10.1 and let $m>0$. Write $P$ for the local prescription on $E$ and $C$ for the weak match, in unitary normalization. Their determinant characters agree everywhere by uniqueness from good primes. Changing $C$ through a prime cyclic tower to $L$ gives the true cusp by the upper change of the source and strong multiplicity one. Thus $C$ is cuspidal. It is tempered everywhere by restriction of its local parameters to this top, where we have the tempered source parameters. Indeed boundedness of the Weil part is detected on a finite-index subgroup, keeping the special linear factor separate. At infinity the complex restrictions are prescribed and the only possible real line has its sign prescribed by the determinant, by regularity.

Use the following completed products for $P$, arbitrarily twisted by a character from $F$. They have the needed equations with all local factors prescribed.

\begin{itemize}
  \item The endomorphism product. Its local representation is the direct sum of the restrictions of $\operatorname{Sym}^{2j} f\otimes\epsilon^{-j}$ for $0\le j\le m$, where $\epsilon$ is the unitary determinant. Apply the permutation formula to each summand, using the true cyclic changes and ordinary Rankin theory including the degree-zero term.
  \item The product of $P$ with the dual of a probe coming from $F$. Use finite probes induced through cyclic towers from lines or finite solvable binary representations. Their restrictions to $E$ have genuine matches by Mackey, cyclic induction and the strong binary theorem, and the same holds on each inducing field. To pair them additionally with the permutation blocks on an inducing field, first project any induced probe to its own inducing field after scalar extension. The further changes of the permutation block and the symmetric power are by cyclic towers. Thus one needs only the tensor product of a binary or line with a cusp of rank at most three. Use \S~2.7, in particular \cite[Theorems A and 5.1]{KS}. This gives ordinary Rankin products with the changed symmetric cusp. If a changed block splits, distribute over its summands.
\end{itemize}
For rational coefficients take a common integral power throughout. Signed products are compared meromorphically. Projection uses the full Weil and monodromy variables and cancellation of the global induction constants. The comparison functions for $C$ are actual Rankin products on $E$. At all good places the products match. Moreover the permutation identity and the same two comparisons persist over any cyclic tower from $F$ with any chosen component of $E$ \textbf{when the scalar extension is a field}. If it splits, the restricted permutation is the sum of all components. In that case use the changes of $C$ on \textbf{all components together} and compare in aggregate. Each component is reached by cyclic changes from $E$. No decomposition for an individual summand of a restricted permutation is assumed.

Fix a finite place $v$ of $F$. Let $w$ run over its extensions to $E$. In each comparison choose a finite-order character of $F$ trivial at $v$ and sufficiently ramified at the other exceptional places to kill all their factors, including duals, by Grunwald--Wang. On $E$ their pullbacks can be made sufficiently ramified because local norm images of open subgroups are open. Elsewhere the matched local parameters survive the twists in equality. The ratio of the two products is regular and nonzero on the closed right half-plane beginning at one, in particular at one. Reflection makes it a unit at zero. This argument concerns the finite ratio after good cancellation and is unaffected by global poles or zeros shared by the two products.

Write $\langle U,V\rangle_w$ for the pole order at zero of $L(s,U\otimes V^\vee)$, bilinearly extended. Here all parameters are tempered. It is just the inner product of multiplicities of identical irreducible unitary Weil representations at identical special linear lengths, by (2.7). Thus
\begin{equation}\tag{I.11}\label{eq:I.11}
\sum_w\|C_w\|^2=\sum_w\|P_w\|^2.
\end{equation}
The mixed comparisons give the aggregate multiplicity pairing with the restriction of any basic test type at \textbf{each} special linear length. For detail the mixed ratio is a unit in $\Re s\ge1/2$ by temperedness and hence everywhere by reflection. It is rational in $q_v^{-s}$ and has value one at zero in that variable, so the local product over $w$ agrees. At $s=-(j-1)/2$ a unitary test of length one reads precisely length $j$, by the unit-circle eigenvalues on the inertia invariants. An unramified unitary twist simply translates the evaluation.

Consequently if the source basic types at $v$ all admit these tests up to unitary unramified twist then
\[
\sum_w\langle C_w-P_w,P_w\rangle_w=0.
\]
Indeed $P$ is the sum of those restrictions with their lengths and multiplicities. Subtract twice this from (I.11) after expanding the squared differences. Positivity gives equality at \textbf{every} $w$. This remains true in the aggregate scalar-extension comparison above.

By \S~2.7, all required probes can be built by cyclic induction from lines and binaries when the binary has nontrivial monodromy, is reducible, is projectively dihedral or tetrahedral, or is projectively octahedral with $m$ odd. In the tetrahedral case the three is induced from a Klein weight of cyclic index three. In the last case the four-dimensional blocks are induced from binaries over a quadratic extension. Thus no probe requires multiplying two unrelated ternary factors.

This leaves only \textbf{even $m$ with octahedral projective image at $v$}. In particular the untested three can occur at two. A cubic induction for the probe paired with another cubic induction in the permutation formula would not by itself give a known tensor transfer.

\textbf{The remaining octahedral comparison.}

Choose a quadratic global extension of $F$ whose completion at $v$ cuts out the sign of the local octahedral image. Repeat the preceding aggregate comparison over that field, on all components. The basic types at the new completion are now tetrahedral or smaller. Thus the mixed tests and positivity identify the restrictions of $C_w$ and $P_w$ to the kernel of the local sign at every $w$. In particular they agree already if this sign is trivial there.

Normalize both local parameters by the same character $\epsilon^{-m/2}$ to factor the prescribed representation through the projective image. Denote the normalized pair by $B$ and $R$. Monodromy is zero, also for $B$ by the previous comparison. Each normalized representation factors through the \textbf{same} subgroup of $S_4$. The kernel of the projective map lies in the kernel of sign, where agreement is proved, and the prescribed action there on this kernel is trivial. Their determinants are one.

At an odd element $h$ the possibilities are a transposition and a four-cycle. For $R$ the ratio $u$ of the original two roots has order two or four respectively. The trace is the sum of $u^j$ from $-m/2$ to $m/2$. For either order this is $1$ or $-1$, since the interval is symmetric of odd length. For $B$ the eigenvalues are fourth roots of unity with the same squares as those of $R$, by agreement on the even elements. There are evenly many imaginary roots and oddly many real ones. Thus the real part of the trace is an odd integer and
\[
|\operatorname{tr}B(h)|^2\ge1=|\operatorname{tr}R(h)|^2 .
\]
On the even elements equality is already known. The local norms in (I.11) are the finite character norms after the common twist, since the special linear part is trivial. Every excess is nonnegative, so equality of the sum forces equality at every element separately. The imaginary entries must now occur in opposite pairs, whose product is one. The number of real entries is prescribed by the squares. Their sum is plus or minus one, and determinant one fixes which, since the two choices differ by one in the number of negative entries. This proves equality of all traces, hence of both local representations. This completes the proof.

\subsection{Recovering rational lists from coprime powers}\label{subsec:I.6}

We record the list arguments needed to descend from the Sylow fields. First suppose that a multiset of nonzero algebraic numbers is rational over a number field $B$ and that its $d$-th powers are given. On the fibre of a powered value $c$ let $m_c$ be its multiplicity and $K_c=B(c)$. If
\begin{equation}\tag{I.12}\label{eq:I.12}
m_c<[K_c(\zeta_r):K_c]\qquad(r\mid d\text{ prime})
\end{equation}
the fibre is forced. Indeed each occurring $z$ has degree $h\le m_c<[K_c(\zeta_r):K_c]\le r-1<r$ over $K_c$ for every prime $r\mid d$, so $h$ is prime to $d$. Taking norms in $z^d=c$ and choosing $hu+dv=1$ gives a $d$-th root $\mathrm N(z)^u c^v$ in $K_c$. The ratio to $z$ is a $d$-th root of unity in $K_c(z)$ and hence trivial by (I.12). The same argument proves uniqueness there. In particular $n<[B(\zeta_r):B]$ for every $r\mid d$ suffices for lists of length $n$, by $m_c[K_c:B]\le n$.

Now let two length-$n$ lists agree on taking their $r$-th powers separately for each prime $r$ of a nonempty finite set $\mathcal P$. Write $m=\prod_{r\in\mathcal P} r$. If they differ, then
\begin{equation}\tag{I.13}\label{eq:I.13}
n\ge 2^{|\mathcal P|-1},\qquad n\ge [k(\zeta_m):k]
             \quad\text{for two lists rational over }k .
\end{equation}
The first bound needs no rationality.

Let $D$ be the signed multiplicity difference, with equal entries canceled. For every $r$, the sum of $D$ over each coset of $\mu_r$ is zero. Now fix one nonzero fibre of the map $x\mapsto x^m$, with value $y$. We index the $m$ possible roots by their ratios to one chosen root, using coordinates in $\prod_{r\in\mathcal P}\mathbb F_r$. In these coordinates the sum along every coordinate line is zero, and we claim that the sum of absolute values is then at least $2^{|\mathcal P|}$. The proof is by induction on the number of coordinates. For one coordinate, this is the zero-sum assertion on a nonzero integer row. In higher dimension, fix a direction. At least two slices in that direction are nonzero, and each satisfies the same assertion for the remaining directions, which gives the extra factor of two. Finally, the positive mass is half the total, and this proves the first bound.

Suppose now both lists are defined over $k$. On the fibre over $y$ the coefficient group over $k(y)$ acts by affine substitutions with linear factors given by its joint cyclotomic action, of order $h=[k(y,\zeta_m):k(y)]$. The image on the fibre contains no nonidentity pure translation. Such a translation would generate an entire prime coordinate of translations by taking powers, since $m$ is squarefree. Invariance and zero line sums would give $D$ identically zero. Thus the image maps injectively to its linear group, is abelian, and has size $h$.

On any coordinate with nontrivial linear image there is a common fixed point, the unique fixed point of one element of nontrivial multiplier, preserved by every commuting element. There exists a cell of nonzero $D$ avoiding all these fixed coordinate values simultaneously. Starting at any nonzero cell, change one offending coordinate at a time, keeping $D$ nonzero by the zero line sum. Its stabilizer in the image is trivial. Indeed a fixing operator has trivial multiplier on every such coordinate and therefore on all coordinates, so is a pure translation. This proves that the positive or the negative mass on this fibre is at least $h$, hence both are. Each conjugate of $y$ has the same cost. Multiplication by $[k(y):k]$ proves the second bound. In particular for $k$ rational the bound is the product of all the $r-1$. No independence of permutations on different coordinates was assumed.

For $n\le3$ and two rational lists it remains to check the case $\mathcal P=\{2,3\}$ when using the second bound for mixed orders. Assume the first list is stable under $x\mapsto Q/\bar x$ for $Q$ a positive rational unit at three. On any nonzero fibre of sixth powers the two rows of the two-by-three array are opposite. The positive mass is the sum of absolute values of the first row, an even number. Thus there is just one such fibre with first row a permutation of $1,-1,0$. The two entries of the first list surviving cancellation have ratio a primitive sixth root. They are a rational pair since both original lists are rational. They must be nonreal conjugates $x,z$ since their ratio is nonreal. They have modulus $\sqrt Q$, since $Q/\bar x=z$ would force $z^2=Q>0$ contradicting $z\notin\mathbb R$, and otherwise the two images under $x\mapsto Q/\bar x$ would require two further slots. But then
\[
(x+z)^2=3xz=3Q,
\]
impossible for rational $x+z$ by the odd valuation at three. This proves equality, allowing repeated entries throughout.

\subsection{Propagation from the two Sylow fields}\label{subsec:I.7}

Take the rank $n$, the shift $t$ and the two seeds of E.3. From either supplied field make actual cyclic changes to $L$. They agree there by the good spectrum and uniqueness. The change from the cuspidal seed for the prime different from $n$ stays cuspidal. Indeed a first split of a cusp on a cyclic extension of prime degree $r$ produces $r$ conjugate terms of equal positive rank, impossible for $r\nmid n$. Therefore both seeds are cuspidal, and the common top has the required translated regular exponents. All good lists are rational in the same shift by the power formula. No primitivity or simplicity of $G$ was used.

Transport each supplied cusp to conjugate Sylow fields and change to the fixed fields of smaller subgroups by cyclic steps. For every prime $r\ge5$ the rational cyclotomic degree $r-1$ exceeds the rank. Start from the common top and descend to the field of a Sylow $r$-subgroup by cyclic prime steps. At each step the upper cusp is invariant by its good lists. There is a unique choice with prescribed determinant, since the discrepancy of any preliminary determinant is a character of the step and the rank is coprime to $r$. The descent has the same regular shift by restriction at infinity. Conjugation over $\mathbb Q$ in the arithmetic normalization preserves its upper identification and prescribed determinant by \S~2.3. On undoing the shift the conjugate is unitary since its upper change is. Uniqueness now gives rational arithmetic polynomials. At each good nonsplit place away from the fixed omissions the $r$-th powers are prescribed. Apply (I.12). Split places already agree. This supplies all primary fields.

Induct on the order of the nilpotent $H$, assuming it has at least two prime divisors and has not already been supplied. Let $Y=L^H$. Choose a normal subgroup $J$ of prime index $r$ in $H$. The cusp on $L^J$ is invariant by the prescription, so descend it cyclically to a unitary cusp $B$ on $Y$. For a Sylow $r$-subgroup $P$ of $H$ the field $L^P$ has its own prescribed weak cusp. The change of $B$ there by cyclic towers and that cusp agree over $L^{P\cap J}$, by the known change to $L^J$. Consequently their discrepancy is a unique character of $P/(P\cap J)$, since their top change stays cuspidal. Correct $B$ by its inverse pulled back through $H/J$. This works since $P$ maps onto $H/J$ and is proper. It leaves the comparison on $J$ unchanged.

For any proper subgroup $D$ of $H$ the same comparison yields a discrepancy character through $D/(D\cap J)$ or no discrepancy when $D\le J$. Restrict it to $P\cap D$, the Sylow $r$-subgroup of $D$ by nilpotence. It is trivial since the change over $P$ is now the desired cusp and the top excludes any nontrivial self-twist through a subgroup. The image of $P\cap D$ exhausts the prime quotient, so the character is trivial. All these restrictions are genuine cyclic-tower changes. A nontrivial group character self-twist would give one of prime order by taking powers and split the cusp on a cyclic step toward $L$. This proves uniqueness throughout. In particular there is a \textbf{unique} cusp having both designated restrictions to $J$ and $P$.

The corrected cusp is regular in the common shift by restriction to $L$. Its arithmetic polynomials are over $\mathbb Q$. Indeed conjugate it over $\mathbb Q$, using the common algebraic normalization of \S~2.3 and undoing the same shift. The two prescribed restrictions stay unchanged by conjugation of good polynomials, hence by uniqueness. The conjugate is unitary after undoing the shift, also because it becomes unitary over $L$ and its real central exponent is preserved. Uniqueness with those two restrictions proves the assertion. This argument allows $r$ two and does not extract any square root in the coefficient field.

\textbf{Mixed-order elements.}

At a good place of $Y$ whose Frobenius generates a proper subgroup of $H$ the local comparison already follows by lifting to its fixed field at residue degree one. This proves the assertion for noncyclic $H$. For cyclic $H$, at a generator the paired spectra have the same $r$-th powers for \textbf{every} prime $r$ dividing the order by the just established proper restrictions, since the index-$r$ extension has residue degree $r$. The bound (I.13) or the special calculation following it therefore forces equality, including multiplicities. This completes the induction. Coprimality alone would not determine arbitrary spectra.

At rank at most three with rational coefficients the only mixed squarefree product with cyclotomic degree at most three is six. Here take $Q=(\mathrm N y)^{-2t}$ at the place $y$. Outside three this is a rational unit at three, and the original arithmetic list is stable under $x\mapsto Q/\bar x$ by unitarity. Both polynomials are rational by the preceding uniqueness argument. The two by three calculation of I.6 finishes precisely this case. No density-zero exceptional set is used.

\textbf{The rational ternary at a finite place.} All basic types of the original rational source in rank two are covered by \S~2.7. In rank three the only possible additional type is an irreducible of dimension three. It has length one and exhausts the parameter. Its inertia character is rational by the highest-line assertion of \S~2.3, since the arithmetic norm twist is trivial on inertia. Remove an unramified twist to get finite image. Suppose this image acts primitively. On any normal subgroup the restriction is isotypic by Clifford theory, since distinct isotypic spaces would be permuted transitively. In particular wild inertia acts either by scalars or irreducibly.

In the scalar case, inertia has cyclic projective image (since the finite tame quotient is cyclic), so its lifts commute and primitivity forces inertia itself to act by scalars, making the entire image projectively cyclic and hence abelian, which is impossible in degree $3$. In the irreducible case, the wild image is a finite $p$-group admitting a $3$-dimensional irreducible representation, forcing $p = 3$; a central element of order $3$ then acts faithfully by a primitive cube root of unity via Schur's lemma, yielding trace $3\omega$ and contradicting rationality on inertia. Thus the representation is imprimitive, induced from a line on an index-$3$ stabilizer, and undoing the unramified twist preserves this structure by the projection formula, directly establishing testability.

With every cyclic subgroup now supplied weakly, Appendices~I.1--I.2 upgrade all cyclic-field assignments to strong matches via the tests for the \textbf{original} source types. For any nilpotent subgroup $H \le G$, subnormality carries its assigned cusp to every cyclic $C \le H$, matching the strong cyclic assignment there by uniqueness; because every local Weil element over $L^H$ projects into some cyclic $C$, testing at its prolongation with the full $\mathrm{SL}_2$ coordinate proves strong base change (and conversely the nilpotent conclusion subsumes both Sylow inputs).

\textbf{Products on other fields.} Applying integral Brauer induction to $\Gamma = \operatorname{Gal}(TL/T) \hookrightarrow G$ expresses any twist via elementary subgroups $D$, whose fixed fields $TL^D$ arise by cyclic steps over $L^D$, which already carries the genuine cusp by the nilpotent conclusion. Multiplying the inducing line by the pullback of the native twist yields, via \S~2.1 and global cancellation of induction constants, an integral quotient of completed standard $L$-functions satisfying the exact functional equation. The exterior nonvanishing statement follows from cuspidality over $TL$, which holds for every such tower $T$ whenever $A$ carries a strongly irreducible good system over $F$, such as a non-CM Hilbert binary or its adjoint, because any splitting would produce a prime-order self-twist ruled out by Schur's lemma on the open kernel. Taking $T = Y$ and comparing endomorphism Rankin--Selberg products across the inducing fields shows that only trivial inducing lines contribute $1$ by cuspidality over $L$, while omitted local factors are units at $1$ by strict center bounds. Hence a weak match on $Y$ shares the prescribed endomorphism pole order at $s = 1$; for the trivial twist that order is $1$, forcing a single cusp of multiplicity $1$ and completing Theorem~E.3.

\section{Standard zeros and simultaneous isobaric change}\label{app:II}

We prove E.2 for the finite set of assignments in \S~10.2. The tests are comparisons of ordinary completed standard functions. We first separate places of equal norm, then show how a single discrepancy in a logarithmic derivative affects the zero count. The order of these operations in the converse will be reversed.

\subsection{A finite separating list}\label{subsec:II.1}

Let $Y$ be a number field of degree $d$ over the rationals. Divide its norm-one id\`ele class group by the image of all finite unit groups. The result is compact abelian with finitely generated dual. Indeed finite valuations give a map onto the ideal class group. In the kernel, logarithms of infinite absolute values lie in the norm-one hyperplane, with local degrees included. Global units give a full lattice there by the unit theorem \cite{Neu}. The remaining arguments and signs form a compact Lie group, so the kernel, and then the finite extension of the kernel, are compact abelian Lie groups. Choose generators $\chi_1,\ldots,\chi_a$ of the dual. They separate points by character duality. Extend them to the full id\`ele classes by making them trivial on a section of the positive norm given by simultaneous positive archimedean scalars. These are unitary Hecke characters unramified at every finite place.

Use the finite list
\begin{equation}\tag{II.1}\label{eq:II.1}
\mathcal X_Y=\left\{\prod_{i=1}^a\chi_i^{u_i}:
                u_i\ge0,\quad u_i\in\mathbb Z,\quad
                             \sum_i u_i\le d-1\right\}.
\end{equation}
For a place $w$ take the id\`ele of a single uniformizer there with all other entries one. If $q_w^j=q_v^k$ and $w\ne v$, the ratio of the corresponding powered id\`eles gives a nontrivial point of the compact group. Otherwise a principal generating element would equal one at every infinite embedding, hence would be one, contradicting its finite valuations. Thus for a rational prime power $p^b$, the points
\[
(\chi_i(w)^j)_{1\le i\le a},
                       \qquad q_w^j=p^b
\]
are distinct. There are at most $d$ of them, since a given residue degree fixes $j$. For each one, form a polynomial taking value one there and zero at all the others by multiplying one affine factor per other point, in a coordinate where they differ. Its degree is at most $d-1$.

For a logarithmic derivative grouped by positive integer norm, twisting multiplies the contribution at $w^j$ by the corresponding monomial evaluated at this point, and the same holds on extensions above $Y$ for characters pulled back from $Y$ by grouping all contributions over $w$ at that frequency. Interpolation shows that equality of the grouped coefficients across~\eqref{eq:II.1} forces equality separately over every place $w$ and every power $j$, because $\log q_w \neq 0$, and the archimedean components of these unramified characters play an essential role here.

\subsection{Extracting one frequency from zeros}\label{subsec:II.2}

Let $A(s)$ and $B(s)$ denote the two completed products obtained after moving all negative exponents in~\eqref{eq:10.4} across the comparison, or products of such pairs after individual imaginary translations. Both have equal degree over $\mathbb Q$, satisfy the unitary reflected functional equations, and have order at most $1$ after clearing their finitely many poles by \S~2.2. Specifically, for standard and Rankin--Selberg factors the order bound follows from the gamma bound $O(\exp(C R \log(2 + R)))$ on circles of radius $R$ in the exterior regions, combined with absolute convergence far to the right, reflection on the left, and vertical-strip bounds in between once the finitely many poles from degree-$1$ norm twists are cleared. All zeros lie in the closed critical strip; let $m(\rho)$ denote the multiplicity of $\rho$ as a zero of $A$ minus its multiplicity as a zero of $B$, and write
\[
-\frac{d}{ds}\log(A_f/B_f)(s)=\sum_{n\ge2} a_n n^{-s}
\]
for the finite logarithmic derivative on a far right line. For a fixed integer $q\ge2$, uniformly in real $t$, we claim
\begin{equation}\tag{II.2}\label{eq:II.2}
\frac1H\sum_\rho m(\rho) q^\rho
           \exp\left(\frac{(\rho-1/2-it)^2}{H^2}\right)
                    =-\frac{a_q}{2\sqrt\pi}+o(1)
                  \qquad (H\longrightarrow\infty).
\end{equation}

Integrate $(A'/A-B'/B)W/(2\pi i)$ upwards at real part $b$ and subtract the upward integral at $1-b$, with $b$ sufficiently large and
\[
W(s)=q^s\exp((s-1/2-it)^2/H^2).
\]
The difference is the signed divisor sum. The finitely many poles cost $O_q(1/H)$ after division by $H$, uniformly in $t$. To justify the contour shift use the order-one canonical products, removing any factors at zero. The number of zeros through radius $R$ is $O_\epsilon(R^{1+\epsilon})$. In each sufficiently high positive or negative unit interval choose a horizontal cut avoiding all ordinates to distance at least the inverse fourth power of its height. The canonical logarithmic derivatives are polynomially bounded there. Indeed use the distance bound up to twice the height and sum $O(|s|/|\rho|^2)$ for the remaining terms. The Gaussian removes the horizontal cuts for each fixed $H,t$ and the zero sum converges absolutely.

On the right the finite sum contributes exactly
\[
-\frac{H}{2\sqrt\pi}\sum_{n\ge2}a_n(q/n)^{1/2+it}
                        \exp\big(-H^2\log^2(q/n)/4\big).
\]
This is the Fourier integral of the Gaussian. On division by $H$, absolute convergence at $b$ and the Gaussian in $\log n$ give the claimed limit uniformly in $t$. On the left use the reflected equation and the dual coefficients at $1-s$. The frequencies are $\log(qn)$ and no constant survives. The conductor terms have frequency $\log q$. For the archimedean logarithmic derivatives write each complex gamma as a pair of real gammas. On the right line the leading logarithms cancel by degree equality, leaving a constant plus $O((1+|\Im s|)^{-1})$ by Stirling. The same holds after reflection on the other side. The constant has nonzero frequency, and the remainder before division contributes $O(1+\log H)$ uniformly in the center, by integrating first on $|\Im s|\le H$ and using $1/H$ elsewhere. This proves (II.2).

\subsection{From one discrepancy to every late dyadic interval}\label{subsec:II.3}

Suppose $a_q\ne0$. In the strip, for $H\ge1$,
\[
|W(\rho)|\le q e^{1/4}
                         \exp(-(\Im\rho-t)^2/H^2).
\]
Each completed unitary product has its zeros paired by $\rho\mapsto1-\bar\rho$, including after imaginary translation. The same symmetry holds after cancellation. Thus (II.2) gives constants $c>0,H_0\ge1$ such that
\begin{equation}\tag{II.3}\label{eq:II.3}
\sum_{\Re\rho\ge1/2}|m(\rho)|
                  \exp(-(\Im\rho-t)^2/H^2)\ \ge\ cH
                     \qquad(t\in\mathbb R,\ H\ge H_0).
\end{equation}
Zeros on the central line are counted once with their multiplicities.

The number of zeros of either product in a unit interval about height $u$ is $O(\log(2+|u|))$. Indeed take real parts of the canonical logarithmic derivative at $b+iu$. Up to a fixed constant and the finite pole terms one obtains the sum of $\Re(b+iu-\rho)^{-1}$, absolutely convergent in real parts by the strip and order bounds. Every summand is nonnegative and every nearby zero contributes a fixed positive lower bound. The finite logarithmic derivative is bounded there, and Stirling gives the stated estimate. Fix $H=H_0$ and integrate (II.3) for $5T/4\le t\le7T/4$. Zeros outside $[T,2T]$ in height give $o(1)$ in the integral by this unit-interval bound and Gaussian decay. Every occurrence inside costs at most $H_0\sqrt\pi$. Therefore
\begin{equation}\tag{II.4}\label{eq:II.4}
\sum_{\substack{\Re\rho\ge1/2\\T\le\Im\rho\le2T}}
                              |m(\rho)|\gg T
\end{equation}
for all sufficiently large $T$. In particular sublinear counts on any unbounded sequence force every $a_q$ to vanish. No spacing or simplicity assumption occurs.

\subsection{Recovering the cyclic lists}\label{subsec:II.4}

Consider an assignment meeting the finiteness conditions of \S~10.2 (allowing repetitions in isobaric sums). Allocating the fixed indecomposable local blocks among constituent ranks leaves finitely many infinitesimal characters, archimedean compact types, and a common open compact level; two central characters with matching archimedean components and bounded conductor differ by a character of a finite ray class group, so cuspidal finiteness~\cite{BJ} yields finiteness (no continuous norm shift can vary at fixed infinity parameter, and any genuine family lies in this finite list by isobaric uniqueness and cyclic base change).

The coefficients of~(10.3) come from the triangular permutation identity of \S~3.6, applied inside $H$, once denominators are cleared. The relation $[L^C : Y] = [H : C]$ equates total absolute degrees in~(10.4) after negative exponents are moved across. Now assume that every pair passes the zero-count test. Applying~(II.4) first with $H = G$, for all $\chi \in \mathcal X_F$, equates all grouped logarithmic-derivative coefficients, and Appendix~II.1 separates them at every good place $v$ of $F$.

Fix a prolongation of $v$ to $L$ with cyclic decomposition group $D = \langle g \rangle$, and write $R_v$ for the assigned list at the degree-$1$ place of $L^D$ below it. Let $C \le G$ be cyclic, and let $aC$ be a coset of $g$-orbit length $f$. After conjugating to $aCa^{-1}$, the intersection with $D$ is $\langle g^f \rangle$. Compatibility then equates the degree-$f$ restriction from $L^D$ with the degree-$1$ restriction from $L^{aCa^{-1}}$. So the place of $L^C$ carries the entrywise powers $R_v^f$. This includes the case of trivial $D$, and also $B_G = A$ when $G$ is cyclic. Now look at frequency $q_v^j$. A cycle of length $f$ contributes $f \log q_v \cdot \operatorname{tr} R_v^j$ whenever $f \mid j$. By~(10.3), the total coefficient of $\log q_v \cdot \operatorname{tr} R_v^j$ is therefore
\[
\sum_C b_{G,C}\#(G/C)^{g^j}=d_G .
\]
Separated equality now forces $\operatorname{tr} R_v^j = \operatorname{tr} A_v^j$ for every $j \ge 1$. By Newton's identities the multisets agree. This determines the prescribed lists at every prime above $v$, for all cyclic fixed fields at once.

\subsection{The remaining stabilizers and the common shift}\label{subsec:II.5}

Now fix $H \le G$ and $Y = L^H$, testing~(10.4) over $\mathcal X_Y$. At any good place of $Y$, the lists on every cyclic fixed field $L^C$ ($C \le H$) are already known to equal the prescribed powers, so the same cycle sum via~(10.3) yields $d_H$ times each prescribed power trace, and interpolation over $Y$ matches this with $d_H$ times the trace of $B_H$. Every good place is thus matched individually (even among places of equal norm), while the finite filters and archimedean prescriptions fix all remaining places, making the assignment strong; conversely, genuine restriction makes both sides of~(10.4) identical at all places by local induction.

Finally, indexing the finitely many pairs of an assignment by distinct nonnegative integers $j$, translating the $j$-th pair by $i j u$ ($u \in \mathbb R$), and multiplying the two sides yields products of completed standard $L$-functions (as vertical translations are unitary norm twists) whose logarithmic discrepancy at integer frequency $q$ is
\[
\sum_j a_{q,j}(q^{-iu})^j .
\]
Any nonzero tuple $(a_{q,j})_j$ defines a nonvanishing trigonometric polynomial with at most countably many real zeros; discarding the countable union over all frequencies $q$ and all finitely many assignments leaves all remaining $u \in \mathbb R$ where the single combined pair passes if and only if the assignment is strong, completing Theorem~E.2 (with an empty candidate set remaining a separate obstruction).

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

{\footnotesize\raggedright

}
\end{document}